\RequirePackage{fix-cm}
\documentclass[12pt,reqno]{amsart}
\usepackage[paper=a4paper,top=29mm,bottom=30mm,left=30mm,right=30mm,headsep=12pt]{geometry}
\usepackage{mathtools,amssymb}
\usepackage[final]{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Dihedral angles and the volume of compact hyperbolic polytopes},pdfauthor={Jinmin Wang, Zhizhang Xie and Bo Zhu},pdfsubject={Research manuscript on the hyperbolic Stoker conjecture}}
\usepackage{bookmark}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\HH}{\mathbb H}

\newcommand{\RR}{\mathbb R}

\newcommand{\dd}{\mathrm d}

\newcommand{\dV}{\,\dd V}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\av}[2]{\mathop{\rm av}_{#1}\big(#2\big)}
\newcommand{\avg}{\operatorname{av}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\skw}{\operatorname{skew}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\prp}{\operatorname{pr}^{\perp}}

\newcommand{\Id}{\mathrm{Id}}
\newcommand{\loc}{\mathrm{loc}}

\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\ap}{\mathrm{ap}}

\newcommand{\proofstep}[1]{\par\smallskip\noindent\emph{#1.}\enspace\ignorespaces}

\title{On the hyperbolic Stoker conjecture}
\author[J. Wang]{Jinmin Wang}
\address[Jinmin Wang]{Institute of Mathematics, Chinese Academy of Sciences}
\email{jinmin@amss.ac.cn}
\author[Z. Xie]{Zhizhang Xie}
\address[Zhizhang Xie]{Department of Mathematics, Texas A\&M University}
\email{xie@tamu.edu}
\author[B. Zhu]{Bo Zhu}
\address[Bo Zhu]{Yau Mathematical Sciences Center, Tsinghua University}
\email{zhub@tsinghua.edu.cn}
\date{}
\begin{document}
\begin{abstract}
In this paper, we prove the hyperbolic Stoker conjecture in all
dimensions $n\geq 3$. More precisely, let $M$ and $N$ be compact
convex hyperbolic $n$-polytopes of the same combinatorics. We
show that if each dihedral angle of $M$ is at most the
corresponding angle of $N$, then $\Vol M\geq\Vol N$. In the case
of equality, $M$ and $N$ are isometric.

To prove the volume comparison, we first smooth the boundary of $M$
and prescribe a boundary map of degree one into a large sphere in
a negatively curved extension of $N$. In the energy functional,
we subtract a vector-valued one-form from the differential to
cancel its tangential part along the boundary. At the same time,
we adjust the threshold for the trace norm of the corrected
differential by a convex function to control the resulting error
in the interior curvature estimate. To prove rigidity, we compare
minimizers of this modified functional with minimizers of the
$1$-Schatten energy subject to convex constraints on the codimension one faces of $M$.
\end{abstract}
\maketitle
\section{Introduction}

Suppose that we deform a compact convex hyperbolic polytope
smoothly, keeping its combinatorics fixed. By the Schl\"afli
formula, if all the dihedral angles are nondecreasing, then
the volume is nonincreasing. In this paper, we show that for
two polytopes of the same combinatorics it suffices to compare
their corresponding dihedral angles. We do not need to join
the two polytopes by such a deformation. The equality case
gives the hyperbolic Stoker conjecture.

We call an isomorphism of the face lattices of two polytopes a
marking. Denote the corresponding codimension one faces by $M_i,F_i$.
Let $\theta_{ij}$ denote the interior dihedral angle along the
codimension two face where the faces indexed by $i,j$ meet.

\begin{theorem}\label{g:main}
Let $M,N$ be compact convex hyperbolic $n$-polytopes with nonempty
interior, where $n\ge3$. Suppose that we are given an isomorphism
of their face lattices and that
$\theta_{ij}(M)\le\theta_{ij}(N)$ along each codimension two face. Then
\[
                  \Vol M\ge\Vol N.
\]
If equality holds, there exists an isometry of the ambient
hyperbolic space taking $M$ onto $N$ and inducing the given
isomorphism of face lattices.
\end{theorem}

\begin{corollary}[Hyperbolic Stoker conjecture]\label{g:stoker}
Under the assumptions of the theorem, if the corresponding
dihedral angles are equal, then the given marking is induced
by an isometry.
\end{corollary}
\begin{proof}
Interchanging the two polytopes in Theorem~\ref{g:main} gives
the reverse volume inequality. The equality case gives the
required isometry.
\end{proof}

\subsection{Dihedral angles and volume}
Stoker \cite{Stoker} asked whether the combinatorial type and the
dihedral angles of a convex Euclidean polyhedron determine its
face angles. The first two authors answered this question
affirmatively in all dimensions \cite[Theorem~1.6]{WXStoker}.

For a compact convex polyhedron in hyperbolic three-space one
can ask whether the same data determine the polyhedron itself
up to isometry \cite[Question~1]{Schlenker}. For nonobtuse
dihedral angles, this follows from Andreev's theorem
\cite{Andreev}. Mazzeo and Montcouquiol \cite{MM} proved
infinitesimal rigidity by studying the cone-manifold obtained
by doubling the polyhedron along its boundary. Belletti
\cite[Corollary~4.4]{Belletti} reduced the hyperbolic Stoker
conjecture in dimension three to the question of whether the
dihedral angles and combinatorics determine the volume.
Recently, Li and Xiang \cite{LX} proved the rigidity
statement in dimension three.

Let us recall the Schl\"afli differential formula
\cite[Theorem~3.9]{Calegari}.
Let $P_t$ be a smooth family of hyperbolic $n$-polytopes of
the same combinatorial type. For each codimension two face of the initial
polytope, denote the corresponding face by $E_t$ and its
dihedral angle by $\theta_E(t)$. Then
\[
 (n-1)\frac{\dd}{\dd t}\Vol(P_t)
   =-\sum_E \Vol_{n-2}(E_t)\,\frac{\dd\theta_E}{\dd t}.
\]
Thus along a deformation for which all the dihedral angles
are nondecreasing, the volume is nonincreasing. If the two
endpoint volumes agree, every angle is constant along the
deformation.

Bezdek \cite{Bezdek} proved the volume comparison for compact
nonobtuse hyperbolic polyhedra of the same simple combinatorial
type in dimension three and for nonobtuse hyperbolic simplices
in all dimensions. In general, one would like to join the two
polytopes by interpolating their dihedral angles. The difficulty
is that even in dimension three the set of dihedral angles
realized by compact convex hyperbolic polyhedra of a fixed
combinatorial type need not be convex \cite{Diaz}.

Theorem~\ref{g:main} allows both obtuse dihedral angles and
nonsimple polytopes.
The dimension restriction (dimension $\geq 3$)  in the rigidity statement is necessary.
For instance, any three positive numbers occur as the lengths
of three alternate sides of a right-angled hyperbolic hexagon
\cite[Ch.~4, Lemma~1.7]{Martelli}.

\subsection{Outline of the proof}
To compare the volumes by the degree formula, it suffices to
cover each compact subset of the target interior with degree
one and to bound the absolute value of the Jacobian by one
over this subset. If the map is defined only away from the
codimension two faces, a bound on its Jacobian there does not
prevent loss of degree along these faces. We therefore round the corners and prescribe
the boundary values before minimizing the energy.

\medskip
\noindent\emph{Step 1. Smoothing.}
Fix an open convex set $D\Subset N^\circ$. In
Sections~\ref{gt:sec} and~\ref{gs:source} we construct a complete
Riemannian manifold $Y$ which agrees with hyperbolic space near
$\overline D$, a smooth domain $\Omega\subset M^\circ$ and a map
$q$ of degree one from its boundary to a large sphere of scale
$R$ in $Y$. On $\partial\Omega$ let $H$ denote the trace of the
second fundamental form with respect to the unit outer normal.
We take the mean curvature of convex spheres to be positive.
We need the pointwise inequality
\[
                    (1+\delta/4) S(\dd q)<R H ,
\]
where $S$ denotes the trace norm, i.e., the sum of the singular
values.

As we round a codimension two face, the outward unit normal
turns through the exterior dihedral angle. Its angular velocity
gives the leading term of the mean curvature. Following the
construction of the first two authors in
\cite[Section~2.2.2, (2.8)--(2.11)]{WangXie26} and \cite{WX},
we use the same parameter along the path on the target sphere
joining the values prescribed on the two adjacent codimension
one faces. By the dihedral angle comparison, we can bound the
speed of the boundary map in terms of the angular velocity of
the normal. To make the comparison strict, we move the supporting
hyperplanes of the target slightly inward before smoothing.

Near a face of higher codimension we successively contract the
boundary map along geodesics in the link of the target cone.
Wang, Xie and Yu used a related deformation of the face normals
in their proof of the index theorem for manifolds with polyhedral
boundary \cite{Wang:2021tq,WangXieYu26}.

\medskip
\noindent\emph{Step 2. Volume comparison.}
The tangential derivative of the boundary map can be very large
where the corners have been rounded. In Sections~\ref{ga:section}
and~\ref{ga:highsec} we subtract from the differential a
vector-valued one-form $A$ which agrees with this derivative on
vectors tangent to the boundary. We simultaneously lower the
threshold for the trace norm by a function $\Phi$ convex in the
target variable. Its Hessian controls the terms involving second
derivatives of $A$ in the interior. On the boundary the
inequality in Step 1 allows us to choose this function so
that the norm of its target gradient is strictly less than
the mean curvature.

Both corrections vanish over $D$. Once we have the threshold
bound from the maximum principle, the polar decomposition
calculation in Section~\ref{sl:sec} bounds the absolute value of
the Jacobian there by one. We integrate this inequality using
the degree formula and exhaust the target polytope by interior
convex sets. See Proposition~\ref{ga:volume}.

\medskip
\noindent\emph{Step 3. Rigidity.}
The distance from an interior point of the target to the
prescribed value on each codimension one face grows with $R$. Even when the
volumes agree, the bound on the energy of the Dirichlet
minimizers need not be uniform as we exhaust the target.

In Sections~\ref{ca:section} and~\ref{sec:area} we minimize the
integral of the trace norm of the differential on the original
polytope. We allow the image of each codimension one face to
move in a convex ball centered at the value prescribed on that
face in Step 1. Gluing two copies of the target along the ball
allows us to reflect the map across the face and estimate the
second minors of the differential up to its relative interior.

In Sections~\ref{gl:cost} and~\ref{gr:section} we subtract from
the boundary integral the area of each codimension one face times the radius of
its ball. We approximate the limiting map by taking barycenters
and join the approximating maps to the constrained minimizers by
geodesics. At the midpoints we have strict contraction in the
directions perpendicular to these geodesics. This forces the
two limits to agree.

In Section~\ref{sw:section} we pass to the limit in the first
variation equations for the constrained minimizers and derive a
curvature inequality for the approximate differential of the
common limit. In
Section~\ref{fr:section} we use the degree of the Dirichlet
minimizers to determine the sign of the Jacobian. The estimates
for the second minors allow us to pass to the limit in pullbacks
of closed two-forms. From these forms we recover a smooth inverse.
A final variation supported near a single codimension one face identifies its
image under the isometry.

\subsection{Notation and conventions}
Throughout the paper, we normalize the sectional curvature of
hyperbolic space to be $-1$. We choose the orientations of the
ambient spaces so that the marking preserves the induced
orientations of the boundaries. In orthonormal frames, we write
$|B|^2=\tr B^*B$, $P:B=\tr(P^*B)$ and denote by $\|P\|_{\op}$
the operator norm. By the singular value decomposition, we have
\[
 S(B)=\tr (B^*B)^{1/2}
     =\max_{\|P\|_{\op}\le1}P:B,\qquad
 S(CBE)\le\|C\|_{\op}S(B)\|E\|_{\op}.
\]
We call a contraction $P$ attaining the maximum a polar
contraction. We denote by $\sigma_2$ the second elementary
symmetric function of the eigenvalues of a positive endomorphism.
We specify the coordinate frames in each computation.

For the area formula and the differentiation, slicing, trace and
compactness theorems for functions of bounded variation, we refer
to \cite{Fed,AFP}. We write $D_{\ap}$ for the approximate
differential. Unless a metric norm is specified, we compute the
variation of a vector-valued map in local coordinates.

\vspace{.3cm}
{\fontsize{13}{16}\selectfont\textbf{AI disclosure.}}
Our approach builds on earlier work by Nifa~\cite{Nifa}
and by Wang and Xie~\cite{WX}.
We used OpenAI's ChatGPT to develop the argument,
derive and check the estimates, and draft and revise the manuscript.

\section{Construction of the target manifold and the boundary correction}\label{gt:sec}

Let $M,N$ be marked compact convex hyperbolic $n$-polytopes,
where $n\ge3$. Write $\beta^M_{ij}=\pi-\theta^M_{ij}$ for the
exterior dihedral angles of the first polytope and similarly
for $N$. We assume
$\beta^N_{ij}\le\beta^M_{ij}$ at each codimension two face.
Let $D$ be a nonempty open convex set with
$\overline D\subset N^\circ$. For a vector field $A$ on $Y$, we write
\[
 \mathcal J_v A=\nabla^2_{v,v}A+R^Y(A,v)v,
 \qquad
 \nabla^2_{v,v}A=\nabla_v\nabla_v A-\nabla_{\nabla_v v}A .
\]
Our sign convention is that $\langle R^Y(u,v)v,u\rangle$
is the sectional curvature of the plane spanned by the two
orthonormal vectors.

\begin{proposition}\label{gt:prop}
There exists $0<\delta<1/20$ such that, for any $0<\nu<\delta/4$
and arbitrarily large $R$, there is a smooth Hadamard metric $Y$
of strictly negative sectional curvature on spatial
$\mathbb R^n$ which agrees with the hyperbolic metric in a
neighborhood of $\overline D$ and has the following properties.
\begin{enumerate}
\item There is a smooth embedded sphere $\Sigma_R$ enclosing
$\overline D$, with marked points $q_i$. More precisely, there
are a smooth link $(\mathcal L,\gamma)$ and an embedding
$j_R$ of the link onto the sphere satisfying \eqref{gt:link},
such that $q_i=j_R(p_i)$ and
\[
 d_\gamma(p_i,p_j)<(1-7\delta)\beta^M_{ij}
                   \qquad\text{for each codimension two face }ij .
\]
Moreover, there exists $b>0$, the same for all codimension one faces, such that
the closed balls $C_i=\overline B_Y(q_i,R+b)$ contain the
corresponding codimension one faces $F_i$ in their interiors and are disjoint
from $\overline D$.
\item There is a smooth family $\mathcal A(q,y):T_qY\to T_yY$
of linear maps, where $q\in\Sigma_R$ and $y\in Y$, and a smooth
nonnegative function $\Psi(q,y)$, both of which vanish for $y$
in a fixed neighborhood of $\overline D$. We have
$\mathcal A(q,q)=I$, the maps $\mathcal A(q,\cdot)$ have common
compact support, and
\begin{align}
 \|\mathcal J_v\mathcal A(q,\cdot)\|_{\rm op}
    &\le \operatorname{Hess}_y\Psi(q,\cdot)(v,v),
                      \label{gt:hess}\\
 |\nabla_y\Psi(q,q)|&\le (1+\nu)/R .
                      \label{gt:grad}
\end{align}
In \eqref{gt:hess} we apply the Jacobi operator with the argument
in $T_qY$ held fixed.
\end{enumerate}
If we exhaust the interior of the target polytope by such sets $D$
and fix the origin throughout the exhaustion, we can choose the
metrics on spatial $\mathbb R^n$ to be uniformly comparable to
the Euclidean metric. Moreover, we can arrange that $0<b\le 1$
and that $|d_Y(q_i,z)-R|$ is uniformly bounded for $z\in F_i$.
\end{proposition}

\begin{proof}
\emph{Moving the supporting hyperplanes.}
We first make the angle comparison strict. Pick the origin
$o$ of hyperbolic space in $D$. Let
$\langle\ ,\ \rangle_L$ denote the Lorentz form of signature
$(-,+,\ldots,+)$. We use the spatial coordinates $z$ given by
the parametrization $(\sqrt{1+|z|^2},z)$ of the hyperboloid.
The corresponding Klein coordinates are $z/\sqrt{1+|z|^2}$.
We compare metrics with the Euclidean metric in spatial coordinates.

The outward unit normals to the codimension one faces of $N$ are of the form
$(\sinh r_i,\cosh r_i\,a_i)$, where $r_i>0$ and
$a_i\in\mathbb S^{n-1}$. Move all the supporting hyperplanes
inward by the same distance, replacing $r_i$ by $s_i=r_i-\epsilon$
for some small $\epsilon>0$. Denote the new unit outer normals
by $n_i$. The original codimension one faces and their
adjacencies persist, since at a relative interior point of a
face of codimension one or two all the other defining inequalities
are strict. Taking the displacement small,
we still have $\overline D$ in the interior of the new polytope.
Now
\[
 \frac{\mathrm d}{\mathrm d\epsilon}\langle n_i,n_j\rangle_L
        =(1-a_i\cdot a_j)\sinh(s_i+s_j)>0 .
\]
Thus the exterior angles $\beta'_{ij}$ decrease strictly. Since
there are only finitely many codimension two faces, we have
$\beta'_{ij}<(1-8\delta)\beta^M_{ij}$ for some $\delta$ as in the proposition.

We next smooth this polytope. Let $m$ be the number of codimension one faces.
On the hyperboloid put $h_i(x)=\langle x,n_i\rangle_L$ and set
\[
 f_k(x)=k^{-1}\log\sum_i e^{k h_i(x)},\qquad
 Q_k=\{f_k\le (1+\log m)/k\}.
\]
These sets contain the deformed polytope and converge to it
in Hausdorff distance. Indeed, the maximum of the $h_i$ is
proper and bounded below since the Klein image of the polytope
is compactly contained in the unit ball. For
$\pi_i=e^{k h_i}/\sum_j e^{k h_j}$, we have
\[
 \operatorname{Hess} f_k\ge\Big(\sum_i\pi_i h_i\Big)g_{\rm hyp}
       \ge(f_k-k^{-1}\log m)g_{\rm hyp},
\]
by the entropy bound and $\operatorname{Hess}h_i=h_i g_{\rm hyp}$.
Along a geodesic joining two points in the sublevel set, the
function cannot attain an interior maximum above the defining
level, since its second derivative there would be positive.
Thus the sublevel set is geodesically convex. A critical point
on the level would be a strict local minimum, contradicting
convexity of the sublevel set along the segment to $o$. Hence
the level is regular with positive definite second fundamental form.

\medskip
\emph{Comparison of distances on the link.}
Let $\Sigma=\partial Q_k$ and denote by $n(p)$ the outward unit
normal in hyperbolic space. The shape operator $B$ is positive
definite. With the metric $\gamma=g_\Sigma(B\cdot,B\cdot)$,
the hypersurface $\mathcal L=(\Sigma,\gamma)$ is isometric to
its Gauss image under $n$. Indeed, $\mathrm dn=B$ for the ambient
Lorentz connection. Let $P$ be the closed Klein image of $Q_k$
and $h_P$ its Euclidean support function. The Gauss image is the link
of the cone given by the graph of the support function, namely
\[
           (h_P(z),z),\qquad
            r=\big(|z|^2-h_P(z)^2\big)^{1/2}=1 .
\]
Indeed, in Klein coordinates the supporting inequality is
$b\cdot n^{\rm sp}(p)\le n^0(p)$, with equality at the image of
$p$. Conversely, every nonzero spatial direction determines a
unique point of tangency depending smoothly on the direction.
Here we use that the second fundamental form of the Klein
boundary is positive definite. This follows from the same
property in the hyperbolic metric since the Klein geodesics
are straight lines up to reparametrization. By Lorentz
normalization, the induced metric on the graph away from the
origin is $\mathrm dr^2+r^2\gamma$.

To see that the completed cone is $\operatorname{CAT}(0)$,
mollify the convex homogeneous function $h_P$ on spatial
$\mathbb R^n$. The smooth graphs are complete, simply connected
and, by the Gauss equation, nonpositively curved. Since their
slopes are bounded by $\max_{b\in P}|b|<1$, their metrics are
uniformly comparable to the Euclidean metric. Thus for endpoints
in a fixed bounded set it suffices to compare lengths of curves
in a fixed compact set. Away from the origin the metrics
converge smoothly. If a curve enters a small ball about the
origin, replace the part between its first and last intersections
with the sphere by two radii. The cost is at most a constant
times the radius, uniformly in the mollification. This proves
local uniform convergence of the distances. Passing to a
convergent subsequence of midpoints, we obtain the midpoint
inequality on the completed cone.
By the metric cone criterion the link is $\operatorname{CAT}(1)$.
In particular, any two points at distance less than $\pi$ are
joined by a unique minimizing geodesic. The distance function
is smooth off the diagonal in this range, since the sectional
curvature is at most one and hence there are no conjugate points
before distance $\pi$.

For a spacelike normal, a bar denotes the point of the link on
the same spatial ray. In spatial ray coordinates the link metrics
are uniformly bounded above. Indeed, $P$ stays in a fixed compact
subset of the unit ball, so $h_P$ is uniformly Lipschitz and
$r\asymp |z|$. Now differentiate the normalization to $r=1$.

To compare the link distances with the exterior angles, take a
short unit great circle arc $N(t)$ in the spherical normal cone
of a face of the limiting hyperbolic polytope. At
$z(t)=N^{\rm sp}(t)$ the support function of the limiting Klein
polytope equals $N^0(t)$, since the normals along the arc have
a common point of support. At an interior parameter value every
maximizer $b$ gives the same derivative
$b\cdot\dot z(t)=\dot N^0(t)$. Indeed, differentiate the
supporting inequality at equality. By compactness, any limit of
maximizers for the approximating bodies is such a maximizer.
Thus
\[
         \frac{\mathrm d}{\mathrm dt} h_P(z(t))
                          \longrightarrow\dot N^0(t).
\]
After normalizing to $r=1$, we can therefore pass to the limit
in the length integral by dominated convergence. The uniform
bound for the link metrics gives the domination. The limiting
length is the spherical angle in the positive definite span of
the normals to the face. The argument also applies to the
original polytope as both the inward displacement and the
smoothing scale tend to zero.

We choose $p_i$ on $\Sigma$ over a fixed point in the relative
interior of the deformed codimension one face $i$, using the hyperbolic normal
graph over this face. On compact subsets of the relative
interior, the graph converges smoothly to the supporting
hyperplane, since a single exponential dominates in the expression
for $f_k$. Hence $n(p_i)\to n_i$ and $d_\gamma(p_i,\bar n_i)\to0$
by the uniform upper bound for the metrics on the links.
Note that $n_i$ and the original normal have the same spatial
ray. Fix the positive displacement. Applying the length comparison
to the arc joining two adjacent normals gives, for large $k$,
\[
                d_\gamma(p_i,p_j)<(1-7\delta)\beta^M_{ij}.
\]
We may further increase $k$ in the construction of the balls
below. In what follows we write $Q=Q_k$.

\medskip
\emph{The exterior graph.}
Let $P$ be the closed Klein image of $Q$. In the spatial
coordinates $z$, we define
\[
 F(z)=\max_{b\in P}\big(b\cdot z+\sqrt{1-|b|^2}\big).
\]
The Hessian of the expression in parentheses with respect to
$b$ is bounded above by $-I$. Adding the first variation
inequalities at the maximizers for $z,w$ gives
$|b_z-b_w|^2\le(b_z-b_w)\cdot(z-w)$.
Comparing the two maximum values gives $\nabla F(z)=b_z$.
Thus $F$ is convex and $C^{1,1}$, with $|\nabla F|\le b_*<1$.
The graph is spacelike and its metric
$g_0=I-\mathrm dF\otimes\mathrm dF$ is uniformly comparable to
the Euclidean metric. Over $Q$ the graph agrees with the
hyperboloid. Outside it we have
\[
 X(p,s)=p+s n(p),\qquad p\in\Sigma,\quad s>0,\qquad
 g_0=\mathrm ds^2+g_\Sigma((I+sB)\cdot,(I+sB)\cdot).
\]
Indeed, $X$ satisfies $\langle X,x\rangle_L\le-1$ for all
$x\in Q$, with equality at $p$. Conversely, if the maximum
defining an exterior point is attained at the Klein image of
$p$, then $X-p$ is orthogonal to $p$ and belongs to the outer
normal cone of $Q$ there. This gives the parametrization.
Differentiating gives the metric formula and shows that these
coordinates are smooth and nonsingular on the exterior. For
fixed $p$ we obtain a geodesic, with $s$ the distance to $Q$.

For any sufficiently large $R$, let $\Sigma_R$ be the spatial
image of $X(\Sigma,R)$ and set $q_i=X(p_i,R)$ in these coordinates.
Mollify $F$ at scale $\varepsilon$. To make the curvature strictly
negative, take the convex combination with weight $\varepsilon$
on $F_{\rm hyp}(z)=\sqrt{1+|z|^2}$ and the remaining weight on
the mollification. We interpolate back to $F_{\rm hyp}$ by a
fixed smooth cutoff supported in $Q^\circ$ and equal to one
near $\overline D$. The Hessian is positive definite by smooth
convergence on the region of interpolation and by strict convexity
of the added term elsewhere. For all sufficiently small
$\varepsilon$ the slope stays uniformly below one. Thus the
induced metric $g_\varepsilon$ is complete with strictly negative
sectional curvature by the Gauss equation. The convergence to
$g_0$ is uniform in relative norm and smooth on compact subsets
of the open exterior.

\medskip
\emph{Construction of the balls.}
The balls have to contain the original codimension one faces $F_i$ of $N$.
First fix $0<b\le1$ so small that the hyperbolic distance from
$\overline D$ to the boundary of the deformed polytope is $>5b$
for all sufficiently small displacements. Choose the displacement
so that the original codimension one face $F_i$ is covered by spatial Euclidean
balls of radius $b/8$ about finitely many relative interior
points of the corresponding deformed face. Indeed, start with
a covering by balls of radius $b/16$ centered in the relative
interior of the original face. All the other defining inequalities are strict
at these centers, so we can move them with the supporting
hyperplane. For large $k$ the lifts of the centers to $\Sigma$
still give a covering of $F_i$ with radius $b/4$.

On each deformed codimension one face we join the base point of $p_i$ to each
of the above points by a path in a compact subset of the relative
interior. The lifts of these paths to $\Sigma$ have lengths
bounded by a fixed constant $C$ for all sufficiently large $k$.
Moreover, $\|B\|=o_k(1)$ along the lifts by smooth convergence.

Let $p'$ be one such lift and let $R>S>0$. From the point on
the ray through $p_i$ at parameter $R$, go back along this ray
to parameter $S$. Now traverse the lifted path from $p_i$ to
$p'$ at constant speed on $\Sigma$, decreasing $s$ linearly
from $S$ to zero. The exterior metric gives
\[
 d_{g_0}(q_i,p')
        \le R-S+\sqrt{S^2+(1+S\,o_k(1))^2C^2}.
\]
We first choose $S$ sufficiently large and then $k$ sufficiently
large so that the right hand side is less than $R+b/4$. Since
the graph metric is bounded above by the spatial Euclidean metric,
every point of $F_i$ is at distance less than $R+b/2$ from $q_i$.
Any path from $q_i$ to $\overline D$ has length at least $R$
before it first meets $Q$ and at least $5b$ after it last meets
$\Sigma$. Indeed, the metric on $Q$ is hyperbolic and the body
contains the deformed polytope. For fixed $R$, take $\varepsilon$
so small that the strict bounds persist with $b$ and $4b$ in
place of $b/2$ and $5b$, respectively. Thus
\[
    F_i\subset B_Y(q_i,R+b),\qquad
    \overline B_Y(q_i,R+b)\cap\overline D=\varnothing .
\]
The metrics $g_0$ and their perturbations are uniformly comparable
to the Euclidean metric throughout an exhaustion of $N^\circ$,
provided we fix $o$ in the first open set of the exhaustion and
keep the Klein bodies in a fixed compact subset of the unit ball.
Moreover, the distance from $q_i$ to any point of $F_i$ differs
from $R$ by a uniformly bounded amount. Indeed,
$d_{g_0}(q_i,Q)=R$, the spatial distance from any point of $F_i$
to $Q$ is uniformly bounded, and we can choose the perturbation
so that the distances in question change by less than one.

The hypersurface $\Sigma_R$ is a smooth embedded sphere enclosing
$\overline D$, since the exterior is parametrized injectively by
$\Sigma\times(0,\infty)$ and the spatial projection of the graph is
a homeomorphism. Let $j_R:\mathcal L\to\Sigma_R$ be the map given
by $X(p,R)$. For any prescribed $\nu>0$, we have
\begin{equation}\label{gt:link}
  (1-\nu)^2 R^2\gamma
       \le j_R^* g_\varepsilon\le (1+\nu)^2 R^2\gamma
\end{equation}
by taking $R$ large and then $\varepsilon$ small in the formula
for $g_0$ and its perturbation. The constants may depend on the
fixed smooth convex body. Note that the centers $j_R(p_i)$ of
the balls have spatial coordinates differing from the cone
coordinates $R n^{\rm sp}(p_i)$ by $p_i^{\rm sp}$. This bounded
term matters here since the error allowed in the radius is
additive and can be arbitrarily small.

\medskip
\emph{A frame parallel along the rays.}
For the boundary correction we first take $R$ large and then
$\varepsilon$ small. We use the vanishing of the radial
curvatures before perturbing the metric. Let $U=\partial_s$
on the open exterior. For $g_0$ this field is parallel along
each ray and $R^{g_0}(w,U)U=0$, as one sees from the Jacobi
fields $(I+sB)X$. In the parallel trivialization along the ray
the tangential part of $\nabla U$ is $B(I+sB)^{-1}$. Hence
$\operatorname{Hess}_{g_0}s\ge0$ and $|\nabla U|\le C/s$.

Let $E(p,s)$ be the smooth orthonormal frame obtained by parallel
transport along the rays of an orthonormal frame of
$T\Sigma\oplus\mathbb R$. The latter exists by the ambient
trivialization and orthonormalization. We regard $E(p,s)$ as
an isometry from Euclidean $\mathbb R^n$ onto the tangent space
of the graph. In the coordinates $(p,s)$ the horizontal component
of the frame is obtained by applying $(I+sB)^{-1}$ to its initial
horizontal component, while the radial components remain unchanged.
For any fixed $0<d<1$, on the annulus $dR\le s\le3R$ we have
\[
 |\nabla E|\le C_d/R,\qquad
 |\nabla^2 E|+|R^{g_0}|\le C_d/R^2.
\]
Indeed, in the coordinate $t=s/R$ the metrics $R^{-2}g_0$ converge
smoothly to $\mathrm dt^2+t^2g_\Sigma(B\cdot,B\cdot)$ on a
fixed annulus, and the orthonormal frame $R E$ is uniformly
bounded with all its derivatives there. The limiting metric is
nondegenerate since we fix the smooth strictly convex body $Q$
before letting $R$ tend to infinity.

Let $\eta=\nu/100$. For $d>0$ sufficiently small, we choose a
smooth nonnegative nondecreasing convex function $h$ which
vanishes on $(-\infty,d]$, is linear starting at $2d$, and
satisfies $h(1)=1$ and $h'(1)\le1+\eta$. For instance, we can
integrate a smooth increasing cutoff function and normalize the
integral, using the inequality $(1-2d)^{-1}\le1+\eta$. We multiply
$h$ by a smooth nonnegative cutoff function which is identically
one up to $2$ and vanishes from $3$ on. Denote the resulting
function by $h_c$. On the exterior we define
\[
    H(y)=h_c(s(y)/R),\qquad
    \mathcal A(q,y)=H(y)E(y)E(q)^{-1}
\]
and extend both by zero across $Q$. After perturbing the metric,
we keep the same smooth coefficients in the spatial coordinates.
By construction $\mathcal A(q,q)=I$.

On the annulus $dR\le s\le2R$ the unperturbed graph metric satisfies
\begin{equation}\label{gt:frame}
 \|\mathcal J^{g_0}_v\mathcal A\|_{\rm op}
 \le \operatorname{Hess}_{g_0} H(v,v)
     +R^{-2}\big(\tfrac{\eta}{4}|v|^2+C_\eta |v_\perp|^2\big),
 \qquad v_\perp=v-\langle v,U\rangle U .
\end{equation}
Indeed, $\operatorname{Hess}_{g_0}H\ge0$ there and its coefficient
$E(y)E(q)^{-1}$ is an isometry. The mixed term is bounded by
$C R^{-2}|v||v_\perp|$ since $\nabla_U E=0$. The remaining
Hessian and curvature terms vanish on $(U,U)$ and satisfy the
same bound by the frame estimates. Applying Young's inequality
gives \eqref{gt:frame}. On $2R\le s\le3R$ the second cutoff
varies. Here the left hand side and the absolute value of the
Hessian of $H$ on the given vector are both bounded by
$C R^{-2}|v|^2$. These constants are independent of $R$ and $q$.

\medskip
\emph{Construction of the convex correction.}
We now use the perturbed metric on $Y$, denoted by $g_\varepsilon$,
and write $d_Y$ for its distance. For $q=X(p,R)$ take the complete
unit speed $g_\varepsilon$-geodesic $\gamma_q$ with $\gamma_q(R)=q$
and direction $U(q)$ normalized in this metric. For fixed $R$,
on $[1,4R]$ this geodesic converges to $t\mapsto X(p,t)$ as
$\varepsilon\to0^+$, uniformly in $p$ together with its velocity.
Indeed, the metrics converge smoothly on compact subsets of
the open exterior, so we can use continuous dependence of the
geodesic equation on the metric and initial data. In particular,
$\gamma_q(1)$ stays in a bounded set independent of $R$ if we
take $\varepsilon$ sufficiently small for each $R$. Write
$r_o(y)=d_Y(o,y)$. On the exterior, $s\le d_{g_0}(o,y)\le s+C$
since the radial parameter is the distance to the body and
$\Sigma$ is compact. Taking $\varepsilon$ smaller, we have
$s-1\le r_o\le s+C+1$ up to $s=4R$.

We want a smooth function vanishing precisely on the forward
ray starting at parameter one. Pick a smooth convex function
$j$ on $\mathbb R$ vanishing on $[1,\infty)$ with $j''(t)>0$
for $t<1$, and set
\[
             P_q(y)=\min_{t\in\mathbb R}
                 \{d_Y(y,\gamma_q(t))^2+j(t)\}.
\]
For $L>1$ sufficiently large, $r_o^2,P_q<L^2/4$ on a fixed
neighborhood of $\overline D$, uniformly in the parameters and
in $q$. For the second bound take $t=1$ in the minimum.
Both functions are smooth, the second jointly in the spatial
variable and $q$. Indeed, the second derivative of the expression
being minimized with respect to the parameter is at least two by Hessian comparison.

We have
\begin{equation}\label{gt:index}
 \tfrac12\operatorname{Hess}r_o^2\ge g_\varepsilon,\qquad
 \tfrac12\operatorname{Hess} P_q(v,v)\ge
                    |v-\langle v,U_q\rangle U_q|^2 ,
\end{equation}
where $U_q$ denotes the unit tangent vector to the geodesic at
the minimizing parameter, parallel transported to $y$. The first
inequality is Hessian comparison. For the second, differentiate
half the expression being minimized twice in the direction
$(v,t')$, where $t'$ is the derivative of the minimizer. The
first derivative in $t$ vanishes at the minimum, so the second
derivative of the minimizer drops out. Using the index form for half
the squared distance, we obtain the lower bound
$|v-t'U_q|^2+j''(t)(t')^2/2$. Indeed, since the curvature is
nonpositive, the index form dominates the integral of the
squared norm of the covariant derivative of the variation field
along the joining segment. Apply Cauchy--Schwarz after parallel
translation. The bound also holds for a segment of length zero.

In fact the Hessian of $P_q$ is positive definite wherever
$P_q>0$. If it vanished on a nonzero vector, the variation
field would be parallel, $t'\ne0$ and $j''(t)=0$. Thus $t\ge1$
and $j(t)=j'(t)=0$. The joining segment would then have positive
length and meet the geodesic orthogonally. Strict negativity
of the curvature makes the index form positive on a nonzero
parallel field orthogonal to this segment, a contradiction.

Suppose that $dR\le s\le2R$ and $P_q\le L^2+1$. The minimizing
parameter lies in $[1,4R]$ for all sufficiently large $R$.
Indeed, $j(t)\le L^2+1$ bounds $t$ from below, while
$|t-1|=d_Y(\gamma_q(t),\gamma_q(1))$ differs from $r_o(y)$ by
at most a fixed constant. Now $U_q$ differs from $U$ by
$O((L+1)/R)+o_\varepsilon(1)$, the last term tending to zero
for fixed $R$. At the minimizing parameter the velocity of the
geodesic is close to $U$ by continuous dependence. The joining
segment has length at most $L+1$ and stays in $dR/2\le s\le 3R$
by the bounds for $r_o$. Parallel translation along it introduces
an error of at most $O((L+1)/R)+o_\varepsilon(1)$ by the bound for $\nabla U$.
Taking $R$ large and then $\varepsilon$ small in \eqref{gt:frame},
we obtain on this region
\[
 \|\mathcal J_v\mathcal A\|_{\rm op}\le
 \operatorname{Hess} H(v,v)+R^{-2}
  \left(\eta |v|^2+2C_\eta |v-\langle v,U_q\rangle U_q|^2\right)
\]
with respect to the perturbed metric.

Let $\psi$ be a smooth convex nondecreasing function which
vanishes on the nonpositive real axis and whose derivative is
identically one on the interval from one to infinity. We fix
$K>(\eta+C_\eta)L^2+1$ independent of $R$ and define
\begin{align*}
 \Psi(q,y)={}&H(y)+R^{-2}\psi(\eta r_o^2+C_\eta P_q-K)\\
   &+C_*\big(\psi(P_q-L^2)+\psi(r_o^2/R^2-9/4)\big).
\end{align*}
For large $R$ the derivative of the convex function in the first line
equals one throughout $dR\le s\le3R$. Thus on the region just
considered the Hessian of the first line suffices by \eqref{gt:index}.
Where $P_q\ge L^2+1$ on this compact annulus, the first term in
parentheses on the second line has positive definite Hessian.
On $2R\le s\le3R$ the second term has positive definite Hessian.
Now use compactness in $q,y$ to obtain \eqref{gt:hess} by taking
$C_*$ large after fixing $R,\varepsilon$. Outside the annulus
both $H$ and $\mathcal A$ vanish and the remaining terms are
convex. All the terms vanish near $\overline D$.

Note that both terms multiplied by the large constant vanish
near $q$. At this point $P_q$ has zero gradient and
$r_o(q)\le R+C+1$. Since $|\nabla s|\le1+\eta$ at $q$ for small
$\varepsilon$, we obtain
\[
 |\nabla_y\Psi(q,q)|\le
    \frac{(1+\eta)^2}{R}+\frac{2\eta(R+C+1)}{R^2}
      \le\frac{1+\nu}{R}.
\]
This completes the proof of the proposition.
\end{proof}

\begin{corollary}\label{gt:columns}
Let $q:X\to\Sigma_R$ be a smooth map from a compact Riemannian
manifold and let $W:T X\to q^*TY$ be a smooth bundle map.
Let $m(x)\ge S(W_x)$ be a smooth upper bound for the trace norm. Set
\[
 A(x,y)=\mathcal A(q(x),y)\circ W_x,\qquad
 \Phi(x,y)=m(x)\Psi(q(x),y).
\]
Then $A(x,q(x))=W_x$, the kernel of $W_x$ is contained in the
kernel of $A(x,y)$ for each $y$, and
\[
 S(\mathcal J_v A)\le\operatorname{Hess}_y\Phi(v,v),\qquad
 |\nabla_y\Phi(x,q(x))|\le(1+\nu)m(x)/R .
\]
\end{corollary}
\begin{proof}
Apply \eqref{gt:hess}, \eqref{gt:grad} and the ideal property
$S(CW)\le\|C\|_{\rm op}S(W)$ of the trace norm. A smooth uniform
approximation plus a small constant gives a smooth upper bound
with arbitrarily small additive error. In particular, if $q=j_R\circ\omega$ and
$W=\mathrm dj_R\circ D$, we may take $m=R(1+\nu)\mu$ for any
smooth $\mu\ge S_\gamma(D)$ by \eqref{gt:link}.
\end{proof}
\section{Smoothing the source and estimating the boundary map}\label{gs:source}

\begin{proposition}\label{gs:prop}
Under the assumptions of Theorem~\ref{g:main}, for each test
region $D$ we can choose the data in Proposition~\ref{gt:prop}
so that there exist smooth star-shaped domains
$\Omega\subset M^\circ$ converging to $M$ and smooth maps
$q:\partial\Omega\to\Sigma_R$ of degree one about every point
of $D$ such that
\begin{equation}\label{gs:wall}
                 (1+\delta/4) S(\dd q)/R<H_{\partial\Omega}.
\end{equation}
The domains converge in Hausdorff distance and in volume, and
their boundary measures converge under radial identification.
On each compact subset of the relative interior of a codimension one face $M_i$,
the boundaries converge in $C^1$ and the maps $q$ are eventually
constant with value $q_i$.
\end{proposition}

We first construct the rounded domains $M_h$ and maps
$\omega_h:\partial M_h\to\mathcal L$ of degree one satisfying
\[
                     (1+\delta/4)(1+\nu)S_\gamma(d\omega_h)< H_{\partial M_h}
\]
pointwise. Here $H$ is the trace of the second fundamental form
for the unit outer normal, so that convex spheres have positive
mean curvature. We first fix a small $\varepsilon>0$ and let
$h\to0^+$. Letting $\varepsilon$ tend to zero afterwards gives
convergence to $M$ in volume and in Hausdorff distance.

\subsection{A common hemisphere for the normals along a face}

We use the same letter $E$ for corresponding faces of the two
polytopes. We start with the original target polytope. In this
subsection $n_i$ is the unit outer normal before the displacement
of the supporting hyperplanes in Section~\ref{gt:sec}.
For a nonempty proper face $E$, pick a point $p$ in its relative
interior. The Minkowski unit outer normals $n_i$ to the incident
codimension one faces belong to the Euclidean space $p^\perp$. Since one can
move strictly inward at $E$, these normals lie in an open
hemisphere. Hence the point of their convex hull nearest the
origin is nonzero and has positive inner product with each
normal. Perturb the point slightly to make all the coefficients
in the convex combination positive. Normalizing gives a vector
$c_E$ in the relative interior of the spherical normal cone
$K_E$. For some $c>0$ independent of the face we have
\[
          \langle c_E,v\rangle\ge c\qquad (v\in K_E).
\]
Indeed, each $v$ is a nonnegative linear combination of the
unit normals with sum of coefficients at least one. Since the
inner product on their span is fixed, both the cone and the
choice of center are independent of $p$. Note also that
$c_G\in K_E$ whenever $G\supset E$.

As before, a bar denotes the point of $\mathcal L$ on the
spatial ray of a spacelike unit vector. For sufficiently small
inward displacement and then sufficiently small smoothing scale,
there is a $\sigma>0$ such that
\[
           d_\gamma(\bar c_E,\bar v)\le\pi/2-2\sigma
                        \qquad(v\in K_E).
\]
Indeed, join $c_E$ to $v$ by the short great circle arc in
$K_E$. The normals along this arc have a common point of support.
Thus the support function of the original Klein polytope on the
spatial projection of the arc equals its time component. At each
interior point, differentiating the supporting inequality at
equality gives the same derivative for all maximizers. The
lengths of the lifted arcs therefore converge to the spherical
length as the displacement and the smoothing scale tend to zero,
as in the preceding section. This proves the bound for fixed
$v$. To obtain uniformity, use compactness of the finitely many
cones $K_E$ and the uniform upper bound for the link metrics
in spatial ray coordinates. Recall that differentiating the
normalization to $r=1$ gives this bound since the slopes of the
support functions stay uniformly below one and $r\asymp|z|$.

For fixed positive displacement, taking the smoothing scale small
also gives the strict comparison for adjacent codimension one faces in
Proposition~\ref{gt:prop}. By convergence of the normals to these faces,
we may take the points $p_i$ there to satisfy
$d_\gamma(p_i,\bar c_i)<\sigma$. We will contract the map near
each face inside a common ball. In particular we need $p_i\in B_E$
whenever the corresponding codimension one face contains $E$.
The same ball $B_E$ must work for all such faces.

Take $B_E$ to be the closed ball about $\bar c_E$
of radius $\pi/2-\sigma$ in the link. The inclusion follows from
the two preceding estimates. The ball is geodesically convex,
and the radial contraction towards $\bar c_E$ by any fixed factor
$s\in[0,1]$ is distance nonincreasing. Indeed, since
the completed cone is CAT$(0)$, the link is CAT$(1)$ for triangles
of perimeter less than $2\pi$. The center and any two points of
the ball form a triangle of perimeter less than $2\pi$. Comparison
with the corresponding triangle on the unit sphere gives convexity.
For the contraction, use the Gauss lemma and Hessian comparison
$\operatorname{Hess}d\ge\cot(d)(\gamma-\mathrm d d\otimes\mathrm d d)$
at distance less than $\pi/2$ from the center. Up to this distance
the lengths of the angular Jacobi fields vanishing at the center
are nondecreasing along radial geodesics. In the radial direction
the differential multiplies lengths by $s$. Thus its operator
norm is at most one.

For each pair of adjacent codimension one faces $i,j$ join $p_i$ to $p_j$
by a smooth path, constant near both ends. We parametrize it
on an interval of length $\beta_{ij}$, the exterior dihedral
angle of the source, with speed at most $1-\tau$, where
$\tau=5\delta$. The strict distance comparison leaves room to
reparametrize the unique minimizing geodesic in this way.
By convexity the path lies in $B_E$ whenever both faces
contain $E$.

\subsection{A radial deformation of the source}

Take Klein coordinates $x$ centered at an interior point of the
source. Write $s_i(x)=\langle (1,x),A_i\rangle$, where $A_i$
are the unit outer Minkowski normals to the codimension one faces. Let $Z_k$
be the union of all faces of codimension at least $k$, put
$R_k=d(x,Z_k)$ in the Euclidean metric and write $Z=Z_3$.
Here the pairing in $s_i$ is Lorentzian and $A_i$ is the unit
normal to the supporting hyperplane in the hyperboloid model.

We first smooth the source by setting
\[
       M_h^0=\{x:F_h(x)=\mathcal R_h((s_i(x))_i)\le0\},
\]
where $\mathcal R_h$ is the convolution of the maximum function
with a product of smooth even probability densities with
support $[-h,h]$. The convolution is convex and lies between
the maximum and the maximum plus $h$. It agrees with the maximum
where only one index contributes. Its partial derivatives
$\lambda_i$ are nonnegative, sum to one and vanish unless
$s_i\ge\max_j s_j-2h$. Thus $M_h^0\subset M$ and on its boundary
the radial derivative $dF_h(x)[x]=\sum\lambda_i(s_i(x)-s_i(0))$
has a uniform positive lower bound for all small $h$. This gives
a smooth star-shaped boundary whose radial identification with
$\partial M$ moves points by $O(h)$.

Denote its hyperbolic mean curvature by $H_0$. In Klein
coordinates the Christoffel term on a pair of equal tangent
vectors is parallel to the vector. Hence the second fundamental
form is the ordinary Hessian of the defining function on the
tangent plane divided by the hyperbolic dual norm of its
differential. In particular, it is nonnegative.

Near a face of codimension at least three we need extra mean
curvature to absorb the derivative of the cutoff used to deform
the boundary map. We construct a smooth function $f_h$ near $M$
with uniformly bounded value and gradient. For every hyperplane
$V$ of dimension $n-1$ and every metric $b$ on $V$ uniformly
comparable to the Euclidean metric with fixed comparison constants,
we require
\begin{equation}\label{gs:trace}
             \operatorname{tr}_b D^2 f_h|_V
                         \ge c_0(1+(R_3+h)^{-1})\quad (x\in M).
\end{equation}
For each face $E$ of codimension $k\ge3$, denote by $d_E$ the
Euclidean distance to its affine span and by $\pi_E$ the
orthogonal projection onto this span. Put $t_E=(d_E^2+h^2)^{1/2}$.
At a vertex take $f_E=t_E$. For a positive-dimensional face
pick a smooth function $\varepsilon_E$ on $E^\circ$ comparable
to the distance to $\partial E$ and satisfying
$|D^j\varepsilon_E|\le C\varepsilon_E^{1-j}$ for $j=1,2$.
For instance, take the reciprocal of the sum of the reciprocals
of the distances, in the affine span of the given face, to the
hyperplanes supporting its own codimension one faces. Set
\[
 f_E=t_E\chi\big(t_E/(a\varepsilon_E(\pi_E x))\big)
\]
over $E^\circ$ and extend it by zero elsewhere. Here $a>0$ is
fixed and $\chi$ is a smooth cutoff function with values in
$[0,1]$, equal to one up to one and vanishing from two on.
The functions and their gradients are uniformly bounded.

Where the cutoff equals one, $D^2 t_E$ is nonnegative and has
eigenvalue $1/t_E$ in at least $k-1$ directions. At least
$k-2\ge1$ of these directions remain on any hyperplane. This is
where we use the codimension assumption. Where the cutoff varies,
the Hessian has norm at most $C/t_E$ and $R_{k+1}\le C t_E$.

We use the terms from faces of higher codimension to absorb
the cutoff errors in \eqref{gs:trace}. Start with the sum over
vertices and proceed by descending induction from $k+1$ to $k$.
Add the sum over faces of codimension $k$ to a sufficiently large
multiple of the function from the previous step. By the two
estimates on the support of the cutoff derivatives, we can
absorb all the negative terms there and keep half of the
previous lower bound.

Suppose a nearest point in $Z_k$ lies in the relative interior
of a face of codimension $k$. Then $d_E$ equals $R_k$ and the
orthogonal projection is this nearest point. Either the term
for this face contributes at least $c/(R_k+h)$ or
$R_{k+1}\le C(R_k+h)$, in which case the previous lower bound
suffices. If a nearest point lies in $Z_{k+1}$, we apply the
induction hypothesis directly. Adding $|x|^2$ gives
\eqref{gs:trace} with all coefficients independent of $h$.

Let us now deform $M_h^0$ by the radial map
$P_h(x)=(1-\varepsilon f_h(x))x$ and denote its image by $M_h$.
For all sufficiently small $\varepsilon$, this map is a
diffeomorphism onto its image, since it is uniformly $C^1$ close
to the identity and $M$ is convex. The differential distorts
hyperbolic lengths by a factor of $1+O(\varepsilon)$. Let $n_y$
denote the outward unit normal with respect to the hyperbolic
metric at $y=P_h(x)$. Then $g_y(n_y,x)\ge c>0$, since
$dF_h(x)[x]$ is bounded below by a positive constant. More
precisely, the pullback $g_y(n_y,DP_h\,\cdot)$ of the unit
conormal is the unit conormal before the deformation multiplied
by a positive factor $1+O(\varepsilon)$.

Consider the ordinary acceleration of the images of curves on
the original boundary. Again the Christoffel term is tangent
in Klein coordinates. Thus the pullback of the new second
fundamental form is the old one multiplied by $1+O(\varepsilon)$
plus
\[
               \varepsilon g_y(n_y,x) D^2 f_h+O(\varepsilon)I.
\]
The error comes from the terms involving
$Df_h\otimes I+I\otimes Df_h$. In fact, it is of order
$O(\varepsilon^2)$, since $g_y(n_y,v)=O(\varepsilon)|v|$ for
every vector $v$ tangent to the boundary before the deformation.
We now take the trace with respect to the pullback of the new
metric, which is uniformly comparable to the Euclidean metric.
By the nonnegativity of the original second fundamental form and
\eqref{gs:trace}, for any fixed sufficiently small $\varepsilon$
we have
\begin{equation}\label{gs:mean}
 H_{\partial M_h}(P_h(x))\ge (1-C\varepsilon)H_0(x)
                     +c\varepsilon(1+(R_3+h)^{-1}).
\end{equation}
We use the coordinates before the deformation for all cutoffs,
even though the neighborhoods of faces of different codimensions
have different scales.

\subsection{The boundary map near the codimension two faces}

We construct the map on $\partial M_h^0$. We will repeatedly use
the following observation. If a point of $M$ is within distance
$t$ of several closed faces, then for all sufficiently small $t$
these faces intersect and the point is within distance $Ct$ of
the intersection. It suffices that the deficits in the affine
inequalities for the incident codimension one faces be at most $t$.

Indeed, write the point as a convex combination of vertices.
The strictly positive deficits at the vertices have a positive
lower bound. Thus the vertices at which any one of the equalities
fails have total weight $O(t)$. Renormalizing the remaining
weights gives a point in the intersection. The distance assertion
follows since each face is the common zero set in the polytope
of the defining functions of the codimension one faces containing
it. In particular, outside
$R_3\le C h$ the smoothed maximum involves either a single
codimension one face or two adjacent codimension one faces.

Where only one face contributes, take the constant value $p_i$.
Where two adjacent faces $i,j$ contribute, write
$\lambda=\lambda_i$, $1-\lambda=\lambda_j$ and $s=s_i-s_j$.
By convexity and translation invariance of the weights
of the smoothed maximum, $d\lambda=b\,ds$ for some
$b\ge0$ and $D^2 F_h=b\,ds\otimes ds$. Write $\beta=\beta_{ij}$
and set
\[
       Q^2=\lambda^2+(1-\lambda)^2+2\lambda(1-\lambda)\cos\beta .
\]
Let $t(\lambda)$ be the angle of the normalized vector
$(1-\lambda)u_j+\lambda u_i$ with $u_j$, where the two unit
vectors in a Euclidean plane make an angle $\beta$. Then
$t'=\sin\beta/Q^2$. We traverse the path from $p_j$ to $p_i$
with parameter $t(\lambda)$. Since the path is constant near
both ends, the map is smooth across the two joins.

We compare the angular velocity with the mean curvature
before the radial deformation. Write $c(x)=\sqrt{1-|x|^2}$.
Along the common codimension two face the hyperbolic gradients of $s_i,s_j$
have norm $c(x)$ and make an angle $\beta$, since $s_i/c(x)$
and $s_j/c(x)$ are the support functions in the hyperboloid
model. Where both defining functions contribute, the distance
to this codimension two face is bounded by a constant times
the smoothing scale. Thus the
formulas for the norms and inner product hold up to $O(h)$.
Projecting onto the orthogonal complement of $dF_h$ gives
\[
 |dF_h|=c(x) Q+O(h),\qquad
 |d_\partial s|=c(x)\sin\beta/Q+O(h).
\]
For the second equality one can also compute the area of the
parallelogram spanned by the two gradients. Now
\[
  H_0=b|d_\partial s|^2/|dF_h|,\qquad
  |d_\partial t|=b|d_\partial s|\sin\beta/Q^2
                  \le(1+Ch)H_0.
\]
Both terms have the same nonnegative factor. By the speed bound
on the path, the trace norm of the boundary differential is at most
$(1-\tau)(1+Ch)H_0$, even where $b=0$.

\subsection{Extension to faces of higher codimension and the degree of the map}

We fix the exponents
\[
      1>\alpha_3>\beta_3>\alpha_4>\beta_4>\cdots>
                         \alpha_n>\beta_n>0.
\]
Before the radial deformation our map is defined near
$\{R_3\ge h^{\alpha_3}\}$. Suppose we have defined it near
$\{R_k\ge h^{\alpha_k}\}$. We extend it to a neighborhood of
$\{R_{k+1}\ge h^{\alpha_{k+1}}\}$, understood as the whole
boundary when $k=n$.

Except at the last step, we work in $R_{k+1}>h^{\alpha_{k+1}}/2$.
At any point there with $R_k\le h^{\beta_k}$, exactly one face
of codimension $k$, say $E$, is within this distance. The nearest
point lies in its relative interior and $R_k=d_E$. Otherwise
the observation in the preceding subsection would give
$R_{k+1}\le C h^{\beta_k}$, contrary to the choice of exponents.

Every face used so far to define the map at this point contains
$E$. Indeed, if one such face $G$ did not contain $E$, the
intersection would be empty or contained in $Z_{k+1}$. But
$d(x,G)\le C h^{\beta_k}$ by the choice of exponents and the
initial bounds for the deficits in the inequalities defining
the codimension one faces. The same observation
rules out both possibilities.

Hence in the transition region from $h^{\alpha_k}$ to $h^{\beta_k}$
the map takes values in $B_E$. Indeed, each center $\bar c_G$
and each value $p_G$ prescribed on a codimension one face used
here corresponds to a face with $G\supset E$ and hence belongs
to the ball. By convexity each geodesic interpolation stays
in the ball. We replace the value $u(x)$ by
\[
 \exp_{\bar c_E}\big(\eta_k(R_k)\log_{\bar c_E} u(x)\big),
 \qquad
      |\eta_k'(t)|\le C/(t|\log h|),
\]
where $\eta_k$ is a smooth cutoff in the logarithm of the
radius, zero near the lower endpoint and one near the upper
endpoint. Extend by the constant $\bar c_E$ on the inside and
keep the old map on the outside. The new map is smooth.

For fixed cutoff parameter, contraction does not increase
the trace norm of the differential. Differentiating the cutoff
gives a term of rank at most one with norm bounded by
$C/(R_k|\log h|)$ in the transition region. This is at most
$C'/((R_3+h)|\log h|)$ since $R_k\ge R_3$ and $R_k\gg h$ there.

Transporting the map to $\partial M_h$ by $P_h$ gives a map
$\omega_h$ satisfying
\[
 S_\gamma(d\omega_h)(P_h x)\le (1+C\varepsilon)
   \left((1-\tau)(1+Ch)H_0(x)+
               \frac{C}{(R_3(x)+h)|\log h|}\right).
\]
Since $(1+\delta/4)(1+\nu)(1-5\delta)<1-4\delta$, first take
$\varepsilon$ small compared with $\tau$, and then $h$ so small
that the reciprocal of the absolute value of its logarithm is small
compared with $\varepsilon$.
The last term is then absorbed by the extra mean curvature
in \eqref{gs:mean}. This gives the strict comparison with
$H_{\partial M_h}$ everywhere.

To compute the degree, identify both rounded boundaries with
$\partial M$ by radial projection and $P_h$. On the barycentric
subdivision of $\partial M$, send the barycenter of each face
$E$ to the spatial ray of $c_E$. On each simplex corresponding
to a flag of faces, take the barycentric combination of the
spatial vectors and normalize to $r=1$.

This gives a homeomorphism onto the link. Indeed, the spatial
components of the normals to the original codimension one faces
of the target are positive
multiples of the Euclidean outer normals in the Klein model.
Our chosen rays lie in the relative interiors of the corresponding
normal cones. Subdivide each cone of the normal fan by joining
its interior ray to each simplex of the subdivided boundary.
Intersecting each pointed cone with a compact affine section
and arguing by induction on dimension, we see that the resulting
simplices correspond precisely to flags of faces.

Let $E$ be the smallest face of a flag. The homeomorphism sends
the corresponding closed simplex into the spatial ray image of
$K_E$, hence into $B_E$. Every point of the simplex lies in the
relative interior of a face of the flag containing $E$. Thus the simplex
has positive distance from each face that does not contain $E$.
For small $h$ the construction on this simplex uses only
centers $\bar c_G$ and prescribed values $p_G$ for which
$G$ contains $E$.
Indeed, the initial radial identification moves points by $O(h)$
and all the subsequent neighborhoods shrink to their respective
faces. Thus our boundary map also takes values in $B_E$, even
though the homeomorphism uses the original normal rays at the
barycenters of the codimension one faces. The two values are at distance less than
$\pi$ at every point. Joining them by the unique minimizing
geodesic gives a continuous homotopy on the whole boundary.
Hence the absolute value of the degree is one.

To determine the sign, consider a flag
$E_0\subset\cdots\subset E_l$. Divide the unit interval into
consecutive subintervals of lengths given by the barycentric
coordinates of a point in this simplex, in the order of the
flag. Give each target face barycenter in Klein coordinates
weight twice the length of the intersection of its subinterval
with $[0,1/2]$. Give the corresponding spatial normal vector
weight twice the length of the intersection with $[1/2,1]$.
The two affine combinations define a pair $(x',v')$ depending
continuously on the point and agreeing on common subflags.

The two halves of the interval have been chosen so that every
face contributing to $x'$ is contained in every face contributing
to $v'$. Thus $x'\cdot v'>0$, since the origin is interior to
the target and each normal supports its face. Linear interpolation
therefore gives a homotopy of the two spatial rays. Interpolate
each set of weights back to the original barycentric coordinates.
The first vector stays in a single proper face. The second is
always a convex combination of nonzero vectors in one pointed
normal cone. Thus neither vector passes through the origin.
Thus the homeomorphism onto the link has the same degree as
the barycentric homeomorphism of the marking followed by radial
projection.

The domain $M_h\subset M^\circ$ is star-shaped. Its radial
boundary function differs from that of $M$ by $O(\varepsilon+h)$,
giving convergence in measure and in volume in the indicated
limit. On each compact subset of the relative interior of a
codimension one face, the first smoothing leaves the face
unchanged and the boundary map equals $p_i$ for all small $h$. The radial
deformation changes the boundary in $C^1$ by $O(\varepsilon)$
and leaves the map constant there. Choosing $h$ sufficiently
small at each step as $\varepsilon\to0^+$ gives the asserted
convergence on every such compact subset.

On the smoothed boundary we set $q=j_R\circ\omega_h$.
By \eqref{gt:link} we have
$(1+\delta/4)S(dq)/R<H_{\partial M_h}$.
On each compact subset of the relative interior of the
corresponding codimension one face, $q=q_i$ for all sufficiently small $h$.
Since $j_R$ parametrizes the enclosing sphere in
Proposition~\ref{gt:prop}, with the compatible orientation the
boundary map has degree one about every point of $D$.

\smallskip
For convergence of the boundary measures under radial
identification, recall that $d F_h(x)[x]$ has a uniform positive
lower bound and the gradients are uniformly bounded above.
Thus the radial functions are uniformly Lipschitz. Their
derivatives converge in the relative interiors of the codimension one faces
and the length distortion of the final deformation tends to
one. Now apply the area formula and dominated convergence.

The sign of the degree is the same throughout the exhaustion,
since the homeomorphism defined by the original spatial rays is
fixed. The parametrization $j_R$ induces the same orientation as
the spatial rays. To see this, we follow the hypersurfaces
$X(p,s)$ outwards, project to the spatial coordinates and
normalize radially as $s\to\infty$.
This proves Proposition~\ref{gs:prop}.\hfill$\square$
\section{The Dirichlet problem for the corrected differential}\label{ga:section}

Fix the target, the smooth domain $\Omega$ and the boundary map
$q:\partial\Omega\to\Sigma_R$ of Proposition~\ref{gs:prop}. We want
the differential entering the variational problem to vanish on
vectors tangent to the boundary. For this we subtract a one-form
extending the tangential differential of the boundary map. To
control the second derivatives of this one-form in the interior,
we use the strict inequality \eqref{gs:wall} to choose a convex
correction to the threshold at the same time. We fix all the
smooth coefficients below before taking the threshold large.

\subsection{The boundary correction}
Along the boundary, define $D_x:T_x\Omega\to T_{q(x)}Y$ by
$D_x|_{T_x\partial\Omega}=\dd q$ and $D_x\nu=0$. By the strict
inequality we can pick a smooth function $\mu$ on the boundary
with $S(D_x)<\mu<RH/(1+\delta/4)$. In a tubular neighborhood of the
boundary, extend $q,\mu$ constantly along the normal geodesics
and extend $D_x$ by parallel translation in the domain. Let
$0\le\zeta\le1$ be a smooth cutoff function supported in this
neighborhood and equal to one on the boundary. Set
\[
 A(x,y)=\zeta(x)\mathcal A(q(x),y)D_x,\qquad
 \Phi(x,y)=\zeta(x)\mu(x)\Psi(q(x),y)+\Xi(x,y).
\]
We extend both terms containing the cutoff function by zero.
Here $\Xi\ge0$ is smooth, convex in $y$ and vanishes near
$\overline D$ in the target and near the boundary in the domain.
For the volume comparison alone we can take it to be identically
zero.

By the ideal property of the trace norm and \eqref{gt:hess},
\begin{equation}\label{ga:jacobi}
  \Hess_y\Phi(v,v)\ge S\big(\xi\mapsto
       \mathcal J_v [A(x,\cdot)\xi]\big).
\end{equation}
On the boundary we have
\begin{equation}\label{ga:wall}
 A(x,y)\nu=0,\quad A(x,q)|_{T\partial\Omega}=\dd q,\quad
                 |\nabla_y\Phi(x,q)|<H .
\end{equation}
Note that both $A$ and $\Phi$ vanish for all target points in a
neighborhood of $\overline D$.

\subsection{Existence of a minimizer}
Fix $o\in D$ and let $V(y)=d_Y(o,y)^2/2$. Write
$B=\dd u-A(x,u)$. We minimize
\begin{equation}\label{ga:density}
 \int_\Omega \left[
 \tfrac12\left(|B|^2+L^2-(L-\Phi(x,u)-S(B))_+^2\right)+k V(u)
                  \right]\dV
\end{equation}
among maps with boundary values $q$. We first take $k$ sufficiently
large and then take $L$ sufficiently large. On a compact subset
of the target where $T=L-\Phi>0$, the integrand equals
$E_T(B)+(L^2-T^2)/2+kV$, where $2E_T(B)=
|B|^2+T^2-(T-S(B))_+^2$. On the set $S(B)+\Phi>L$, the term
involving the positive part vanishes and the integrand is
quadratic in the differential. We call this set the high phase.

Choose a closed ball centered at $o$ containing in its interior
both the image of the boundary map and the support of $A$ in the
target variable. Radial projection onto this ball does not increase
the energy. Indeed, outside the open ball, $A=0$ and the projection
is distance nonincreasing. Also the nonnegative convex function
$\Phi$ vanishes at $o$, so radial projection does not increase
it. The integrand is nondecreasing in $\Phi$ even when
$T\le0$.

Take $L>\max\Phi$ on this ball and minimize among $W^{1,2}$ maps
into the ball. Extending the boundary map in logarithmic coordinates
gives a smooth comparison map. Since the integrand is bounded below
by $|\dd u|^2/4-C$, a subsequence of any minimizing sequence
converges weakly and also strongly in $L^2$ locally. The limit
takes values in the ball and has the prescribed trace by continuity
of the trace operator.

\subsubsection*{Lower semicontinuity}
For $T>0$, $\|P\|_{\op}\le1$ and $t\ge T$, we have
\begin{equation}\label{g:minor}
 E_T(B)\ge \tfrac12(T^2-t^2)+tP:B-
        \langle\Lambda^2 P,\Lambda^2 B\rangle .
\end{equation}
Indeed, twice the difference of the two sides is
\[
 |B|^2-\tr((P^*B)^2)+(t-P:B)^2-(T-S(B))_+^2\ge0 .
\]
Here we used the formula for the second elementary symmetric
function of $P^*B$. Equality holds for a polar contraction and
$t=\max(T,S(B))$, as in \cite[(3.1)]{Nifa}.
For fixed $x,y$, addition of a fixed matrix and multiplication
on either side by fixed matrices express each second minor as an
affine function of the entries and second minors of the original
matrix. Thus the integrand is a supremum of affine functions of
the entries and second minors of the coordinate differential.

In an interior chart of the domain and global spatial coordinates
on the target, write $f(x,y,B')$ for the integrand including the
volume density, with $B'$ the coordinate derivative. For a minimizing
sequence $u_m$ with weak limit $u$, pass to a subsequence and let
$\mu$ and $\sigma$ be the weak limits of the energy measures and of
$(1+|Du_m|^2)\dd x$, respectively.

We project the maps to a small ball before freezing the coefficients.
Fix $y_0$ in the closed ball chosen above. For $0<d<1$, let
$v_m$ be the nearest point projection of $u_m$ onto the closed ball
centered at $y_0$ with radius $d$. Each projected point lies on the
segment joining the original point to $y_0$, hence in the original
ball by convexity. Fix $x_0$ and write $f_0(B')=f(x_0,y_0,B')$.
Where $u_m$ takes values in the small ball, $Dv_m=Du_m$ almost
everywhere, so
\[
 f_0(Dv_m)\le f(x,u_m,Du_m)
         +C(|x-x_0|+d)(1+|Du_m|^2).
\]
Outside this set we add $C(1+|Du_m|)$ to the right hand side.
Indeed, the projection does not increase the quadratic term in
the uncorrected differential, and all remaining terms grow at most
linearly in the differential. The constants are uniform on
compact subsets of the chart.

Every weak limit of $f_0(Dv_m)\dd x$ dominates $f_0(Dv)\dd x$,
where $v$ is the corresponding projection of $u$. Indeed,
$v_m\to v$ in $L^2$ and the derivatives converge weakly in $L^2$.
By $\dd v_m^a\wedge\dd v_m^b=\dd(v_m^a\dd v_m^b)$ the second minors
converge in the sense of distributions. We can therefore pass to
the limit in each affine lower bound and take the supremum over
a countable dense set of constant matrices and parameters.

At a common Lebesgue point $x_0$, take $y_0=u(x_0)$. Average the
preceding inequalities over balls of radius $r$ centered at $x_0$,
choosing radii for which the limit measures give zero mass to the
boundary. The average of the additional term of linear growth tends
to zero as we first let $m\to\infty$ and then $r\to0^+$. Indeed,
by Cauchy--Schwarz, it is bounded by a constant times the square
root of the product of the average of one plus the squared gradient
and the relative measure of the exceptional set. The first factor
in the product stays bounded in the limit since $\sigma$ has finite
density. By approximate continuity of $u$, the second tends to zero.
Here we used that its upper limit along the sequence is at most
the relative measure of the set where $d_Y(u,y_0)\ge d$.

Where $u$ takes values in the small ball, the derivative of $v$
agrees with $Du$ almost everywhere. Estimating the variation of
the coefficients there as before and using nonnegativity of the
integrand elsewhere gives
$\mu_{\rm ac}(x_0)\ge f(x_0,u(x_0),Du(x_0))-C d\,\sigma_{\rm ac}(x_0)$,
where the subscripts denote the densities of the absolutely
continuous parts. Note that we need only choose $x_0$ to be a
common differentiation point of the two measures, the map,
$|Du|^2$ and the integrand evaluated at the limit map before
projection. Thus we can choose the projection after fixing this
point. Letting $d\to0^+$ and exhausting the interior gives lower
semicontinuity. The limit minimizes the functional in the ball,
hence among all maps with the prescribed trace by radial projection.

\subsection{Regularity up to the boundary}\label{sd:regular}

To apply the maximum principle we need continuity of the excess
over the threshold, including at the boundary. We follow Nifa
\cite[\S\S4--5]{Nifa} in the interior. Near the boundary we use
coordinates in which the prescribed trace vanishes and keep track
of the terms coming from $A$ and $\Phi$. The constants in this
subsection may depend on the smooth data, the compact set containing
the image and the parameters $k,L$.

\begin{proposition}\label{sd:prop}
The bounded minimizer of \eqref{ga:density} admits a Lipschitz
representative on $\overline\Omega$. Moreover, the function
\[
           (S(\dd u-A(x,u))+\Phi(x,u)-L)_+
\]
admits a continuous representative on the same set. On the relatively
open set where this function is positive, $u$ is smooth up to the
boundary.
\end{proposition}

\begin{proof}
We begin by estimating the Dirichlet integral on balls and half-balls.

\subsubsection*{Comparison with a geodesic cone}
Take boundary normal coordinates with $x_n>0$ in the interior.
Extend $q$ constantly along normal geodesics and write
$u(x)=\mathcal F(x,v(x))$, where
$\mathcal F(x,v)=\exp_{q(x)}(\sum_\alpha v^\alpha e_\alpha(x))$
for a smooth orthonormal frame along the extension. Then $v$
has zero trace on the boundary. For interior balls we use
exponential coordinates based at a fixed point. For each $x$ the
parametrization is a global diffeomorphism since the target is
Hadamard. Denote by $g$ the source metric and by $h(x,v)$ the
target metric in the $v$ coordinates. Set
\[
 C(x,v)=(D_v\mathcal F)^{-1}
          \big(D_x\mathcal F-A(x,\mathcal F(x,v))\big).
\]
In orthonormal frames the corrected differential is
\[
 \mathcal B(x,v,Dv)=h(x,v)^{1/2}(Dv+C(x,v))g(x)^{-1/2}.
\]
Note that $C(x,0)=0$ on the boundary by \eqref{ga:wall}.
On the bounded coordinate neighborhoods used below, the coefficients
and their derivatives are bounded and both metrics are uniformly
positive definite. Write $T(x)=L-\Phi(x,u(x))$ and
$s(x)=S(\mathcal B(x,v,Dv))$.

Denote by $U_t$ a Euclidean ball of radius $t$ in the interior or
a half-ball of the same radius centered on the boundary. Translate the center to the
origin and make a linear change of coordinates so the source metric
is Euclidean there, preserving the boundary hyperplane in the
second case. Freezing only the $x$ variable of $h$, we set
\[
 I(t)=\int_{U_t}|Dv|_{h(0,v)}^2\,\dd x,\qquad
 J(t)=\int_{\partial B_t\cap\overline{U_t}}
              |D_{\rm tan}v|_{h(0,v)}^2\,\dd A .
\]
Here and below we use Euclidean measures in coordinates unless we
specify a volume density. In particular $J(t)\le I'(t)$ for almost
every $t$. For $v$ and all competitors with values in a common bounded
set, twice the energy differs from the corresponding Dirichlet
integral $I(t)$ by at most
\[
                   C_1\sqrt t\, I(t)+C_1 t^{n-1/2}.
\]
Indeed, the error from freezing the metric and density is $O(t)$
times the Dirichlet integral. The squared positive part and potential
are bounded. For the terms linear in $Dv$ we use Young's inequality.
We drop the subscripts on constants when there is no ambiguity.

For almost every $t$ the restriction to the spherical boundary lies
in $W^{1,2}$, with zero trace on the equator in the half-ball case.
This follows by slicing on annuli and approximating by maps with
zero trace on the flat disk.

We join the spherical boundary values to a single point by geodesics
in $(\mathbb R^n,h(0,\cdot))$, which is isometric to $Y$. In the
half-ball case choose $b_t=0$ to preserve the trace on the flat disk.
For a full ball take $b_t$ to be the average of the coordinate values
on the sphere. By the Poincar\'e inequality on the sphere or hemisphere,
\[
    \int_{\partial B_t\cap\overline{U_t}}
       d_{h(0,\cdot)}(v,b_t)^2\,\dd A\le C t^2 J(t).
\]
Fix $0<\alpha<1$. At $\rho\omega$ take the point at parameter
$(\rho/t)^\alpha$ on the constant speed geodesic from $b_t$ to
$v(t\omega)$ parametrized on the unit interval. This competitor
has the prescribed trace and bounded image, uniformly in the radius.
By convexity of distance, the norm of each angular derivative is
bounded by this parameter times the norm of the corresponding
derivative on the sphere. The radial derivative has norm
$\alpha(\rho/t)^\alpha d_{h(0,\cdot)}(v(t\omega),b_t)/\rho$.
Integration in polar coordinates bounds the Dirichlet integral of
the competitor by $(1+C\alpha^2)tJ(t)/(n-2+2\alpha)$. We can cut
off at the center since the map is bounded and $n>2$. Thus by
minimality,
\[
 I(t)\le (1+C\sqrt t)\frac{1+C\alpha^2}{n-2+2\alpha}
                                      t I'(t)+Ct^{n-1/2}.
\]
First choose $\alpha>0$ small and then $t$ small so the coefficient
of $t I'(t)$ is at most $1/(n-2+\alpha)$. Integrating the resulting
inequality for $(t^{-(n-2+\alpha)} I(t))'$ gives $I(t)\le Ct^{n-2+\alpha}$.

These estimates are uniform on a smaller chart. At an interior point
a distance $d$ from the boundary, start the integration at radius
$c d$ for a small fixed $c$. For the initial bound include this ball
in a half-ball of radius $C d$ centered on the boundary. For radii
larger than $c d$ use the same inclusion with a half-ball of radius
$C t$. Here the coordinates and Dirichlet integrals are uniformly
comparable. Reflecting across the boundary hyperplane and applying
Morrey's lemma gives local H\"older continuity of $v$ up to the
boundary with exponent $\gamma=\alpha/2$.

\subsubsection*{The Lipschitz estimate}
By a linear change of target coordinates, fixed for all radii, make
the target metric Euclidean at the image of the center. Let $H_t$
be the componentwise Euclidean harmonic extension of the values
of $v$ on $\partial U_t$, including the flat disk for a half-ball.
Let $p_t$ be the relative volume of $\{s<T\}$ in $U_t$. We claim that
\begin{equation}\label{sd:replace}
 \int_{U_t}|Dv-DH_t|^2
   \le C t^\gamma \int_{U_t}|Dv|^2+C t^n(p_t+t^\gamma).
\end{equation}
By the maximum principle $|H_t-v(0)|\le C t^\gamma$. Freeze the
coefficients in the quadratic terms at $(0,v(0))$. The terms
involving the constant correction cancel upon integration since
the maps have the same trace. Freezing the coefficients costs at
most $C t^\gamma\int_{U_t}(1+|Dv|^2+|DH_t|^2)$, and the potential
changes by at most $C t^{n+\gamma}$. For the minimizer the squared
positive part is bounded and vanishes outside
$\{s<T\}$. This accounts for the relative volume in the estimate.
For the competitor this term enters with a minus sign and can be
dropped. Thus \eqref{sd:replace} follows from the orthogonality
of the harmonic extension to the difference of the two maps for
the Dirichlet integral.

For a matrix field $F$, denote by $m_t(F)$ its average over $U_t$
and by $q_t(F)$ the square root of the average of $|F-m_t(F)|^2$.
For $0<\theta<1/4$ we have
\begin{equation}\label{sd:harm}
 \int_{U_{\theta t}} |DH_t|^2\le C\theta^n\int_{U_t}|DH_t|^2,
 \qquad q_{\theta t}(DH_t)\le C\theta q_t(DH_t).
\end{equation}
On a full ball both inequalities follow from the interior estimates
for harmonic functions. For the second, first subtract the linear
map whose differential is the average gradient.

In a half-ball the first inequality follows by odd reflection.
For the second we have to retain zero trace on the flat disk.
Rescale to the unit half-ball and denote the rescaled harmonic map by
$H_1$. Subtract an affine map of slope $m_1(DH_1)$ so that the
difference has zero mean. By the Poincar\'e inequality the $W^{1,2}$
norm of the difference is at most $Cq_1(DH_1)$. Since the harmonic map vanishes on the
flat disk, the trace inequality gives the same bound for the $L^2$
norm of the affine map on this disk. Hence each tangential column
of its differential is bounded by $Cq_1(DH_1)$. Subtracting only
the normal linear term thus preserves the zero trace and leaves the
$L^2$ norm of the gradient bounded by $Cq_1(DH_1)$. Odd reflection
and the interior second derivative estimate give the second inequality.

Write $I_0(t)=\int_{U_t}|Dv|^2$. The harmonic replacement estimate
and the first inequality give
\[
 I_0(\theta t)\le C(\theta^n+t^\gamma) I_0(t)+Ct^n .
\]
Given $0<\beta<1$, choose $\theta$ and then the initial radius so
small that the coefficient of the integral on the right is at most
$\theta^{n-2+2\beta}/2$. Iteration gives $I_0(t)\le C_\beta t^{n-2+2\beta}$.
As before, at radii comparable to the distance to the boundary
we get the initial bound by inclusion in a half-ball.

Choose $\beta$ close enough to one that $\lambda=(\gamma+2\beta-2)/2>0$.
Writing $m_t=m_t(Dv)$ and $q_t=q_t(Dv)$, we obtain from the second
inequality in \eqref{sd:harm} and from \eqref{sd:replace}
\[
 q_{\theta t}\le C\theta q_t+C_\theta(\sqrt{p_t}+t^\lambda),
 \qquad |m_{\theta t}-m_t|\le\theta^{-n/2}q_t .
\]
Fix $\theta$ with $C\theta\le1/4$. Set $c=\theta^{-n/2}$ and
$Z_t=|m_t|+2c q_t$. Then
\[
 Z_{\theta t}\le Z_t-\tfrac c2 q_t+
                                  C_\theta(\sqrt{p_t}+t^\lambda).
\]
On $\{s<T\}$, the coefficient bounds give $|Dv|\le C_0$. Thus
$\sqrt{p_t}(|m_t|-C_0)\le q_t$ and
$\sqrt{p_t}(Z_t-C_0)\le(1+2c)q_t$. For large $Z_t$ the negative term
absorbs the term involving $\sqrt{p_t}$. Otherwise the latter is
uniformly bounded. In either case
$Z_{\theta t}\le\max\{Z_t,C'_\theta\}+C_\theta t^\lambda$.

Summing over the geometric sequence of radii bounds the average
squared gradient uniformly. By inclusion the bound holds also
at intermediate radii and at the initial radii for interior balls
near the boundary. Here both the changes of frame and their inverses
are uniformly bounded. Lebesgue differentiation gives the local
Lipschitz estimate up to the boundary. A finite cover gives a
Lipschitz representative on the closed domain.

\subsubsection*{First variation and rescaling}
Write $\mathcal B=\mathcal B(x,v,Dv)$, $b=(T-S(\mathcal B))_+$ and
$J_g=\sqrt{\det g}$. Denote by $\widetilde\Phi,\widetilde V$ the two
functions in the coordinates given by $\mathcal F$. We claim there
is a measurable matrix field $P$ with $\|P\|_{\rm op}\le1$ and
$P:\mathcal B=S(\mathcal B)$ such that
\begin{align}
 0=\int J_g\Big[&
  (\mathcal B+bP):
      \big(h^{1/2} D\varphi\, g^{-1/2}
               +\partial_v\mathcal B[\varphi]\big)\notag\\
 &\hspace{14mm}+b\,\partial_v\widetilde\Phi[\varphi]
                  +k\,\partial_v\widetilde V[\varphi]\Big]\,\dd x
                                      \label{sd:flux}
\end{align}
for every compactly supported test field with zero boundary trace.
Indeed, by the directional derivative formula for the trace norm
and $b\ge0$, the one-sided derivative in a given smooth direction
is the supremum of these pairings over all polar contractions.
The gradient bound justifies differentiation under the integral.

For each direction we can choose a measurable field attaining this
supremum. On the
orthogonal complement of the kernel take the polar isometry of
$\mathcal B$. On the kernel take the polar factor of the variation
restricted to the kernel and projected onto the orthogonal complement
of the image. To get a single field for all the equations, note that
the polar contractions form a convex weak star compact set in
$L^\infty$. Its image under any finite family of the affine pairings
contains zero. Otherwise strict separation gives a linear combination
of test fields with negative one-sided derivative, contradicting
minimality. Compactness now gives a polar contraction satisfying all
the equations.

By density the same equation holds for $W^{1,2}$ test fields with
zero trace supported in the chart. On the inverse image of the test
region, where $A,\Phi$ vanish, the intrinsic equation is
\[
               \Div^\nabla(\dd u+bP)=k\nabla^Y V
\]
in orthonormal frames. Indeed, differentiating an orthonormal target
frame in the variation contributes a skew-symmetric matrix, whose
pairing with the symmetric matrix $\mathcal B(\mathcal B+bP)^*$
vanishes.

At each center keep the linear coordinate changes fixed. At scale $r$
set
\[
 w_r(z)=\frac{v(rz)-v(0)}{r}+C(0,v(0))z,\qquad \ell=T(0).
\]
On the flat disk of a half-ball $w_r=0$. In both cases $Dw_r$ is
uniformly bounded and $\mathcal B(rz,v(rz),Dv(rz))=Dw_r(z)+O(r)$
on $U_1$. Rescaling \eqref{sd:flux} and writing $w=w_r$ gives
\begin{equation}\label{sd:scaled}
 \int_{U_1}\big((Dw+Z+E):D\varphi+f\cdot\varphi\big)\,\dd z=0,
 \qquad
 |E|+|f|\le Cr,\quad Z=bP ,
\end{equation}
where $b,P$ are evaluated at the rescaled point. The metric and
volume factors differ from the identity by $O(r)$ and the terms
of order zero acquire a factor of $r$. In particular,
\begin{equation}\label{sd:bounds}
 \|Z\|_{\rm op}\le(\ell-S(Dw))_++Cr,\qquad
 Z=0\quad\text{on }\{S(Dw)>\ell+Cr\}.
\end{equation}

Let $\mathcal O$ consist of points with a relative neighborhood on
which $s\ge T+\delta$ almost everywhere for some $\delta>0$. There
$b=0$ and $u$ is smooth up to the boundary. Indeed, apply the inverse
target metric to the test field in the first variation formula.
Since the principal part of the flux is $J_g h(Dv+C)g^{-1}$, we get
the scalar Laplacian of the domain on each component. Derivatives of
the metric coefficients and of $C$ give smooth functions of $x,v,Dv$,
bounded by the Lipschitz estimate. Apply local $W^{2,p}$ estimates
with $p>n$ and then Schauder estimates, using zero Dirichlet data
on the flat disk.

For balls in $\mathcal O$ rescaled about interior points approaching
the boundary, we have uniform $C^{1,\alpha'}$ estimates on smaller
balls up to the boundary for some $\alpha'>0$. Indeed, the principal
coefficients converge smoothly to those of the constant metric at
the center and the rescaled right hand side stays bounded. Subtracting
a bounded affine map preserves these estimates. If the smaller ball
meets the boundary, use a half-ball centered at the projection of
the interior point for the boundary estimate. By continuity $s>T$
everywhere on $\mathcal O$.

\subsubsection*{A Caccioppoli inequality}
Fix a positive number $\delta$ and let $a(z)=a_0+Mz$ be affine with bounded slope
satisfying $m=S(M)\ge\ell+\delta$. On a half-ball require in
addition $a=0$ on the flat disk. We claim that, uniformly for
$0<R\le1$ and all sufficiently small $r$,
\begin{equation}\label{sd:cacc}
 \int_{U_{R/2}}|Dw-M|^2
     \le C_\delta R^{-2}\int_{U_R}|w-a|^2+C_\delta r R^n .
\end{equation}
Choose a constant contraction $Q_0$ with $Q_0:M=m$. Set $D_0=Dw-M$
and $\sigma=S(Dw)$. Pairing $Z$ with $D_0$ gives
\[
 Z:D_0\ \ge\ (\ell-\sigma)_+(\sigma-m)-Cr
                \ \ge\ -\frac{\ell}{m}(Q_0:D_0)^2-Cr .
\]
The first inequality follows from $P:Dw=\sigma+O(r)$, $P:M\le m$
and $b=(\ell-\sigma)_++O(r)$. For the second it suffices to consider
$\sigma<\ell$. Then $\ell-\sigma\le(\ell/m)(m-\sigma)$ and
$0\le m-\sigma\le-Q_0:D_0$. Also $|Z|\le C(|D_0|+r)$ by
\eqref{sd:bounds}.

Pick a smooth cutoff function $\eta$ supported in $B_R$ and equal to
one on $B_{R/2}$ with $0\le\eta\le1$ and $|D\eta|\le C/R$. In
\eqref{sd:scaled} subtract the constant flux $M$ and test with
$\eta^2(w-a)$. This test function also vanishes on the flat disk in
the boundary case. By the preceding bounds and Young's inequality,
for any $\zeta>0$,
\[
 (1-\zeta)\int\eta^2|D_0|^2
   \le\frac{\ell}{m}\int\eta^2(Q_0:D_0)^2
          +C_\zeta R^{-2}\int_{U_R}|w-a|^2+C_\zeta r R^n.
\]
For every test function $\varphi$ of zero trace,
$\int(Q_0:D\varphi)^2\le\int|D\varphi|^2$. Indeed, extend by zero
and apply Plancherel's theorem. At each frequency the Fourier
transform of the gradient has rank at most one. Applying the
inequality to $\varphi=\eta(w-a)$ and expanding both sides gives
\[
 \int\eta^2(Q_0:D_0)^2\le(1+\zeta)\int\eta^2|D_0|^2+
                C_\zeta R^{-2}\int_{U_R}|w-a|^2 .
\]
Since $\ell/m$ is uniformly less than one, choosing the
parameter in the last two inequalities sufficiently small gives
\eqref{sd:cacc}. Note that we never differentiated the trace norm
at the slope of the affine map.

\subsubsection*{Decay of the excess}
For $M$ as above set
\[
 \mathcal E(r,M)=r^{1/2}+
       \frac{1}{|U_1|}\int_{U_1}|Dw_r-M|^2\,\dd z .
\]
There exist $\theta\in(0,1/8)$ and $e_0>0$, uniform in the center
on a smaller chart, such that if $S(M)\ge\ell+\delta$ and
$\mathcal E(r,M)\le e_0$, we can find an admissible slope $M'$
of trace norm at least $\delta/2$ above the threshold with
\begin{equation}\label{sd:decay}
 \mathcal E(\theta r,M')\le\theta^{1/4}\mathcal E(r,M),
 \qquad |M'-M|\le C\sqrt{\mathcal E(r,M)} .
\end{equation}
On a half-ball an admissible slope has zero tangential columns.
For small excess the Lipschitz estimate bounds the slope uniformly.

Consider a sequence with $\mathcal E(r_j,M_j)
=\epsilon_j^2\to0$ for which the trace norm of the slope stays
above the threshold by a fixed positive amount. Passing to a
subsequence, take either full balls or half-balls throughout.
Write $w_j=w_{r_j}$ and choose an affine map $a_j$ of slope $M_j$
such that $w_j-a_j$ has zero mean in the full ball case and zero
trace on the flat disk in the half-ball case. By the Poincar\'e
inequality and Rellich compactness,
\[
 v_j=(w_j-a_j)/\epsilon_j\rightharpoonup v
       \quad\text{in }W^{1,2},\qquad v_j\to v\quad\text{in }L^2
\]
along a subsequence. The set $\{Z_j\ne0\}$ has volume
$O_\delta(\epsilon_j^2)$ by \eqref{sd:bounds} and the lower bound
on the trace norms. Thus $Z_j/\epsilon_j\to0$ in $L^1$. In
\eqref{sd:scaled} subtract the constant flux $M_j$ and divide by
$\epsilon_j$. All other errors are $O(r_j/\epsilon_j)$. Hence $v$
is harmonic, with zero trace on the flat disk in the half-ball case.
The interior estimates and odd reflection give
$\|v\|_{C^2(\overline{U_{1/2}})}\le C$. In the boundary case the
first-order Taylor polynomial $jv$ vanishes on the flat disk as well.

For fixed $\theta<1/8$ let $\widetilde a_j=a_j+\epsilon_j jv$.
The trace norm of the new slope $M'_j$ exceeds the threshold by
at least $\delta/2$ for large $j$. By strong convergence and Taylor's
formula,
\[
 \limsup_j\frac{1}{\epsilon_j^2 |U_{2\theta}|}
                   \int_{U_{2\theta}}|w_j-\widetilde a_j|^2
      \le C\theta^4 .
\]
Apply \eqref{sd:cacc} with $R=2\theta$. Since the center is fixed,
$Dw_{\theta r_j}(z)=Dw_j(\theta z)$. As $r_j/\epsilon_j^2\to0$,
we get
\[
 \limsup_j\frac{\mathcal E(\theta r_j,M'_j)}{\epsilon_j^2}
                       \le\theta^{1/2}+C_\delta\theta^2 .
\]
For $\theta$ small the right hand side is strictly less than
$\theta^{1/4}$. The bound on the change of slope follows from the
gradient estimate for the harmonic limit. Thus a sequence violating \eqref{sd:decay}
would give a contradiction.

\subsubsection*{Affine approximation and the high phase}
For the blow-up argument we need a lower bound almost everywhere
in a smaller ball centered at the point of affine approximation. More precisely,
given $\delta>0$ there are uniform constants $\eta_\delta,c_\delta>0$
such that
\begin{equation}\label{sd:open}
 r+\|w_r-a\|_{L^\infty(U_1)}<\eta_\delta,\qquad
           S(Da)\ge\ell+6\delta
       \quad\Longrightarrow\quad
              \overline{U_{c_\delta r}}\subset\mathcal O ,
\end{equation}
where on a half-ball the affine map vanishes on the flat disk.

By \eqref{sd:cacc} we can make the excess at radius $r/2$ arbitrarily
small. Keep the center fixed for the moment. If the initial excess
is small and the trace norm of the slope exceeds the threshold by at
least $2\delta$, we can iterate \eqref{sd:decay}. Indeed, the changes
in slope add up to at most
$C\sqrt{\mathcal E_{\rm initial}}/(1-\theta^{1/8})$, which we can
make smaller than $\delta/\sqrt n$. The trace norm thus stays above
the threshold by at least $\delta$. At each interior Lebesgue point
of the gradient where we can iterate, differentiation in the
normalized coordinates gives $s\ge T+\delta$.

Now change the center. Work in the same domain chart, flattening the
boundary if necessary, and keep the target parametrization fixed.
At scale $t$ about $y$ the normalized gradient at $x$ is
\[
              h_y^{1/2}\big(Dv(x)+C_y\big)g_y^{-1/2},
 \qquad h_y=h(y,v(y)),\quad g_y=g(y),\quad C_y=C(y,v(y)).
\]
The ball in the original coordinates is $y+t g_y^{-1/2} U_1$. To
change the normalization of a slope, invert this affine transformation
at the old center and apply the one at the new center. For bounded
slopes the trace norm and the threshold each change by $O(r)$ when
the centers are $O(r)$ apart. For two boundary centers the tangential
columns remain zero. If the new ball lies in the old ball and the
radii are comparable, the average squared error in the gradient,
hence also the excess, increases by at most a uniform factor.

In the interior, restart the iteration at nearby points on smaller
balls of comparable radii contained in the ball of radius $r/2$.

At the boundary, restart at scale $c r$ at each nearby boundary
point. For an interior point of small coordinate height $d$, first
iterate at its vertical projection onto the boundary. Stop at the
last radius at least $C d$, choosing $C$ large enough for the
half-ball to contain the ball of radius $c' d$ about the interior
point. The stopping radius is less than $C d/\theta$. Thus the
radii are comparable and we lose at most a fixed factor in the
excess on passing to the interior ball. Continue the iteration there.

This works at every interior point sufficiently close to the initial
center. Choosing the initial excess and radius small, we lose less
than $4\delta$ in the difference between trace norm and threshold
over both iterations and changes of center. The strict inequality
therefore holds almost everywhere in a relative neighborhood of the
initial center. By uniformity on the smaller chart this neighborhood
contains the closed ball or half-ball of radius $c_\delta r$ in the
original normalization for some fixed $c_\delta>0$. This proves
\eqref{sd:open}.

At any interior differentiability point with $s>T$, the differential
itself gives the affine approximation, so the point belongs to
$\mathcal O$. Hence $s\le T$ almost everywhere off $\mathcal O$.

\subsubsection*{Continuity at the boundary of the high phase}
Suppose that at some $p\in\partial_{\overline\Omega}\mathcal O$ we have
\[
              m=\limsup_{\mathcal O\ni x\to p}s(x)>T(p)=\ell .
\]
Fix coordinates normalized at $p$. Choose interior points $x_j\in\mathcal O$ approaching $p$
with $s(x_j)\to m$. This is possible by smoothness on $\mathcal O$
up to the boundary. Let $r_j$ be the Euclidean distance from $x_j$ to
the relative complement of this open set and pick a nearest point
$y_j$ for all sufficiently large $j$. These positive radii tend to
zero. Set
\[
 v_j(z)=\frac{v(x_j+r_j z)-v(x_j)}{r_j}+C_p z .
\]
After passing to a subsequence the rescaled domains converge locally
to $\mathbb R^n$ or to a half-space $D_*$ whose closure contains
the origin. We write $D_*$ for the open limit in either case.
In the half-space case $p$ is on the boundary, $C_p=0$ and the traces
of $v_j$ on the rescaled boundaries are constant, bounded in norm by
the Lipschitz constant times the rescaled distances to the origin.
A subsequence thus converges locally uniformly to a Lipschitz map
$v_\infty$. For a half-space this convergence holds up to the boundary,
with constant limiting trace, after identifying the boundary
hyperplanes by translations tending to zero.

On bounded sets in the rescaled coordinates, $\mathcal B$ differs
from $Dv_j$ by $o(1)$ and $T=\ell+o(1)$. We have $s\le m+o(1)$ almost everywhere there
by the preceding step and the definition of $m$. In rescaling as in \eqref{sd:scaled}, we allow coefficient
errors of order $o(1)$ since the coordinates were fixed at $p$.
Passing to a subsequence gives
\begin{equation}\label{sd:limit}
 \Delta v_\infty+\Div Z=0,\qquad
 \|Z\|_{\rm op}+\frac{\ell}{m}S(Dv_\infty)\le\ell
                 \quad\text{in }D_* ,
 \qquad Z=0\quad\text{in }B_1\cap D_* .
\end{equation}
Here $Z$ is a local weak star limit of the rescalings of $bP$.
The norm inequality follows by convexity from
$(\ell-s)_++(\ell/m)s\le\ell+o(1)$. By our choice of radii, the
portion of the unit ball in the rescaled domain lies in the rescaling
of $\mathcal O$. There the additional flux vanishes. The estimates
for the quadratic equation give uniform $C^{1,\alpha'}$ bounds on
smaller balls up to the boundary. Hence $S(Dv_\infty(0))=m$.

The limit is harmonic on $B_1\cap D_*$. If the origin lies on the
boundary of the half-space, subtract the constant boundary value
and reflect each component oddly. The extension is harmonic near
the origin and reflection preserves the trace norm of the differential.
This norm is subharmonic since it is a supremum of harmonic functions
obtained by pairing the differential with constant contractions.
The strong maximum principle makes it constant near the origin in
the reflected ball. Thus in either case $S(Dv_\infty)$ attains its
upper bound $m$ at an interior point of $B_1\cap D_*$. Choose a
constant orthogonal matrix $O$ realizing the trace norm there and set
\[
 h=m-O:Dv_\infty,\qquad
 Q=hI-\sym(O^*Z),\qquad \lambda=\ell/m<1 .
\]
On $B_1\cap D_*$ the nonnegative harmonic function $h$ vanishes at
an interior point, hence vanishes identically. On all of $D_*$
we have, almost everywhere for the inequalities and distributionally
for the identity,
\[
       (1-\lambda)h I\le Q\le (1+\lambda)h I,\qquad
                             \Div^2 Q=0.
\]
Indeed, $\|Z\|_{\rm op}\le\lambda(m-S(Dv_\infty))\le\lambda h$.
Apply $\Div O^*$ to the equation in \eqref{sd:limit} to get the
identity.

To propagate vanishing from one ball to the next, fix $z_0$ in
an open set where $Q=0$ and use scalar test functions with gradients
$(z-z_0)\eta(|z-z_0|)$. Approximating the characteristic function
of a ball by $\eta$ gives, for almost every radius $t$ with closed
ball contained in $D_*$,
\[
  J_0(t)=\int_{B_t(z_0)}\tr Q
           =t\int_{\partial B_t(z_0)} Q(\nu,\nu)\,\dd A .
\]
By the matrix inequalities, $J_0'(t)\le C_\lambda J_0(t)/t$.
Integrating from a small positive radius where the integral is zero
shows that it vanishes on every concentric ball compactly contained
in the domain. By a chain of overlapping balls $Q=0$ on $D_*$.
Hence $h=0$ and $Z=0$.

The limit map is therefore harmonic on $D_*$. In a half-space we
again subtract the constant trace and reflect oddly. In either case
we get an entire Lipschitz harmonic map. Liouville's theorem applied
to its first derivatives shows that it is affine with differential of
trace norm $m$.

The points $(y_j-x_j)/r_j$ lie on the unit sphere. Pass to a
subsequence converging to a point in the closure of the limit domain.
For an interior limit take balls of fixed small radius about these
points in the rescaled coordinates. For a boundary limit take
half-balls of fixed radius about their projections onto the boundary.
For any fixed smaller radius the points lie in the concentric
half-balls of that radius for all sufficiently large indices.

Uniform convergence to the affine map gives the smallness required
in \eqref{sd:open} at these centers upon returning to the original
scale. At boundary centers subtract the rescaled constant trace so
the affine approximation vanishes on the flat disk. Since the new
normalizations differ from the one at $p$ by $o(1)$, the trace norms
of the slopes still exceed the thresholds by a fixed positive amount.
Thus \eqref{sd:open} puts $y_j$ in $\mathcal O$, contradicting our
choice of the nearest point.

It follows that $s\to T(p)$ as we approach the relative boundary
from $\mathcal O$. The excess on $\mathcal O$ extended by zero
elsewhere is continuous on the closed domain and agrees almost
everywhere with $(s-T)_+$.
\end{proof}
\section{An estimate for the corrected differential}\label{ga:highsec}

\begin{proposition}\label{ga:threshold}
Fix $k$ sufficiently large. Then for all sufficiently large $L$, the
minimizer satisfies $S(B)+\Phi(x,u)\le L$ almost everywhere.
\end{proposition}
\begin{proof}
Suppose the continuous excess in the preceding regularity
proposition has a positive maximum. Near a maximum point the minimizer is
smooth, up to the boundary if necessary, and the integrand is
quadratic in the differential. In orthonormal frames write
$u_i=\dd u(e_i)$, $A_i=A(x,u)e_i$ and $B_i=u_i-A_i$. Let
$K_i=\nabla^Y A_i-(\nabla^Y A_i)^*$ be the skew-symmetric endomorphism
of $T_uY$ given by the target covariant derivative and its adjoint.
Denote by $D_i$ the product covariant derivative, with
the Levi-Civita connection of the domain on the source indices.
The first variation gives
\begin{align}
 \Div B &=-\sum_i(\nabla^Y A_i)^* B_i+k\nabla V, \notag\\
 \Delta u &=\sum_i K_i u_i+C+k\nabla V,\qquad
 C=\Div_x A+\tfrac12\nabla^Y |A|^2 .\label{ga:high}
\end{align}
Here $\Div_x$ is the divergence in the source variable with the
target variable fixed. The image lies in a fixed compact ball.
Thus the coefficient bounds are independent of $L,k$, and for
some $\kappa>0$ depending on the target and the ball, we have
$\sec_Y\le-\kappa^2$ there. All bounds denoted by $O(\cdot)$ are
independent of the two parameters.

Differentiating the second equation introduces second derivatives
of the map. To cancel them, we use the metric connection
$\widehat D_i=D_i-K_i/2$ on the target factor. For the rough
Laplacian we have
\[
 \widehat\Delta B_j
   =\Delta B_j-\sum_i K_iD_i B_j
      -\tfrac12\sum_i(D_i K_i)B_j+\tfrac14\sum_i K_i^2 B_j
\]
in a normal frame on the domain at the maximum point.
Pick an orthogonal polar extension there, denoted by $P$, with
$P:B=s=S(B)$. Extend it along radial geodesics in the domain by
parallel translation for the modified connection. Then $P:B$ is a
smooth lower support for $S(B)$, even at points of deficient rank.
Its Laplacian at the maximum point is $P:\widehat\Delta B$, since
the first and symmetrized second covariant derivatives of the
extension vanish there.

\subsection*{The interior estimate}
By commuting covariant derivatives, $\Delta u_j$ equals
$D_j\Delta u+\sum_i R^Y(u_i,u_j)u_i$ up to a term of order $O(1+s)$
coming from the Ricci curvature of the domain. In $D_j\Delta u$
the terms $\sum_i K_i D_j u_i$ cancel the second derivatives in
$\sum_i K_i D_i B_j$ by symmetry of the Hessian of the map. Also
\[
 \Delta(A_j(x,u))=\sum_i\nabla^2_{u_i,u_i}A_j+
              \nabla^Y_{\Delta u}A_j+O(1+s),
\]
where the error includes the mixed derivatives in the source and
target variables. Using $\Delta u=O(1+s+k)$ and collecting terms of
the same degree in the corrected differential, we obtain
\begin{align*}
 P:\widehat\Delta B+\Delta\Phi(x,u)
  &\ge k s+\sum_{i,j}\langle P_j,R^Y(B_i,B_j)B_i\rangle\\
  &\quad+\mathcal Q(B,P)-C_0(1+s+k).
\end{align*}
Here $P_j=P e_j$. For the potential term we used
$P:(\Hess V) B\ge S(B)$ by Hessian comparison and positivity of
the symmetric factor in the polar decomposition. The quadratic
terms are
\begin{align*}
 \mathcal Q(B,P)
 &= \sum_i\Hess_y\Phi(B_i,B_i)\\
 &\quad+\sum_{i,j}\big\langle P_j,
    (\nabla^Y_{B_j}K_i)B_i-\tfrac12(\nabla^Y_{B_i} K_i) B_j
                       -\nabla^2_{B_i,B_i} A_j \big\rangle\\
 &\quad+\sum_{i,j}\big\langle P_j,
  R^Y(A_i,B_j)B_i+R^Y(B_i,A_j)B_i+R^Y(B_i,B_j)A_i\big\rangle .
\end{align*}
The derivatives of the coefficients here are taken with respect
to the original target connection.

The cubic curvature term vanishes at rank one. We need to see
what remains of the quadratic terms in this case. Let
$s_1\ge\cdots\ge s_n$ be the singular values of $B$ and choose
orthonormal frames so that $B_i=s_i P_i$. Let $B^1$ be the
rank-one matrix obtained by retaining only $s_1$. The two terms
involving derivatives of $K_i$ vanish by skew symmetry. Of the
three curvature terms in the last line, the first vanishes by
orthogonality to $P_1$ and the third by skew symmetry in the
first two arguments. The middle term combines with the second
covariant derivative of the correction to give the negative of
the Jacobi operator. Thus, with $v=P_1$,
\[
 \mathcal Q(B^1,P)=s_1^2\left(\Hess_y\Phi(v,v)
          -\sum_j\langle P_j,\mathcal J_v A_j\rangle\right)\ge0
\]
by \eqref{ga:jacobi}. Each product omitted in passing from
$\mathcal Q(B,P)$ to its rank-one part contains at least one of
the remaining singular values. Hence the error is bounded by
$C_1 s(s-s_1)$. Since $\sec_Y\le-\kappa^2<0$, the cubic curvature
term is at least $\kappa^2 s_1^2(s-s_1)$. Now $s\ge L-\max\Phi$
and $s_1\ge s/n$, so for large $L$ the cubic term absorbs the
error, however small the sum of the remaining singular values.

Choose $k>2C_0+1$ and then take $L$ sufficiently large. The lower
support for $S(B)+\Phi$ has strictly positive Laplacian, which
rules out an interior maximum greater than $L$.

\subsection*{The boundary estimate}
Suppose the maximum occurs on the boundary. Then $B$ has only
a normal column by \eqref{ga:wall}. The tangential contribution
to $\Div B$ is $H B_\nu$, since $B$ vanishes on tangential
vectors along the boundary. Also $A_\nu$ vanishes identically
as a function of $y$. Hence \eqref{ga:high} gives
\[
                         D_\nu B_\nu=-H B_\nu+k\nabla V.
\]
Take the linear map with normal column $B_\nu/|B_\nu|$ and zero
tangential columns. Extend it inward by parallel translation for
the original connection. Pairing it with $B$ and adding $\Phi$
gives a lower support whose inward normal derivative is at least
\[
               s(H-|\nabla_y\Phi|)-C_2(1+k)>0 .
\]
Indeed, $\dd u(\nu)=B_\nu$ and the strict inequality in
\eqref{ga:wall} is uniform by compactness of the boundary. Thus
the lower support increases as we move inward, a contradiction.
\end{proof}
\section{The interior polar inequality}\label{sl:sec}

On $u^{-1}(D)$ the two corrections in the Dirichlet problem vanish.
We adapt the rescaling argument of Nifa \cite[\S\S6--8]{Nifa} to
estimate the singular values of the differential there. Even at a
point of full rank, every neighborhood may contain points where the
differential drops rank. We use convex test functions constructed
from finitely supported measures to control the scalar part of the
error. For the remaining part we use the strong convergence of the
rescaled differentials in $L^p$ for every finite exponent.

\begin{proposition}\label{sl:prop}
Let $u$ be a locally Lipschitz map from an open subset of $\HH^n$ into a
hyperbolic region. Suppose that it locally minimizes the functional with
integrand
\[
 E_L(\dd u)+kV(u),\qquad
 2E_L(B)=|B|^2+L^2-(L-S(B))_+^2 .
\]
Assume that $S(\dd u)\le L$ almost everywhere, $k\ge0$ and
$\Hess V\ge I$ for a smooth function $V$ on the target. At a point of
full rank, denote the singular values of the differential by $\lambda_i$
and set $s=\sum_i\lambda_i$ and $b=L-s$. Then at almost every such point
we have
\begin{equation}\label{sl:claim}
 \sum_{i<j}(b+\lambda_i+\lambda_j)(\lambda_i\lambda_j-1)
                                      +k s\le0 .
\end{equation}
In fact, in place of local minimality, it suffices to assume that the
first variation equation \eqref{sl:flux} below holds for some measurable
polar contraction.
\end{proposition}

\subsection{The first variation and the associated nonnegative tensor}
At a point of differentiability, choose singular frames for the
differential and take the corresponding normal coordinates at the
point and its image. Write $f$ for the map in these coordinates
and $G(z),J(y)$ for the positive symmetric square roots of the
source and target metric matrices, respectively. We take the origin
to be a Lebesgue point of $Df$ with
\[
       f(0)=0,\qquad Df(0)=X=\operatorname{diag}(\lambda_i)>0 .
\]
This choice is possible at almost every point of full rank by
Lebesgue differentiation in a countable atlas and smooth changes
of coordinates. Put
\[
 \gamma=\det G,\quad B=J(f)DfG^{-1},\quad U=(B^*B)^{1/2},
 \quad b=L-S(B),\quad A=B+bP .
\]
Here $A$ denotes the flux in orthonormal frames, since the
correction to $\dd u$ vanishes on this part of the target.
Recall that a polar contraction $P$ satisfies $\|P\|_{\op}\le1$
and $P:B=S(B)$, where $C:B=\tr(C^*B)$.

We take the divergence by rows, $(\Div C)_i=\sum_j\partial_j C_{ij}$.
The first variation gives
\begin{equation}\label{sl:flux}
 \Div(\gamma J A G^{-1})=R,\qquad
 R_i=\gamma\left[k\,\partial_iV(f)+
              A:\big((\partial_iJ)(f)DfG^{-1}\big)\right].
\end{equation}
Indeed, for a variation $f+t\varphi$ supported in a relatively
compact coordinate neighborhood, the derivative of $B$ is
$J D\varphi G^{-1}+(\partial_\varphi J)DfG^{-1}$. We pair it with
$A$, maximize over $P$ and add the derivative of the potential.
By the support formula for $S$ and bounded convergence, this gives
the right derivative of the energy.

For a fixed variation we can choose a maximizing $P$ measurably.
On $(\ker B)^\perp$ we use the partial isometry in the polar
decomposition of $B$. On $\ker B$ we restrict the matrix
variation to the kernel, project onto $\ker B^*$ and take the
partial isometry of the resulting map. Both choices are measurable
by the spectral calculus.

The maximizer may depend on the variation. To obtain a single
polar contraction for the equation, note that the measurable polar
contractions form a convex weak star compact subset of $L^\infty$.
Indeed, we can test the defining equality against arbitrary
integrable functions. For finitely many variations, the image of
this set under the first variation pairings, including the potential
term, contains the origin. Otherwise, strict separation gives a
linear combination with negative right derivative, contradicting
local minimality. By compactness there is a single $P$ satisfying
\eqref{sl:flux} for all variations.

We separate the flux into a skew-symmetric part and a
nonnegative symmetric part, up to a constant and a term whose
divergence we can compute. Put
\begin{align*}
 \mathcal N(C)&=(\tr C)I-C^*,&
 W&=B-B^*,& D_0&=I-\sym P,\\
 \delta&=S(B)-\tr B,&
 \mathcal T&=W+b\,\skw P,&
 \mathcal M&=bD_0+\delta I,\qquad \mu=\tr\mathcal M.
\end{align*}
Here $\sym P=(P+P^*)/2$ and $\skw P=(P-P^*)/2$. With constants depending
only on $n,L$, we have
\begin{equation}\label{sl:alg}
 \delta I\le \mathcal M\le 2L I,\qquad
 |\mathcal M:B|\le L\delta,\qquad
 |W|^2\le 8L\delta,\qquad |\mathcal T|^2\le C\mu .
\end{equation}
Indeed, $B=PU$ and $P^*PU=U$ give $\delta=D_0:U$ and
$|(P-I)U^{1/2}|^2=2\delta$. For the bounds on $\mathcal M,W$,
use $0\le D_0\le2I$, $\delta\le2S(B)$ and $W=(B-U)-(B-U)^*$.
Note also that $D_0:PUP^*=\tr U-\tr(P^*PUP^*)=\delta$.
By Cauchy--Schwarz applied to $D_0^{1/2}PU^{1/2}$ and
$D_0^{1/2}U^{1/2}$, we have $|D_0:B|\le\delta$, which gives
the second inequality since $b+|\tr B|\le L$. For the last
inequality we use $|P-I|^2\le2\tr D_0$.

Now $\mathcal T-\mathcal M=A-LI+\mathcal N(B)$. We collect the
metric terms by writing
\[
        E=\gamma J A G^{-1}-A+\mathcal N(Df-B),
          \qquad a=k\nabla V(0).
\]
The divergence of $\mathcal N(Df)$ vanishes since distributional
derivatives commute. Taking one more divergence eliminates the
skew-symmetric term, since $\Div^2\mathcal T=0$. Thus
\eqref{sl:flux} gives
\begin{equation}\label{sl:double}
 \Div(\mathcal T-\mathcal M+E)=R,\qquad
 \Div^2\mathcal M=\Div^2 E-\Div(R-a).
\end{equation}
All derivatives here are distributional derivatives in Euclidean
coordinates. Expanding both metrics in normal coordinates and
using the local Lipschitz bound, we obtain
\begin{equation}\label{sl:errors}
 |E|+|B-Df|\le C|z|^2,\qquad |R-a|\le C|z|.
\end{equation}
The constants are uniform under orthogonal changes of the target
coordinates $y\mapsto Q^*y$, $Q\in O(n)$. In the new coordinates
we multiply $B,P,A,R,a$ on the left by $Q^*$ and recompute the
quantities in \eqref{sl:alg} and the error $E$.

\subsection{A local concentration estimate}

\begin{lemma}\label{sl:convex}
On the Euclidean ball $B_4$, suppose that $\delta\ge0$, that the matrix
$\mathcal M\ge\delta I$ is symmetric, and that
\[
         \Div^2\mathcal M=\Div^2 E-\Div F ,
\]
where the entries of $\mathcal M,F$ are integrable and $E$ is bounded.
Then, for $q=n/(n-1)$, we have
\[
 \|\delta\|_{L^q(B_2)}
 \le C_n\big(\|\mathcal M\|_{L^1(B_4)}
                  +\|E\|_{L^\infty(B_4)}+\|F\|_{L^1(B_4)}\big).
\]
\end{lemma}

\begin{proof}
Let $g\ge0$ be smooth with compact support in $B_2$ and
$\int g^n=1$. To test the double divergence equation, we need
a convex function $p$ on $\RR^n$ with Lipschitz constant bounded
in terms of the dimension alone. We construct it so that for a
standard mollifier $\varrho_\epsilon$ bounded below by
$c\epsilon^{-n}$ on $B_{\epsilon/2}$, we have
\begin{equation}\label{sl:lap}
        \liminf_{\epsilon\to0^+}
             \Delta(p*\varrho_\epsilon)(x)\ge c_n g(x).
\end{equation}
We choose discrete probability measures $\sum_i m_i\delta_{x_i}$
converging weakly to $g^n\dd x$, with distinct points in $B_2$
and positive masses. For each measure, minimize over $(t_i)$ the
functional
\[
 \sum_i m_i t_i+\int_{[0,1]^n}\max_i(x_i\cdot y-t_i)\,\dd y .
\]
Adding the same constant to all $t_i$ leaves the functional
unchanged. We normalize by $\min_i t_i=0$. The integral is now
bounded below and the sum is coercive, so the minimum is attained.
Since the points are distinct, the maximizing index is unique off
a finite union of hyperplanes. Differentiating with respect to the
original parameters shows that the cell on which the index $i$
gives the maximum has volume $m_i$. Put $h(y)=\max_i(x_i\cdot y-t_i)$.
Its Legendre transform on the cube
\[
         p_m(x)=\sup_{y\in[0,1]^n}\{x\cdot y-h(y)\}
\]
is convex with Lipschitz constant at most $\sqrt n$. At $x_i$
the subdifferential contains the entire $i$-th cell, since every
point of this cell attains the supremum. Subtracting constants
and passing to a subsequence gives a locally uniform limit $p$.

We claim that for any $x,r$,
\[
       \int_{B_r(x)}g^n\dd z
          \le\left|\bigcup_{z\in\overline B_r(x)}\partial p(z)\right|.
\]
Indeed, the union on the right is compact. Any open neighborhood
of this union contains the corresponding union for $p_m$ for all
large indices. Otherwise we could take a convergent subsequence
of the uniformly bounded subgradients outside the neighborhood.
Passing to the limit in the supporting hyperplane inequalities
would give a subgradient outside the neighborhood. The claim now
follows from the cell volumes, the lower bound for open sets under
weak convergence and outer regularity.

Let $b$ denote the average of $Dp$ on $B_{3r}(x)$. For
$z\in\overline B_r(x)$ and $\xi\in\partial p(z)$, the monotonicity of
the subdifferential implies that $|Dp(y)-b|\ge|\xi-b|/2$ for almost
every $y$ in the cone
\[
 |y-z|<r,\qquad
       (\xi-b)\cdot(y-z)\ge |\xi-b|\,|y-z|/2 .
\]
Since the volume of this cone is at least $c_n r^n$, we obtain
\[
 |\xi-b|\le C_n r^{-n}\int_{B_{3r}(x)} |Dp-b|
              \le C_n r^{1-n}(\Delta p)(B_{4r}(x)).
\]
For the second inequality we apply the Poincar\'e inequality to
the gradients of smooth convex mollifications of $p$. The norm
of each Hessian is bounded by its trace. Passing to the limit gives
the bound in terms of the positive measure $\Delta p$. Thus all
the subgradients in the union above lie in a ball centered at the
average gradient. Comparing volumes with $r=\epsilon/8$ and using
the lower bound on the mollifier gives \eqref{sl:lap}.

Now $\mathcal M_0=\mathcal M-\sym E+\|E\|_\infty I\ge\delta I$ and
$\int \mathcal M_0:D^2\varphi=\int F\cdot\nabla\varphi$ for every
smooth compactly supported test function. Take a nonnegative cutoff
supported in $B_3$ and equal to one on $B_2$. Multiply it by
$p*\varrho_\epsilon$, normalized to vanish at the origin, and test
with the product. The uniform Lipschitz bound controls all terms
where a derivative falls on the cutoff. By positivity of the
Hessian,
\[
 \int_{B_2}\delta\,\Delta(p*\varrho_\epsilon)
          \le C_n(\|\mathcal M_0\|_1+\|F\|_1).
\]
Applying Fatou's lemma and the lower bound for the Laplacian,
then taking the supremum over $g$, proves the lemma.
\end{proof}

We will also need the following estimate for the Newtonian
potential. For bounded $g$ of compact support, the operators
$\partial_i\partial_j\Delta^{-1}$, with $\Delta^{-1}$ denoting
the Newtonian potential, satisfy
\begin{equation}\label{sl:cz}
        \|\partial_i\partial_j\Delta^{-1} g\|_p
                \le C_{n,p}\|g\|_p,\qquad 1<p<\infty .
\end{equation}
The Fourier multipliers $\xi_i\xi_j/|\xi|^2$ give the $L^2$
estimate. Away from the origin the gradients of the kernels are
bounded by $C|x|^{-n-1}$ by differentiation of the fundamental
solution.

For $a>0$, take the maximal dyadic cubes on which the average of
$|g|$ exceeds $a$. The cubes are disjoint and have total volume at
most $\|g\|_1/a$. By maximality the average on each is at most
$2^na$. Replace $g$ by its average on each cube. By Lebesgue
differentiation the resulting function has squared $L^2$ norm at
most $2^na\|g\|_1$. The remainder $g_Q$ on each cube $Q$ has
integral zero and $\sum_Q\|g_Q\|_1\le2\|g\|_1$. Thus outside
$4\sqrt n\, Q$ we may subtract the kernel evaluated at the center
of $Q$. The $L^1$ norm of the transform of the remainder outside
the enlarged cube is bounded by $C\|g_Q\|_1$, by integration of
$C\,\operatorname{diam}(Q)|x-x_Q|^{-n-1}$, where $x_Q$ is the center.
The sum of the remainders converges in $L^2$ before and after
applying the operator. Summing over the cubes and applying
Chebyshev's inequality gives the weak $(1,1)$ estimate.

For $1<p<2$ we split $g$ at the level $|g|=a$ and apply the weak
estimate to the part above this level and the $L^2$ estimate to the part
below it. Integrating the distribution function estimate against
$a^{p-1}\dd a$ and evaluating $\int_0^{|g|}a^{p-2}\dd a$ and
$\int_{|g|}^\infty a^{p-3}\dd a$, we obtain \eqref{sl:cz}. The remaining
exponents follow by duality since the operators are self-adjoint.

\subsection{Rescaling and uniform integrability}
Let $r_j$ and $t_j$ be two sequences of positive numbers decreasing
to zero with $r_j/t_j\to\rho<\infty$, and let $Q_j\to I$ be a
sequence of orthogonal matrices. We rescale the map by
$f_j(z)=r_j^{-1}Q_j^*f(r_j z)$. A subscript $j$ on a tensor means
evaluation at $r_j z$ in the rotated target frame, with no further
rescaling. Thus $B_j(z)=Q_j^*B(r_j z)$ and $a_j=Q_j^*a$.
For now we assume
\begin{equation}\label{sl:growth}
 \limsup_j\av{B_R}{\mu_j/t_j^2}\le C R^2
                       \qquad\text{for every }R\ge1 ,
\end{equation}
where $\av{B_R}{\cdot}$ denotes the Euclidean average and $C$ is
independent of $R$. At our point of differentiability,
$f_j\to Xz$ uniformly on each fixed ball. By the Lebesgue point
condition and the uniform gradient bound, $Df_j,B_j\to X$ in
$L^p$ for every finite $p$. Rescaling \eqref{sl:double} and
\eqref{sl:errors} gives
\begin{align}
 \Div(\mathcal T_j-\mathcal M_j+E_j)&=r_j R_j,\qquad
 \Div^2\mathcal M_j=\Div^2 E_j-\Div\big(r_j(R_j-a_j)\big),
                                            \label{sl:rescale}\\
 |E_j|+r_j|R_j-a_j|+|B_j-Df_j|&=O_R(r_j^2)
                                  \quad\text{on }B_{4R}.\notag
\end{align}
Applying Lemma~\ref{sl:convex} on $B_{4R}$ by rescaling, and using
\eqref{sl:growth} and \eqref{sl:alg}, we obtain
\begin{equation}\label{sl:delta}
 \|\delta_j\|_{L^q(B_{2R})}\le C_R t_j^2,\qquad
 \|W_j\|_{L^{2q}(B_{2R})}\le C_R t_j,\qquad q=n/(n-1).
\end{equation}

To prove uniform integrability of $\mu_j/t_j^2$ on $B_R$, we
have to estimate the part of the trace which the scalar bound
above may miss. Fix $R\ge1$, let $\lambda=\min_i\lambda_i>0$ and set
\[
 \mathcal B_j=\{z\in B_{2R}:\lambda\mu_j>2L\delta_j\}.
\]
Off $\mathcal B_j$, uniform integrability follows from
\eqref{sl:delta}. On $\mathcal B_j$, the bound for $\mathcal M_j:B_j$
and positivity of the limiting differential give
\begin{equation}\label{sl:bad}
 \tfrac12\lambda\mu_j<\mathcal M_j:(X-B_j)\le\mu_j |X-B_j|.
\end{equation}
Thus $|\mathcal B_j|\to0$ by convergence in measure of the
differentials. We still have to show that the mass of $\mu_j$
on $\mathcal B_j\cap B_R$ is $o(t_j^2)$.

Choose smooth cutoffs $\eta,\chi$ taking values in the unit interval such that
$\eta=1$ on $B_R$ with support in $B_{5R/4}$, and $\chi=1$
on $B_{3R/2}$ with support in $B_{2R}$. To use the double
divergence equation we split off a Hessian from $V_j=Df_j-X$.
Write
\[
 w_j=\Delta^{-1}\tr(\chi V_j),\qquad
 Z_j=D\Delta^{-1}\Div\big(\chi(V_j-V_j^*)\big),\qquad
 Y_j=\chi V_j-D^2w_j-Z_j .
\]
The Laplacian acts componentwise. On $B_{3R/2}$ we have
$\Delta Y_j=0$, since distributional differentiation gives
$\Delta V_j=D^2\tr V_j+D\Div(V_j-V_j^*)$. By \eqref{sl:cz},
$\|D^2w_j\|_n=o(1)$ and $\|Y_j\|_2=o(1)$. The interior harmonic
estimate gives $\|Y_j\|_{L^\infty(B_{5R/4})}=o(1)$. For the
skew-symmetric part we have $\|Z_j\|_{2q}\le C_R t_j$ by
\eqref{sl:delta} and \eqref{sl:rescale}. Since $\|\chi V_j\|_{2n}\to0$,
H\"older's inequality applied to the fundamental solution and its
gradient gives $\|w_j\|_{C^1(B_{2R})}=o(1)$. Indeed, on bounded sets
both kernels are bounded by $C_R|z|^{1-n}$, which belongs locally
to $L^{2n/(2n-1)}$.

Testing the second equation in \eqref{sl:rescale} against $\eta w_j$
gives
\begin{align*}
 \int \eta\,\mathcal M_j:D^2w_j
  &=\int\!\big[E_j:D^2(\eta w_j)+r_j(R_j-a_j)\cdot\nabla(\eta w_j)\big]\\
  &\quad-\int \mathcal M_j:(w_jD^2\eta+2\nabla\eta\otimes\nabla w_j)
   =o(t_j^2).
\end{align*}
Smooth approximation in $W^{2,n}$ justifies this test since the
coefficients are bounded for fixed $j$. The last equality uses
the preceding bounds and $\int_{B_{2R}}\mu_j=O_R(t_j^2)$. Off
$\mathcal B_j$, the integral on the left is $o(t_j^2)$ by
\eqref{sl:delta} and the $L^n$ estimate for the Hessian.
Subtracting gives the same bound on $\mathcal B_j$, namely $o(t_j^2)$.

Multiply \eqref{sl:bad} by $\eta$ and integrate over the exceptional
set. Replacing $B_j-X$ by $V_j$ costs $O_R(r_j^2t_j^2)$. We just
estimated the Hessian term. The uniform interior bound for $Y_j$
gives a contribution of order $o(t_j^2)$. For the last term we use
$|\mathcal M_j|^2\le2L\mu_j$ and obtain
\[
 |\mathcal M_j:Z_j|\le\tfrac14\lambda\mu_j+C|Z_j|^2,\qquad
 \int_{\mathcal B_j}|Z_j|^2\le
           |\mathcal B_j|^{1/n}\|Z_j\|_{2q}^2=o(t_j^2).
\]
The first term on the right can be absorbed into the left hand
side of the integrated inequality. This proves the mass bound
on $\mathcal B_j\cap B_R$ and hence, by the $L^q$ bound on the
complement, uniform integrability. In particular, on each fixed ball
\begin{equation}\label{sl:vanish}
  \int (\mu_j+|B_j-X|)\mu_j/t_j^2\to0,\qquad
                          \mathcal M_j/t_j\to0\quad\text{in }L^2 ,
\end{equation}
since the first factor in the integrand is uniformly bounded and
converges to zero in measure, and $|\mathcal M_j|\le\mu_j$.

\subsection{The limiting skew-symmetric matrix field}
Let $b_*=L-\tr X\ge0$. On the space of skew-symmetric matrices, we
define
\[
 \mathcal L K=XK+KX,\qquad
 \mathcal H=I+b_*\mathcal L^{-1},\qquad
 \mathcal Q(K)=\tfrac12\big(b_* K^*K+\tr(K^*K X)I\big).
\]
The operator $\mathcal L$ is self-adjoint and positive definite, with
eigenvalues $\lambda_i+\lambda_j$ for $i<j$. Setting
$K^0=\mathcal L^{-1}W$, we claim that
\begin{equation}\label{sl:taylor}
 |\mathcal T-\mathcal H W|^2+
       |\mathcal M-\mathcal Q(K^0)|\le C |B-X|\mu .
\end{equation}
For $|B-X|\ge\lambda/2$ use \eqref{sl:alg}. Otherwise $P$ is
orthogonal and $\sym B,U\ge(\lambda/2)I$. Put $N=P-I$. The polar
decomposition gives $B^*N+NU=W$. Pairing with $N$ yields
$|N|\le\lambda^{-1}|W|$, so $|U-X|+|b-b_*|\le C|B-X|$. Subtract
$B^*K^0+K^0 U$ from both sides and pair with $N-K^0$. This gives
$|N-K^0|\le C|B-X||W|$. Now $2D_0=N^*N$ and $\delta=D_0:U$, so
substitution gives \eqref{sl:taylor}.

Let $\Omega_j=W_j/t_j$ and $K_j=\mathcal L^{-1}\Omega_j$. It follows
from \eqref{sl:taylor} and \eqref{sl:vanish} that
\[
   \mathcal T_j/t_j-\mathcal H\Omega_j\longrightarrow0
       \quad\text{in }L^2_{\loc},\qquad
   \mathcal M_j/t_j^2-\mathcal Q(K_j)\longrightarrow0
       \quad\text{in }L^1_{\loc}.
\]
Passing to a subsequence we have $\Omega_j\rightharpoonup\Omega$
weakly in $L^2$ on each fixed ball by \eqref{sl:delta}. Identify a
skew-symmetric matrix $Z$ with the two-form
$\sum_{i<j} Z_{ij}\dd z_i\wedge\dd z_j$. Since $Df_j-Df_j^*$ is
closed, \eqref{sl:rescale} and \eqref{sl:vanish} give
\[
       \dd\Omega_j\to0,\qquad
       \Div(\mathcal H\Omega_j)\to\rho a
                         \quad\text{in } H^{-1}_{\loc}.
\]
To pass to the limit in the quadratic term we need strong
convergence. The symbol $Z\mapsto(\xi\wedge Z,(\mathcal H Z)\xi)$
is injective for $\xi\ne0$. Indeed, for any element in the kernel,
$Z$ is divisible by $\xi$, whereas $\mathcal H Z$ is orthogonal
to all such two-forms. Thus $Z=0$ by positive definiteness.
Compactness of the unit sphere and Plancherel's identity give,
for every compactly supported $L^2$ field of skew-symmetric
matrices $Z$,
\[
 \|Z\|_2\le C\big(\|Z\|_{H^{-1}}+
       \|\dd Z\|_{H^{-1}}+\|\Div(\mathcal H Z)\|_{H^{-1}}\big)
                    \quad\text{on }\RR^n .
\]
Take $Z$ to be a cutoff times $\Omega_j-\Omega$. The zeroth
order term and the terms where a derivative falls on the cutoff
tend to zero by compactness of the inclusion of $L^2$ into
$H^{-1}$ for functions supported in a fixed compact set. This gives
local strong convergence. Setting $K=\mathcal L^{-1}\Omega$, we
obtain
\begin{align}
 W_j/t_j&\to\mathcal L K,\qquad
 \mathcal T_j/t_j\to(\mathcal L+b_*I)K
                     &&\text{in }L^2_{\loc},\notag\\
 \mathcal M_j/t_j^2&\to\mathcal Q(K)
                     &&\text{in }L^1_{\loc},\label{sl:strong}\\
 \dd(\mathcal L K)&=0,\qquad
       \Div((\mathcal L+b_*I)K)=\rho a
                     &&\text{on }\RR^n .\notag
\end{align}
The mean square of $\Omega$ is bounded by $CR^2$ on $B_R$ for
$R\ge1$ by \eqref{sl:growth} and \eqref{sl:alg}. Hence it defines
a tempered distribution. The right hand sides of the system are
constant and the symbol has a smooth left inverse away from the
origin. Thus the Fourier transform is supported at the origin.
The growth bound restricts the degree of the resulting polynomial
to at most one, so $K$ is affine.

\begin{lemma}\label{sl:skew}
Let $K$ be an affine skew-symmetric matrix field satisfying
$\dd(\mathcal L K)=0$. Then $\Div^2(K^*K)\ge0$, and equality holds only
if $K$ is constant. Consequently, we have
\[
 \Div^2\mathcal Q(K)\ge
              \sum_l|(\partial_l K)X^{1/2}|^2 .
\]
\end{lemma}
\begin{proof}
Since $K^*K=KK^*$ and the field is affine, a direct computation gives
\[
       \Div^2(K^*K)=|\Div K|^2+
              \sum_{a,i,j}\partial_j K_{ai}\,\partial_i K_{aj}.
\]
In the sum, terms with $i=j$ are squares and those with $a=i$
or $a=j$ vanish. For three distinct indices $i,j,l$, put
$x=\partial_l K_{ij}$, $y=\partial_i K_{jl}$ and $z=\partial_j K_{li}$.
The six permutations contribute $-2(xy+yz+zx)$. By closedness,
\[
       \lambda_i(x+z)+\lambda_j(x+y)+\lambda_l(y+z)=0 .
\]
Since the coefficients are positive, either all three pairwise
sums vanish or two have opposite signs. In the second case their
product is negative and equals $xy+yz+zx$ plus a square. Thus
each triple contributes a nonnegative term, with equality only
when all three derivatives vanish. Together with the squares this
accounts for all first derivatives. The last assertion follows by
taking the Laplacian of $\tr(K^*K X)/2$.
\end{proof}

\subsection{Choice of the rescaling parameters}
At each radius we first rotate the target frame to minimize the
average trace. For $Q\in O(n)$ the trace in this frame is
$\mu_Q=nL-\tr(Q^*(bP+nB))$. Write
\[
    h_r(Q)^2=\av{B_r}{\mu_Q},\qquad
    \av{B_r}{bP+nB}=Q_r H_r
\]
where we take the polar decomposition in the second equality
for small $r$. Since $B$ has Lebesgue value $X>0$ at the origin,
uniqueness and continuity of the polar factor at invertible matrices
give $Q_r\to I$ and $H_r\to b_*I+nX>0$. We have
\begin{equation}\label{sl:frame}
 h_r(Q)^2=e_r^2+\tfrac12|(Q-Q_r)H_r^{1/2}|^2,
                      \qquad e_r=h_r(Q_r),
\end{equation}
by subtracting the two traces. Hence $e_r$ is the minimum and
tends to zero. Inclusion of the balls gives
$h_r(Q_{2r})\le2^{n/2}e_{2r}$ and therefore $|Q_r-Q_{2r}|\le C e_{2r}$.

Fix $r_0$ sufficiently small and consider the radii $2^{-m}r_0$,
$m\ge0$. Suppose $e_r/r$ is unbounded along these radii.
Choose $r_j\to0$ so that the ratio exceeds all its preceding
values and tends to infinity. Set $t_j=e_{r_j}$, passing to a
subsequence so these numbers decrease to zero, and let
$Q_j=Q_{r_j}$. Then $r_j/t_j\to0$. For $2^l r_j\le r_0$ we have
$e_{2^l r_j}\le 2^l t_j$ by the choice of radii. Summing the
bounds on successive rotations and using \eqref{sl:frame} gives
$h_{2^l r_j}(Q_j)\le C 2^l t_j$. For each fixed $R\ge1$ take
$R\le2^l<2R$. Inclusion of the balls gives \eqref{sl:growth}.

Hence \eqref{sl:strong} applies. Divide the second equation of
\eqref{sl:rescale} by $t_j^2$. Both errors tend to zero since
$r_j/t_j\to0$, so $\Div^2\mathcal Q(K)=0$. By Lemma~\ref{sl:skew},
$K$ is constant.

The minimizing rotation forces this constant to vanish. Indeed,
the average of $b_jP_j+nB_j$ over $B_1$ is symmetric. Thus
$\mathcal T_j+(n/2-1)W_j$ has average zero there. Dividing by
$t_j$ and applying \eqref{sl:strong} gives $(b_* I+(n/2)\mathcal L)K=0$,
so $K=0$. The normalization $\av{B_1}{\mu_j/t_j^2}=1$ now
contradicts the strong convergence in \eqref{sl:strong}.

Thus $e_r\le Cr$ for all sufficiently small dyadic radii. Summing
the differences of successive rotations down to zero gives
$|Q_r-I|\le Cr$ at these radii. By \eqref{sl:frame} and inclusion
of concentric balls,
\begin{equation}\label{sl:decay}
                   h_r(I)\le Cr
         \qquad\text{for every sufficiently small radius }r .
\end{equation}

\subsection{Evaluation of the curvature terms}
\begin{proof}[Completion of the proof of Proposition~\ref{sl:prop}]
Take $r_j=t_j$ decreasing to zero and $Q_j=I$. By \eqref{sl:decay}
we have the required growth bound and hence, along a subsequence,
\eqref{sl:strong}. At this scale both metrics contribute to the
limit. In normal coordinates the positive square roots of the two
metric matrices have the same quadratic term
\[
        C(z)=\tfrac16\big(|z|^2 I-zz^*\big)
\]
as follows from the expression $\dd r^2+\sinh^2r\,g_{\mathbb S^{n-1}}$
for the hyperbolic metric in polar coordinates. Let
$\widehat C(z)=C(Xz)$ and
$A_*=X+b_*I=\operatorname{diag}(d_1,\ldots,d_n)$. We claim that
$E_j/r_j^2\to E_2$ and $(R_j-a)/r_j\to R_1$ in $L^1$ on each fixed ball,
where
\begin{align*}
 E_2&=(\tr C)A_*+\widehat C A_*-A_*C
                           +\mathcal N(XC-\widehat C X),\\
 (R_1)_i&=k\sum_l(\Hess V(0))_{il}\lambda_l z_l+
              \sum_l d_l\lambda_l(\partial_i C_{ll})(Xz).
\end{align*}
Indeed, $\gamma=1+\tr C+O(|z|^3)$ and the quadratic correction in
$Df-B$ is $Df\, C-C(f)Df$. On compact sets $f_j\to Xz$ uniformly.
The bounded factors $Df_j,A_j$ multiplying the metric errors
converge in measure to $X,A_*$, respectively. At the origin of
the target coordinates the ordinary and covariant Hessians of $V$
agree.

For $i\ne l$, let $c_{il}=\partial_i C_{ll}-\partial_l C_{il}$. Then
$c_{il}(z)=z_i/2$. Computing the divergence by rows, we obtain
\begin{align*}
 (\Div E_2-R_1)_i
   &=\sum_{l\ne i}(b_*+\lambda_i+\lambda_l)
                \big(c_{il}(z)-\lambda_l c_{il}(Xz)\big)\\
   &\hspace{8mm}-k\sum_l(\Hess V(0))_{il}\lambda_l z_l .
\end{align*}
The source metric gives opposite coefficients for the derivatives
of $C_{ll},C_{il}$, namely $d_i+\lambda_l$ and its negative.
Differentiating $C_{il}(Xz)$ gives the coefficient
$(d_l+\lambda_i)\lambda_l$ of $\partial_l C_{il}$. In the target
terms the coefficient of $\partial_i C_{ll}$ is
$-\lambda_i\lambda_l-d_l\lambda_l$ after subtraction of $(R_1)_i$.
The terms with equal indices cancel.

Dividing the second equation in \eqref{sl:rescale} by $r_j^2$,
we pass to the limit by \eqref{sl:strong}. The computation above
and Lemma~\ref{sl:skew} give
\begin{align*}
 0\le\Div^2\mathcal Q(K)
  &=\Div^2 E_2-\Div R_1\\
  &=\sum_{i<l}(b_*+\lambda_i+\lambda_l)(1-\lambda_i\lambda_l)
             -k\sum_i\lambda_i(\Hess V(0))_{ii}.
\end{align*}
The assumption $\Hess V\ge I$ now gives \eqref{sl:claim}.
\end{proof}
\subsection{Proof of the volume comparison}\label{ga:comparison}
\begin{proposition}\label{ga:volume}
For the above boundary data, fix $k>n-1$ sufficiently large.
Then for every sufficiently large $L$, we have $|\det\dd u|\le1$ almost everywhere on $u^{-1}(D)$.
In particular, $\Vol N\le\Vol M$.
\end{proposition}
\begin{proof}
Over a neighborhood of $D$ the two corrections $A,\Phi$ vanish.
Thus the minimizer satisfies the low-phase equation for
$E_L(\dd u)+k V$. By Propositions~\ref{sd:prop} and~\ref{ga:threshold}
we can apply Proposition~\ref{sl:prop} here. Indeed, on any compact
subset of $u^{-1}(D)$ a sufficiently small variation still takes
values in the hyperbolic region, and $\Hess V\ge I$ by Hessian
comparison.

At a point of full rank let $\lambda_i$ denote the singular values
of the differential and put $s=\sum_i\lambda_i$ and $b=L-s$. At
almost every such point we have
\[
 \sum_{i<j}(b+\lambda_i+\lambda_j)
               (\lambda_i\lambda_j-1)+k s\le0.
\]
Each singular value occurs once for every other index in the
linear term. Thus
\[
 b\left(\sigma_2-\binom n2\right)
       +(k-n+1)s+\sum_{i<j}(\lambda_i+\lambda_j)
                                    \lambda_i\lambda_j\le0 .
\]
By our choice of the coefficient of the potential, the middle
term is strictly positive. Since the last term is nonnegative,
the first term is strictly negative. The threshold bound now gives $b>0$ and
$\sigma_2=\sum_{i<j}\lambda_i\lambda_j\le\binom n2$.
Thus the arithmetic mean of the pairwise products of the singular
values is at most one. Their geometric mean is $|\det\dd u|^{2/n}$,
which proves the Jacobian estimate. At the remaining points of
differentiability the Jacobian vanishes.

The minimizer is Lipschitz up to the boundary, where the prescribed
map has degree one about each point of $D$. For any smooth function
with compact support in $D$, the degree formula gives
\begin{equation}\label{ga:degree}
        \int_\Omega f(u)\det\dd u\,\dd V=\int_D f\,\dd V_Y .
\end{equation}
Indeed, we can approximate the map in local coordinates by smooth
maps both uniformly and strongly in $W^{1,n}$. Uniform convergence
preserves the degree on the support of the test function since
this support is disjoint from the image of the boundary. Strong
convergence allows us to pass to the limit in the integral.
Taking nonnegative test functions bounded by one and increasing
to one on $D$, we obtain $\Vol D\le\Vol\Omega$.

Note that this last inequality contains none of the parameters
in the functional. For fixed $D$ we first move the supporting
hyperplanes inward and smooth the target, then choose $R$ large
and perturb the target metric. With this target fixed we smooth
the source as in Section~\ref{gs:source}. On each smooth domain
we choose the correction terms, then $k$ and finally $L$. The
threshold can therefore depend on the smoothing. Letting the
domains tend to $M$ and then exhausting $N^\circ$ proves the
volume comparison.
\end{proof}
\section{A constrained variational problem on the original polytope}
\label{ca:section}

For the degree argument we prescribed the boundary map on the
rounded polytope. To study equality we shall need estimates for
pullbacks of two-forms up to the relative interior of each
codimension one face. We now work on the original polytope and
allow the boundary values on each such face to vary in a ball. We minimize the $1$-Schatten
energy, i.e., the integral of the trace norm of the differential,
with a pointwise upper bound on this norm.

Fix $D$ and take $Y$ and the balls $C_i$ as in
Proposition~\ref{gt:prop}. We use $L$ for the pointwise upper
bound, chosen independently of the threshold in the Dirichlet
problem. Let $h_i(y)$ denote the distance to the center of $C_i$
minus its radius, and let $M_i,F_i$ be the corresponding codimension one faces.

A Lipschitz map $u:M\to Y$ is admissible if $u(M_i)\subset C_i$
for each $i$. Let $u_0$ be a Lipschitz homeomorphism onto $N$
inducing the marking. To construct one, take the barycentric
subdivisions in Klein coordinates, map corresponding simplices
affinely onto one another and pass to spatial coordinates on
the target. Each codimension one face of the target lies in the
interior of its ball. Thus $u_0$ satisfies the boundary constraints
strictly, even where several such faces meet.

For $L$ at least the essential supremum of $S(\dd u_0)$, set
\[
  m(L)=\inf\left\{\int_M S(\dd u)\dV:
        u\text{ admissible},\quad S(\dd u)\le L\ \text{a.e.}\right\}.
\]
As $L\to\infty$, these infima decrease to the infimum $I_Y$
of the same integral over all admissible maps.

In orthonormal frames, write
\[
 F=\dd u,\qquad B=(F^*F)^{1/2},\qquad
 S=S(F)=\tr B,\quad A=\sigma_2 B,\quad J=|\det F|.
\]
Unless otherwise specified, we use the Hilbert--Schmidt norm in
scalar estimates for matrices. We write $P:F=\tr(P^*F)$,
$\sym P=(P+P^*)/2$ and $\skw P=(P-P^*)/2$. We take the divergence
of a matrix field row by row and denote the divergence of the
resulting vector field by $\Div^2$. The dual norm of $S$ is the
operator norm. If a contraction $P$ satisfies $P:F=S(F)$, then
in singular frames we see that
\begin{equation}\label{polar}
 F=PB,\qquad P^*F=B,\qquad FP^*=(FF^*)^{1/2}.
\end{equation}
These identities hold also at points of deficient rank.

\begin{proposition}\label{prop:var}
Let $L_0=\|S(\dd u_0)\|_\infty$. For each $L\ge L_0$, the
infimum $m(L)$ is attained. Moreover, we can choose the
minimizers $u=u_L$ so that their images are contained in a
fixed compact ball. For each such minimizer with $L>2L_0$,
there exists a bounded positive linear functional $\Pi$ on
$L^\infty(M)$ such that
\begin{align}
 \Pi(S-L)&=0,\qquad L\Pi(1)\le2(m(L/2)-m(L))\longrightarrow0,
                                                         \label{budget}\\
 0&\le\int_M(S(\dd w)-S)\dV+\Pi(S(\dd w)-L)               \label{finite}
\end{align}
for any admissible map $w$. Here we impose no upper bound
on the trace norm of the differential of $w$.

Furthermore, there exist a measurable polar contraction $P$
as in \eqref{polar} and a bounded linear functional $\Lambda$
on the space of $L^\infty$ matrix fields such that
\begin{align}
 |\Lambda(H)|&\le\Pi(S(H)),\qquad
                \Lambda(fF)=L\Pi(f),\label{mult}\\
 0&\le\int_M P:\nabla V\dV+\Lambda(\nabla V) .\label{outer}
\end{align}
Here $f$ is any bounded measurable function and $V$ is any
Lipschitz vector field along $u$ satisfying
$\ip{V}{\nabla h_i(u)}\le0$ on $M_i\cap u^{-1}(\partial C_i)$
for each codimension one face. In particular, for a vector field supported
in the interior we can take both signs.
\end{proposition}

\begin{proof}
Take the nearest point projection onto a closed ball containing
all the constraint balls
and the image of $u_0$. This projection fixes
the boundary values of every admissible map and does not increase
the length of the differential in any direction. In particular, it does not
increase $S$. The pointwise bound gives an $L$-Lipschitz bound
on the map. Indeed, apply the scalar gradient bound to the
distance from the image to a fixed target point and use the
convexity of $M$.

We may thus take a minimizing sequence converging uniformly,
with weak star convergence of the coordinate derivatives. The factors
converting these derivatives to orthonormal frames converge
uniformly. Testing against bounded measurable fields of
contractions gives lower semicontinuity of the integral.
The same argument on each measurable subset gives the pointwise
bound for the limit. Hence the infimum is attained.

For two admissible maps let $u_t=[u,w]_t$ denote the pointwise
geodesic interpolation at a fixed $t$. By convexity of distance, the derivatives with
respect to the two endpoints have operator norms at most
$1-t,t$, respectively. The chain rule and the ideal property
of the trace norm give
$S(\dd u_t)\le(1-t)S(\dd u)+tS(\dd w)$.
The interpolating maps are admissible by convexity of the balls.
Thus in $L^\infty(M)\times\RR$ we can separate the open convex set
\[
 \left\{\left(S(\dd w)-L+f,\ \int_M S(\dd w)\dV+a\right):
   w\text{ admissible},\quad\operatorname{ess\,inf} f>0,\quad a>0\right\}
\]
from $(0,m(L))$.

Adding a nonnegative pair preserves this set, so both components
of the separating functional are nonnegative. The last component
cannot vanish since $u_0$ satisfies the pointwise bound strictly.
Normalizing this component to be one gives \eqref{finite}.
Taking $w=u$ and then $w=u_{L/2}$ gives \eqref{budget}, since
$m$ is nonincreasing and bounded below. Positivity also gives
$\Pi(fS)=L\Pi(f)$ for any bounded measurable function $f$.

On bounded matrix fields set $I(H)=\int_M S(F+H)\dV+\Pi(S(F+H))$.
Its one-sided directional derivative $I'_0$ at the origin is
continuous and sublinear. For any vector field $V$ as in the
proposition, we claim that $I'_0(\nabla V)\ge0$. The field
may be tangent to a constraint sphere at a point of contact.
Add $\epsilon\log_u u_0$ to $V$. By convexity and the strict
inequalities satisfied by the reference map on the codimension
one faces, the new field points strictly inward at every point
of contact. By compactness of these faces, the exponential variation is now admissible for
all sufficiently small positive times. After parallel translation,
its differential is
$F+t\nabla(V+\epsilon\log_u u_0)+O_\epsilon(t^2)$ in $L^\infty$.
Apply \eqref{finite}, take the one-sided derivative and let
$\epsilon\to0^+$.

Separate the strict epigraph of $I'_0$ from the convex cone
of pairs $(\nabla V,0)$. The epigraph projects onto the whole
space of matrix fields. We therefore obtain a bounded linear
functional $\mathcal A\le I'_0$ with $\mathcal A(\nabla V)\ge0$.
To separate the integral from the multiplier, regard this
functional as defined on the diagonal of two copies of the
space of matrix fields. By Hahn--Banach it extends to the
product with upper bound $\int_M S(H_1)\dV+\Pi(S(H_2))$.
The restriction to the first factor is integration against a
matrix field $P$ with $\|P\|_{\op}\le1$, by duality and the
$L^1$ bound. Denote the second restriction by $\Lambda$.
On the diagonal at $-F$ both bounds must be equalities since
$I'_0(-F)=-I(0)$. This gives the polar contraction and
$\Lambda(F)=L\Pi(1)$. Split $F=fF+(1-f)F$ for $0\le f\le1$.
Again the bound must be attained on both summands. This proves
the second identity in \eqref{mult}, first for these functions
and then by linearity for all bounded measurable $f$.
\end{proof}

The multiplier $\Pi$ acts on equivalence classes of bounded
measurable functions. The restriction of $\Pi$ to continuous
functions is represented by a positive Radon measure $\lambda$. Put
\begin{equation}\label{nu}
                  \nu_L=S\dV+L\dd\lambda .
\end{equation}
For a measurable set, we evaluate $\Pi(\mathbf1_E)$ on the
characteristic function in $L^\infty$. This need not give $\lambda(E)$. In particular, when we average
comparison maps below, we do not interchange the multiplier
with the integration in the averaging parameter.

For any bounded measurable field $H$ of symmetric positive
semidefinite endomorphisms along the map we have
\begin{equation}\label{positive}
                        \Lambda(HF)\ge0 ,
\end{equation}
since $S((I-tH)F)\le S(F)$ for small $t>0$ by positivity of
the field. The assertion follows by applying \eqref{mult}
to the perturbed matrix.
\subsection{A uniform distance estimate}
We need to pass from an integral bound on the distance to a
point to a uniform bound on a smaller ball. Near a corner the
point must belong to all the constraint balls of the incident
codimension one faces. We give the argument for distance to a closed ball,
allowing radius zero.

\begin{lemma}\label{lemma:clear}
Let the domain be the unit Euclidean ball centered at the origin
or its intersection with a fixed solid convex polyhedral cone
centered at the origin. Suppose that the metric on the domain
is uniformly equivalent to the Euclidean metric and the target
is a Hadamard manifold. Let $u$ be a Lipschitz map such that
$S(\dd u)\le L$ almost everywhere and the trace on each incident
face takes values in the corresponding ball. Assume that $P$
is a contraction, $\Pi$ is a positive functional and
\eqref{polar}, \eqref{mult} and \eqref{outer} hold with upper
bound $L$ for tests supported away from the spherical part of
the boundary. Let $C$ be a closed ball of radius $R\ge0$ in
the target such that the nearest point projection onto this
ball preserves the constraints on the incident faces.
For $d>0$, let
\[
       v=\dist(u,C)/d,\qquad M'=L/d .
\]
Suppose that $R/d\le K$ and $\Pi(1)\le A_0(M')^b$ for some
$b\ge0$. Then there exist $\eta_0>0$ and $M_0<\infty$ such that
\begin{equation}\label{clear:claim}
 M'\ge M_0,\quad\int_{B_1}(v-1)_+\dV\le\eta_0
                  \quad\Longrightarrow\quad\sup_{B_{1/2}}v\le2 .
\end{equation}
The smallness constant depends only on $K$, the cone and the
constants in the metric comparison. The constant $M_0$ may
also depend on $A_0,b$.
\end{lemma}

\begin{proof}
For simplicity of notation, we write $M$ for $M'$ in this proof.
Let $s$ be the distance to the center of $C$. For $1\le k\le2$,
we define
\[
 a=(v-k)_+,\qquad w=\min(a,1),\qquad
              Y_0=\nabla\big((s-R-kd)_+^2/2\big).
\]
For any nonnegative cutoff function, the vector field
$-\eta Y_0(u)$ is admissible. Indeed, wherever it is nonzero,
it points towards the nearest point of $C$. On the set where
$s>R+kd$, the radial eigenvalue of $\nabla Y_0$ is equal to
one. By the Hessian comparison theorem, each of the other
eigenvalues is bounded from below by
\[
          \frac{s-R-kd}{s}
           =\frac{a}{R/d+k+a}\ge c_K w,\qquad c_K=(K+3)^{-1}.
\]
Since $Z=\nabla(Y_0(u))$ vanishes almost everywhere on the zero
set of the vector field, we have $P:Z\ge c_K w S$ by
\eqref{polar}. Moreover, $S(F-tZ)\le(1-t c_K w)S$ for all
sufficiently small $t>0$. Here we only need an upper bound for
the Hessian on the compact image of each fixed map, with the
parameters fixed. It follows from \eqref{mult} that
$\Lambda(\eta Z)\ge c_K L\Pi(\eta w)$. Since $|Y_0|=da$, by
\eqref{outer} we obtain
\begin{equation}\label{clr:base}
 c_K\int\eta w (S/d)\dV+c_K M\Pi(\eta w)
                 \le\int a|\nabla\eta|\dV+\Pi(a|\nabla\eta|).
\end{equation}

The two terms on the right require different estimates for the
derivative of the cutoff. To keep the smallness constant in
\eqref{clear:claim} uniform, suppose $M\ge1$ and
$\int(v-1)_+\dV\le1$. The Lipschitz bound $C M$ for $v$ gives
$a\le C M^{n/(n+1)}$ on $B_{3/4}$. Indeed, if the truncation
takes the value $H$ at a point, then $a\ge H/2$ in the
intersection of the domain with the ball of radius
$c\min(H/M,1)$ about that point. Integrating and using the
uniform lower bound for the relative volume of balls in the
fixed Lipschitz domain proves the estimate. Thus
$a\le C M^{n/(n+1)} w$ on the ball of radius $3/4$.

For $1/2\le s<s+h\le3/4$, choose $\eta$ equal to one on $B_s$,
vanishing outside $B_{s+h}$, with
\[
  |\nabla\eta|\le C/h,\qquad
  |\nabla\eta|\le C\ell\eta+(C/h)e^{-\ell h/3},
                  \qquad \ell=c_0 M^{1/(n+1)}.
\]
Divide the interval of radii into three equal parts. On the
first let the cutoff decrease linearly to $\min(1,1/(\ell h))$,
on the second exponentially at rate $\ell$, and on the last
linearly to zero. Metric comparison gives both derivative bounds.
In \eqref{clr:base} use the first for the volume integral and
the second for the multiplier. If $c_0$ is small, the part
containing $\ell\eta$ is absorbed by the multiplier on the
left. We obtain
\begin{equation}\label{clr:cacc}
 \int_{B_s}w(S/d)\dV\le
   \frac C h\left(\int_{B_{s+h}}(v-k)_+\dV+
                     A_0 M^{b+1}e^{-cM^{1/(n+1)}h}\right).
\end{equation}

Let $r_i=1/2+2^{-i-2}$, $k_i=1+(1-2^{-i})/2$ and
$U_i=\int_{B_{r_i}}(v-k_i)_+\dV$.
We apply \eqref{clr:cacc} with $k=k_i$, $s=r_{i+1}$ and
$s+h=r_i$. For $v_i=(v-(k_i+k_{i+1})/2)_+$, we have
$|\nabla v_i|\le S/d$ and $w\ge c2^{-i}$ on $\{v_i>0\}$.
By the $W^{1,1}$ Sobolev inequality, including the lower order
term, we obtain
\[
  \|v_i\|_{L^{n/(n-1)}(B_{r_{i+1}})}\le
       C4^i\big(U_i+A_0 M^{b+1}e^{-c M^{1/(n+1)}2^{-i}}\big).
\]
The volume of the set where this truncation is positive is at
most $C2^i U_i$. It follows from H\"older's inequality that,
for $p=1+1/n$,
\[
 U_{i+1}\le C_0 C_1^i
        \big(U_i+A_0 M^{b+1}e^{-c M^{1/(n+1)}2^{-i}}\big)^p
\]
where $C_0,C_1$ are independent of $A_0,b,d$.

As the annuli get thinner, we lose the exponential decay in
the error term. We therefore stop at
$N=\lfloor(\log_2 M)/(2(n+1))\rfloor$. Up to this step the error
is bounded by $E=A_0 M^{b+1}\exp(-c M^{1/(2(n+1))})$.

We first choose $a>1/(p-1)$ and then choose $D_0$ sufficiently
large so that $C_0 C_1^i 2^p e^{-pD_0(i+a)}\le e^{-D_0(i+1+a)}$
for all $i$. Since $\log_2 p<1$, for all sufficiently large $M$
we have $E\le e^{-D_0(i+a)-p^i}$ for every $i\le N$.
By induction, $U_i\le e^{-D_0(i+a)-p^i}$ provided the initial
integral is at most $e^{-D_0a-1}$. In particular, $U_N=o(M^{-n})$.
If $v>2$ at a point in the ball of half the radius, then the
Lipschitz estimate gives a contribution of at least $cM^{-n}$
to the last integral from a ball of radius $c'/M$ intersected
with the domain. This intersection is contained in $B_{r_N}$
for all sufficiently large $M$, which gives a contradiction.
\end{proof}

For the Dirichlet minimizers we need the interior version
without a multiplier. Suppose the flux is a contraction $P'$,
$P'F^*$ is positive semidefinite with trace at least $c S(F)$,
and the same test field gives
\begin{equation}\label{cl:nomult}
    \int\eta w(S/d)\dV\le C\int a(|\nabla\eta|+\eta)\dV .
\end{equation}
Here $C$ is fixed and $a,w$ are the truncations used above.
The conclusion holds without a lower bound on the rescaled
threshold. Indeed,
piecewise linear cutoffs suffice, and the iteration with $E=0$
continues indefinitely. The bound then follows by continuity.

\subsection{A uniform bound for the images and an affine approximation}
Let $D_j\uparrow N^\circ$ be an exhaustion by open convex
polytopes such that $\overline D_j\subset D_{j+1}$, and fix
$o\in D_1$. Applying Proposition~\ref{gt:prop} with this choice
of the origin, we obtain a sequence of target metrics uniformly
equivalent to the Euclidean metric in spatial coordinates.
Denote by $C_i^j$ the corresponding balls and by $o_i^j$ their
centers. For each target, we choose $L=\ell_j\to\infty$ so that
\begin{equation}\label{gl:cap}
   \int_M S(\dd u_j)\dV\le I_j+1/j,\qquad
          \ell_j\Pi_j(1)\le1/j ,
\end{equation}
where $I_j=I_{Y_j}$. Such a choice is possible by
Proposition~\ref{prop:var}. Note that $I_j$ is uniformly
bounded, as can be seen by taking the fixed map $u_0$ as a
comparison map.

\begin{lemma}\label{uniformrange}
The averages of the minimizing maps in spatial coordinates
are uniformly bounded. In fact, the images of all these maps
are contained in a bounded set in spatial coordinates.
\end{lemma}
\begin{proof}
Recall that $o\in D_1$. Let $o_i^j$ be the center of $C_i^j$,
$v_i^j$ the unit tangent vector at $o$ pointing towards $o_i^j$,
and $\log_o^j$ the logarithm map in $Y_j$. We identify the
tangent spaces at $o$ using the common hyperbolic metric.
Choose $c>0$ so that the closed hyperbolic ball of radius $c$
centered at $o$ is contained in $D_1$. By the convexity of
the distance to $o_i^j$ and the first variation formula, we have
\[
       \langle v_i^j,\log_o^j y\rangle\ge
       d_{Y_j}(o,o_i^j)-d_{Y_j}(y,o_i^j)\ge c
                         \qquad(y\in C_i^j).
\]
Indeed, the initial segment of the geodesic to $o_i^j$ of
length $c$ lies in $D_1$, which is disjoint from $C_i^j$.

On $N$ the maps $\log_o^j$ converge uniformly to the hyperbolic
logarithm. Indeed, the two logarithms agree on $D_j$ by convexity
and uniqueness of geodesics. They are equicontinuous in spatial
coordinates by contraction of the logarithm and the uniform metric
upper bound. The union of the $D_j$ is dense in $N$.

Given a unit vector $a$, follow the hyperbolic ray from $o$
in the opposite direction $-a$ until it hits $\partial N$ at
a point $y\in F_i$. Since $y\in C_i^j$, the preceding inequality
gives, for all sufficiently large $j$ and uniformly in $a$,
\[
      \min_i\langle v_i^j,a\rangle
                  \le -c/(2\operatorname{diam}_{\HH} N).
\]

Let $b_j$ be the average of $u_j$ over $M$ in spatial coordinates.
By the $L^1$ Poincar\'e and trace inequalities on the fixed
polytope and the uniform bound for $\int S_j$, we have
$\int_{M_i}|u_j-b_j|\dd A\le C$ for every $i$. In particular,
each $C_i^j$ contains a point whose $Y_j$-distance from $b_j$
is uniformly bounded. By the contraction property of the
logarithm map, $\langle v_i^j,\log_o^j b_j\rangle\ge-C'$ for
all $i$. Applying the preceding estimate to the unit vector
in the direction of $\log_o^j b_j$ when this vector is nonzero,
we obtain a uniform bound for $d_{Y_j}(o,b_j)$. This gives
uniform bounds for $b_j$ and for the spatial $L^1$ norms
of the maps.

Cover $M$ by finitely many balls centered at points $x$ of $M$
so that each doubled ball meets only codimension one faces containing $x$.
In Klein coordinates each doubled ball cuts out a ball intersected
with a fixed polyhedral cone. In Lemma~\ref{lemma:clear} take the
ball of radius zero centered at $q=u_0(x)$. All the incident
constraint balls contain this point, so projection onto $q$
preserves the constraints. On these finitely many Lipschitz
domains we have uniform relative volume bounds and a uniform
$W^{1,1}$ Sobolev inequality. Choose the distance scale $d$
large, independently of $j$. The spatial $L^1$ bound makes
the initial integral small on each doubled ball, and the
rescaled upper bounds tend to infinity. Applying the lemma on
each ball of the cover proves the uniform bound.
\end{proof}

\begin{lemma}\label{ca:affine}
Suppose $u_j\to v$ in spatial $L^1$ along a subsequence.
Then $v\in BV$ and, for almost every $x\in M^\circ$, we have
along the same subsequence
\begin{equation}\label{ca:aff}
 \lim_{r\to0^+}\limsup_j r^{-1}
   \sup_{z\in B_r(x)}
       |u_j(z)-v(x)-D_{\ap}v(x)(z-x)|=0 .
\end{equation}
Here we use fixed local coordinates on the source and spatial
coordinates on the target.
\end{lemma}
\begin{proof}
The $BV$ bound follows from the bound for the $1$-Schatten energy
and the uniform equivalence of the metrics. At almost every
interior point $x$, the mean error of the affine approximation
$l(z)=v(x)+D_{\ap}v(x)(z-x)$ is $o(r)$ on $B_{2r}(x)$, by
the differentiation theorem for $BV$ functions \cite{AFP}.

For any $0<\alpha<1/4$, we cover $B_r(x)$ by finitely many
balls of radius $\alpha r/2$ centered in $B_r(x)$ and apply
the distance estimate on the balls of twice the radius. On
each such ball, we take as the fixed target point the value
of $l$ at its center and choose $d=C_x\alpha r$. We choose
$C_x$ large enough to dominate twice the oscillation of the
affine map divided by $\alpha r$, taking into account the
metric comparison. The upper limit as $j$ tends to infinity
of the rescaled initial excess is at most $o_r(1)\alpha^{-n-1}$.
Indeed, the limit of $\int_{B_{2r}(x)}|u_j-l|$ is $o(r^{n+1})$.

The ratio of the rescaled upper bound to the distance scale
is $\ell_j\alpha r/d$. Indeed, rescaling a ball of radius $t$
to the unit ball changes the bound on the trace norm to $t\ell_j$
and gives a multiplier of mass at most $t^{-n}\Pi_j(1)$.
This follows by extending the test fields by zero and changing
variables in \eqref{mult}--\eqref{outer}. Thus for small fixed
$r$ and then large $j$, Lemma~\ref{lemma:clear} applies on each
doubled ball. The uniform error on the cover is at most
$C'_x\alpha r$. Now let $\alpha$ tend to zero.
\end{proof}

The same argument applies under \eqref{cl:nomult} whenever
the corresponding test centers are admissible.
\section{Uniform integrability of second minors near codimension one faces}\label{sec:area}

We shall pass to the limit in pullbacks of two-forms. Near a
codimension one face we can reflect the source across the
supporting hyperplane, but an ordinary average of the reflected
map need not take the face into its prescribed ball. We shall reflect the target as well.

Let $\Gamma$ be the union of the closed codimension two faces. As in
Section~\ref{ca:section}, put $B=((\dd u)^*\dd u)^{1/2}$ and
$A=\sigma_2(B)$. Fix the target and the upper bound on the
trace norm. Let $\nu_L$ be the measure in \eqref{nu}.

\begin{proposition}\label{prop:area}
Let $K$ be a compact subset of an open set in $Y$ on which the
metric is hyperbolic. Let $\Omega=B_{2r}$ be a sufficiently
small ball which either lies in the interior of $M$ or is centered
in the relative interior of a codimension one face and meets
no other codimension one face. In the latter case, we consider
the full ball obtained by reflection across this face. Then we have
\begin{equation}\label{localarea}
  \int_{B_r\cap M\cap u^{-1}(K)}(SA+A^{3/2})\dV
           \le C_n r^{-2}\nu_L(B_{2r}\cap M).
\end{equation}
The constant is independent of the upper bound on the trace norm, the extension of the target metric and the choice of the
constraint ball. Consequently, for any $K\Subset
N^\circ$ and
any compact set $B'\subset M\setminus\Gamma$, the second minors
of $\dd u_j$ restricted to $B'\cap u_j^{-1}(K)$ are uniformly
integrable.
\end{proposition}

Take a smooth cutoff $0\le\eta\le1$ compactly supported in
$\Omega$, even across the face in the boundary case. Put
$H_\eta=\eta^2+|\nabla\eta|^2+|\nabla^2(\eta^2)|$ and extend it
by zero. We prove
\begin{equation}\label{c:sharp}
 \int_{\Omega\cap M\cap u^{-1}(K)}\eta^2(S\tr B^2-\tr B^3)\dV
             \le C_n\left(\int_{\Omega\cap M} H_\eta S\dV+
                                      L\Pi(H_\eta)\right).
\end{equation}
To deduce the proposition, denote the eigenvalues of the positive
factor by $\lambda_i\ge0$ and put
$Z=S\tr B^2-\tr B^3
=\sum_{i\ne j}\lambda_i^2\lambda_j$.
Then $SA=Z+3\sigma_3(B)$. Each triple of distinct indices gives
six terms in $Z$ whose geometric mean is the product of the
three eigenvalues. Summing the arithmetic-geometric mean
inequality over all triples counts each ordered pair once for
each choice of the third index. Thus $(n-2)Z\ge6\sigma_3(B)$,
so $Z\ge(2/n)SA$. Also $A\le S^2/2$. Take the cutoff equal to
one on $B_r$, supported in $B_{3r/2}$ and satisfying
$H_\eta\le C_n/r^2$. This gives \eqref{localarea}. A finite
cover and \eqref{gl:cap} give uniform integrability, since
$K\subset D_j$ for all large indices.

\subsection{An inequality for the trace norm}
For a linear map $T$, we write $|T|=(T^*T)^{1/2}$ in this
subsection. Suppose that three linear maps $T,A,B$ defined
on the same Euclidean space satisfy
$|Tv|\le |Av|+|Bv|$ for every vector $v$. We claim that
\begin{equation}\label{c:trace-norm}
                     S(T)\le S(A)+S(B).
\end{equation}
To see this, let $H=|A|+|B|$. On $(\ker H)^\perp$ we choose
an $H$-orthonormal basis $v_i$ such that
$|A|v_i=\lambda_i Hv_i$, where $0\le\lambda_i\le1$. Then
$|B|v_i=(1-\lambda_i)Hv_i$ and $\sum_i v_i\otimes Hv_i$
is the identity on this subspace. It follows that
\[
 \tr|T|=\sum_i\ip{|T|v_i}{Hv_i}
       \le\sum_i |Hv_i|^2=\tr H.
\]
This proves the claim, since the kernel of $H$ is contained
in the kernel of $T$.

\subsection{Reflection across a codimension one face and averaging}
Choose the normal ball $\Omega$ small enough to be strongly
convex. Since the face is totally geodesic, both half balls
are geodesically convex.

Denote by $\mathcal P_{x\to y}$ the parallel translation on
the source. Let $y=\exp_x(r\omega)$, where $|\omega|=1$.
If we vary $x$ and parallel translate $\omega$ along the
variation, the induced velocity is
\[
              \mathcal P_{x\to y}(I+R)\xi,\qquad \|R\|\le C r^2
\]
at $y$, where $\xi$ is the initial velocity of the variation.
We also have $\dd\exp_x|_{r\omega}=\mathcal P_{x\to y}(I+O(r^2))$.
These estimates follow by integrating the Jacobi equation with
initial data $(\xi,0)$ and $(0,\xi)$, respectively, and dividing
the value of the second Jacobi field at the endpoint by $r$.
For sufficiently small radii, the constants depend only on
the local curvature bounds. Recall that, for each fixed $r$,
the product of the volume measure at $x$ and the normalized
spherical measure in $\omega$ is invariant under the map
\[
              (x,\omega)\mapsto
              (y,-\mathcal P_{x\to y}\omega).
\]
Indeed, this follows from the invariance of the Liouville
measure under the geodesic flow and the reversal of the
velocity. We will only use this fact for geodesic segments
contained in the coordinate neighborhood.

Let $C\subset Y$ be the ball assigned to the codimension one face. Glue two
copies of $Y$ along $C$ by the identity map. Denote the resulting
space by $Z=Y_+\cup_C Y_-$. By Reshetnyak's gluing theorem
\cite[Theorem~9.39]{AKP}, it is a complete CAT$(0)$ space and each copy is
isometrically embedded as a convex subset. The projection
$p:Z\to Y$ is $1$-Lipschitz since any path from one copy to
the other meets $C$. The involution exchanging the copies
fixes precisely $C$.

Extend $u$ across this face to the full ball $\Omega$ by
simultaneously reflecting the source and interchanging the
copies of the target. The two definitions of $U:\Omega\to Z$
agree on the face since the trace belongs to $C$. The extension
is Lipschitz. We use $B,S$ for the projected map on the full
ball. For an interior ball use just one copy of the target.
In either case let $F$ denote the differential of the projected
map.

Let $0\le\eta\le1$ be a smooth cutoff function compactly
supported in $\Omega$, even across the face, and let
$\tau=\eta^2/2$. For $y=\exp_x(r\omega)$, we write
\[
 \overline f(x)=\frac1\delta\int_0^\delta
          \avg_{\omega\in\mathbb S^{n-1}} f(x,y)\,\dd r
\]
where $\delta$ is sufficiently small so that all the points
in the average lie in the coordinate neighborhood whenever
the center is near the support of the cutoff function.
Outside this neighborhood, we set products of the vanishing
cutoff function with such averages equal to zero.
We define $b(x)$ to be the unique minimizer in $Z$ of
\[
  \mathcal F_x(a)=(1-\tau(x))\frac{d^2(a,U(x))}{2}
          +\tau(x)\overline{\frac{d^2(a,U(y))}{2}}.
\]
When $\tau=0$, we take $b=U$. The existence and uniqueness
of the minimizer follow from completeness and the strong
convexity of the squared distance. By uniqueness, the map
commutes with the reflections. In particular, $b$ maps the
face into $C$. Hence $w=p b$ on $M\cap\Omega$, extended
by $u$ elsewhere, satisfies the boundary constraint.

For fixed trace norm bound and averaging radius, $b$ is
Lipschitz. Indeed, let $\mu,\nu$ be probability measures of
bounded support with barycenters $a,a'$. Write the strong
convexity inequality at each barycenter and add. This gives
\[
 d^2(a,a')\le \tfrac12\int
     [d^2(a',z)-d^2(a,z)+d^2(a,z')-d^2(a',z')]\,
                                                    \dd\pi(z,z')
\]
for any coupling $\pi$. The integrand, including the factor
$1/2$, is at most $d(a,a')d(z,z')$. To see this, integrate the
derivative of $(d^2(\cdot,z)-d^2(\cdot,z'))/2$ along the unit
speed geodesic from $a$ to $a'$. Off $C$, the absolute value of this
derivative is at most $d(z,z')$ by the first variation formula
and \eqref{c:lip}. The geodesic meets $C$ in an interval,
possibly empty or a single point. On this interval both
distances can be computed after projection into the original
target, so the same bound holds. Thus the distance between
barycenters is at most the average distance in any coupling.

For the measures defining the comparison map we pair the
centers, then pair the directions by parallel translation.
The unmatched mass equals the absolute difference of the cutoff
weights and costs at most this difference times a fixed diameter.
The Jacobi field estimates give the Lipschitz bound for the
paired directions. Pairing with a point mass at the center
value also gives $d(b(x),U(x))=O_L(\delta)$.

\subsection{Differentiating the average}
We keep the base point of the logarithm fixed. If $a\in Z$
lies outside $C$, a neighborhood of $a$ lies in one copy of
the target. Let $G_a(z)$ be the initial velocity of the geodesic
joining these points in unit time, with speed $d(a,z)$.
Put $G_a(a)=0$. For $a\in C$, put
$G_a(z)=\log^Y_{p(a)}p(z)$. Then
\begin{equation}\label{c:lip}
                    |G_a(z)-G_a(z')|\le d(z,z').
\end{equation}
For $a\notin C$ this follows from angle comparison in a CAT$(0)$
space. For $a\in C$ both the projection and the logarithm
are distance nonincreasing. Regard the vectors as elements of
$T_{p(a)}Y$. Difference quotients at the initial points of the
geodesics in each copy give Borel measurability in both
variables.

Fix $x$ and let $a=b(x)$. We set
\[
 g(y)=G_a(U(y)),\qquad E_y=\dd_y g\circ{\mathcal P}_{x\to y}.
\]
Note that in taking the derivative in $E_y$, we keep $a$ fixed.
It follows from \eqref{c:lip} that $|E_y v|\le|B_{xy}v|$,
where $B_{xy}$ is the parallel translate of $B(y)$ to $x$.
The inequality holds for almost every $y$ for each fixed $x$.
By taking difference quotients, we can choose jointly measurable
representatives of the derivatives. Let
\[
       T=\tau\,\overline{E_y(I+R)}
                 +(\bar g-g(x))\otimes\dd\tau .
\]
Here and below, $\bar g$ denotes the average of $g(y)$ with
$a=b(x)$ fixed.

\begin{lemma}\label{c:diff}
For almost every $x$ and every tangent vector $\xi$ at this
point, we have
\[
 |\dd w(x)\xi|\le (1-\tau)|F(x)\xi|+|T\xi|
\]
on the original half of the ball. The same estimate holds for
the projected maps on the reflected half.
\end{lemma}

\begin{proof}
Take a point of differentiability of both $p b,p U$ off the
reflecting hypersurface. When $a\in C$, require the same point
to be a density point of $\{b\in C\}$. This excludes only a null set. For
each $\xi$ we can choose $x_h=\exp_x(h\xi+o(h))$, $h\to0^+$,
so that $b(x_h)\in C$ whenever $a\in C$. Indeed, a ball of
radius any fixed positive multiple of $h$ about $\exp_x(h\xi)$
must meet the density set for small $h$. Now let the multiple
tend to zero.

If $a\notin C$, then $b(x_h)$ stays in the same copy of the
target for sufficiently small $h$. Let $a_h=b(x_h)$ and
$\ell=\log_{p(a)}^Y p(a_h)$. Then $|\ell|=d(a,a_h)$.
Moreover, the geodesic from $a$ to $a_h$ lies entirely in $C$
when $a\in C$.

Parametrize the geodesic on $[0,1]$. The right derivative of
$d^2(\cdot,z)/2$ at the initial point is $-\ip{\ell}{G_a(z)}$.
For $a\notin C$ the initial segment lies in a smooth neighborhood
and we use the first variation formula there. For $a\in C$ the
entire geodesic lies in both copies, so we use the first
variation formula in the copy containing $z$. This is why the
projected logarithm suffices at $a\in C$ even if
the boundary of $C$ is nonsmooth.

Along this same geodesic, $\mathcal F_x$ has nonnegative initial
derivative by minimality, whereas the initial derivative of
$\mathcal F_{x_h}$ is at most $-|\ell|^2$ by strong convexity
with modulus $|\ell|^2$ on $[0,1]$ and minimality at $1$.
Subtracting and applying Cauchy--Schwarz gives
\[
 |\ell|\le\left|
 (1-\tau(x_h))g(x_h)+\tau(x_h)\avg_{y_h}g(y_h)
              -(1-\tau(x))g(x)-\tau(x)\bar g\right|.
\]

Here $y_h$ is defined using the parallel translation of the
averaging direction from $x$ to $x_h$. The difference of the
two center values is bounded in norm by $d(U(x_h),U(x))$
by \eqref{c:lip}. With $a$ fixed, the derivative of the average
is $\overline{E_y(I+R)}\xi$. Indeed, $g$ is Lipschitz and
the averaging measure is absolutely continuous in $y$, so
we can apply the Jacobi field estimate and the bounded
convergence theorem. In particular, we never differentiate
the logarithm map with respect to its base point $a$.
Dividing by $h$ and passing to the limit proves the lemma.
\end{proof}

\subsection{The multiplier and the integral of the trace norm}
Choose a measurable orthogonal extension $Q$ of the polar
factor of $T$ so that $Q:T=S(T)$. Lemma~\ref{c:diff} and
\eqref{c:trace-norm} give
\[
 S(\dd w)\le(1-\tau)S+\tau\overline{Q:E_y}
      +C \tau\delta^2\bar S+\ip{Q\nabla\tau}{\bar g-g(x)}.
\]
In the integral we compare with the trace norm at the second
point. For the multiplier we must compare with the pointwise
upper bound. Accordingly, put
\[
 e_0(x,y)=S(y)-Q:E_y,\qquad e_1(x,y)=L-Q:E_y.
\]
Both differences are nonnegative. Where the differential is
defined we can write $E_y=K B_{xy}$ with $\|K\|_{\op}\le1$.
Hence
\begin{equation}\label{c:def}
         |Q^* E_y-B_{xy}|^2\le 2S(y)e_0(x,y).
\end{equation}
Indeed, in an orthonormal eigenbasis of $B_{xy}$ we can
expand the squares one column at a time.

\proofstep{Estimate for the multiplier}
We first show that
\[
           |Q^*(\bar g-g(x))|\le C\delta\sqrt{L\bar e_1}
                                             +CL\delta^3 .
\]
In normal coordinates, let $f(z)=Q^*g(\exp_x z)$, where
$Q,a$ are fixed. Then $\dd f=Q^* E_y+O(Lr^2)$, where $r=|z|$,
and we have
\[
  H=\dd f-(\dd f)^*+(\tr\dd f-L)I,\qquad
  \Delta f=\Div H,\qquad |H|\le C\sqrt{L e_1}+CLr^2 .
\]
Here the estimate for the skew-symmetric part follows from
\eqref{c:def}, and the estimate for the trace follows from
$0\le e_1\le2L$. The divergence identity follows by commuting
the distributional derivatives.

For almost every radius the derivative of the spherical average
of $f$ equals the spherical average of $H(r\omega)\omega$.
Indeed, testing the divergence identity against radial functions
shows that the flux of $\dd f-H$ across concentric spheres is
constant. Boundedness near the center forces this constant to
vanish. Radial integration and Cauchy--Schwarz give the pointwise
estimate, with uniform error for fixed trace norm bound and
source geometry. Since $|\nabla\tau|=\eta|\nabla\eta|$, Young's
inequality on the original domain gives
\[
 S(\dd w)-L\le (1-\tau)(S-L)-\tfrac12\tau\bar e_1
                      + C L\delta^2 H_\eta+o_L(\delta^2).
\]
Outside the region of variation, $S(\dd w)-L\le0$. Thus
\begin{equation}\label{c:cap}
                 \Pi(S(\dd w)-L)\le C L\delta^2\Pi(H_\eta)+o_L(\delta^2).
\end{equation}
Here we have estimated the average pointwise before applying
the positive functional. No countable additivity is needed.

\proofstep{Estimate for the integral of the trace norm}
By the fundamental theorem of calculus along radial geodesics,
we have
\[
 \bar g-g(x)=\int_0^\delta (1-r/\delta)
                       \avg_\omega E_y\omega\,\dd r .
\]
In the term involving the derivative of the cutoff function,
we replace $Q^*E_y$ by $B_{xy}$. By \eqref{c:def}, the
Cauchy--Schwarz inequality and Young's inequality, the resulting
error at each $x$ is bounded by
$\tau\bar e_0/2+C\delta^2|\nabla\eta|^2\bar S$.

We now integrate the remaining term over the full ball. For
each fixed radius, reversing the geodesics preserves the
measure in $x,\omega$ and changes the direction to the
negative of its parallel translate. The parallel translate of
$\nabla\tau(x)$ to $y$ is
$\nabla\tau(y)+O(r|\nabla^2\tau(y)|)+O_\eta(r^2)$.
The first term pairs with $B(y)$ applied to a unit vector whose
spherical average is zero. Therefore, the integral is bounded by
$C\delta^2\int|\nabla^2\tau| S+o_L(\delta^2)$.
Since $\tau$ has compact support, all the geodesic segments
involved in this argument lie in the coordinate neighborhood
for sufficiently small $\delta$. Similarly, by symmetry and
Taylor expansion,
$\int\tau(\bar S-S)=\int S(\bar\tau-\tau)
\le C\delta^2\int|\nabla^2\tau|S+o_L(\delta^2)$.
Since $\bar S\to S$ locally in $L^1$ for each fixed upper
bound, combining the above estimates gives
\[
 \int_{\Omega}(S(\dd(p b))-S)\,\dd V
  \le -\tfrac12\int_{\Omega}\tau\bar e_0\,\dd V
                  +C\delta^2\int_{\Omega} H_\eta S\,\dd V +o_L(\delta^2).
\]
For a ball centered on a codimension one face, the left hand
side is twice
the variation of the integral on the original half of the ball.
In the interior there is no such factor. It now follows from
\eqref{finite} and \eqref{c:cap} that
\begin{equation}\label{c:total}
  \int_{\Omega}\tau\bar e_0\,\dd V
      \le C\delta^2\left(\int_{\Omega\cap M} H_\eta S\,\dd V
                   +L\Pi(H_\eta)\right)+o_L(\delta^2).
\end{equation}

\subsection{The contribution of the negative sectional curvature}
Fix $x$ off the reflecting hypersurface with image in $K$.
Assume that $pU$ is differentiable there and that the point
is a Lebesgue point of its differential. Let $\delta$ tend to zero with $L$ fixed.
For small radii all the points being averaged lie on the same
side of the reflecting hypersurface. Projection onto the
corresponding convex copy of the target shows that the
barycenter $a$ lies there as well. Thus $G_a$ is the ordinary
logarithm on the whole set of values in the average, and we can
work in this copy of $Y$.

The estimate for the first moment
\[
 d(a,U(x))\le \tau\left|\overline{\log^Y_{U(x)}U(y)}\right|
                                                        =o_x(\delta)
\]
follows from the strong convexity of $\mathcal F_x$ and the
differentiability of $U$ at $x$. Let $v_y=\log^Y_{U(y)}a$ and
$d_y=|v_y|$. We take $k=1$. For the fixed point $x$ and all
sufficiently small $\delta$, the geodesic segments joining
$a$ to the points in the average lie in a neighborhood of
$U(x)$ where $\sec_Y=-1$. This follows from the choice of $K$,
the Lipschitz bound and the first moment estimate. Applying the
Rauch comparison theorem to the differential of the logarithm
map with respect to its endpoint, we obtain
\[
 |E_y z|^2\le |F(y)\mathcal P z|^2-
 \left(1-\frac{k^2d_y^2}{\sinh^2(k d_y)}\right)
        |\prp_{v_y}F(y)\mathcal P z|^2 ,
\]
where $\mathcal P=\mathcal P_{x\to y}$ and the last term is
understood to be zero when $d_y=0$. In a singular frame for
$F(y)$, we bound $Q:E_y$ from above by the sum of the lengths
of the columns of $E_y$ in the corresponding parallel frame.
By the elementary inequality $1-\sqrt{1-s}\ge s/2$, we have
\[
 e_0(x,y)\ge \tfrac12
 \left(1-\frac{k^2d_y^2}{\sinh^2(k d_y)}\right)
        \tr(\prp_{v_y}(F(y)F(y)^*)^{1/2}).
\]
Note that $d_y^2\tr(\prp_{v_y}H)$ can be written as
$|v_y|^2\tr H-\ip{H v_y}{v_y}$, which is continuous even at
the origin. The expression in parentheses in the preceding
estimate is $k^2 d_y^2/3+O(d_y^4)$.
By the smoothness of the logarithm map in normal coordinates,
after parallel translation to $U(x)$, we have
$v_y=-rF(x)\omega+o_x(\delta)$ uniformly over all points
used in the average.
The positive factor of the left polar decomposition at $y$
converges in the averaged $L^1$ sense to its value at $x$.
Indeed, by decomposing the ball into dyadic annuli, we can
apply the Lebesgue differentiation theorem to the radial
average used here. Since the second moment of $r\omega$ is
$\delta^2 I/(3n)$, we obtain
\[
  \liminf_{\delta\to0^+}\delta^{-2}\bar e_0(x)
   \ge \frac{S\tr B^2-\tr B^3}{18n}.
\]
Here $S$ and $B$ are evaluated at $x$.
The lower bound is independent of the choice of the orthogonal
extension of the polar factor. On the rest of the ball, the
averaged defect is nonnegative by the contraction
property of the logarithm map. Applying Fatou's lemma to
\eqref{c:total}, we obtain \eqref{c:sharp}. This completes
the proof of Proposition~\ref{prop:area}.\hfill$\square$
\section{The contribution of the boundary values to the energy}\label{gl:cost}

Suppose that $\Vol M=\Vol N$. We use the exhaustion
$D_j\uparrow N^\circ$ by open convex polytopes with
$\overline D_j\subset D_{j+1}$ and $o\in D_1$. For each $j$,
let $Y_j$ be the target and $q_{ij}$ the centers of the balls
$C_{ij}$ of radius $r_j=R_j+b_j$ in Proposition~\ref{gt:prop}.
Thus the second subscript $j$ records the choice of target.
In the spatial coordinates in which we have fixed $N$
(Section~\ref{gt:sec}), all the metrics are uniformly equivalent
to the Euclidean metric. We only require agreement with the
hyperbolic metric near $\overline D_j$ in $Y_j$.

Subtract the radius from the distance to each center and put
\[
 h_{ij}(y)=d_{Y_j}(y,q_{ij})-r_j
\]
By Section~\ref{gt:sec} these functions are uniformly Lipschitz
in spatial coordinates and uniformly bounded on bounded sets.
Pass to a locally uniformly convergent subsequence and denote
the limits by $h_i$. The ball misses $D_j$ and contains $F_i$.
Passing to the limit and using continuity gives
\begin{equation}\label{gl:sign}
             h_i\ge0\text{ on }N,\qquad h_i=0\text{ on }F_i .
\end{equation}

Let $I_j$ and $u_j$ be the infima and the constrained minimizers
in \eqref{gl:cap}, respectively. In the present notation,
$C_{ij}=C_i^j$ and $q_{ij}=o_i^j$. By Lemma~\ref{uniformrange}
and the uniform metric comparison, we can choose a constant
$C_0$ independent of the index so that $N$ and the images of
the constrained minimizers are contained in $B_{Y_j}(o,C_0)$
at a uniformly positive distance from its boundary.

For fixed $j$ we can impose the Dirichlet data on a constrained
minimizer by joining its trace on each codimension one face
to the center of the corresponding ball. This contributes at
most the area of the face times the radius of the ball to the
limiting energy.
The radii may tend to infinity. We therefore let the collars
shrink with $j$ fixed and subtract the same sum of areas times
radii from both sides of the measure inequality before letting
$j\to\infty$.

\subsection{The boundary integral for a fixed target}
Fix $j$. We suppress the target index except in $u_j,h_{ij}$
and $I_j$. Take smooth domains $\Omega_l$ tending to $M$ as in
Section~\ref{gs:source}. Choose the collar supporting $A$ and
the first term of $\Phi$ so thin that its width tends to zero and
\begin{equation}\label{gl:thin}
 \int_{\Omega_l}\sup_y S(A_l(x,y))\,\dd V
  +\int_{\Omega_l}\sup_{y\in K_j}\zeta_l\mu_l\Psi(q_l,y)\,\dd V
                  \le1/l .
\end{equation}

Here $K_j$ is a fixed closed ball in the target, large enough
for the projection argument in the Dirichlet problem. We choose
it to contain the boundary data, the compact support of the
correction in Section~\ref{gt:sec} and $\overline B_{Y_j}(o,C_0)$
in its interior. This choice is independent of $l$. For each
fixed smooth domain, the suprema in the integrands stay bounded
as we shrink the collar.

To keep the limiting image in a fixed ball, take
\[
 \Xi_l(x,y)=l \eta_l(x)
    \psi\big(d_{Y_j}(y,o)^2-C_0^2\big),
\]
where $\psi$ is smooth, convex, nondecreasing and positive
precisely on the positive real axis, vanishing elsewhere.
Choose $0\le\eta_l\le1$ zero near the boundary and one outside
a collar of width tending to zero. This term vanishes along
$u_j$ and over a neighborhood of $\overline D_j$.

Choose $k_l$ and then $L_l$ as in Proposition~\ref{ga:volume}.
We require in addition that $\sup_{\Omega_l\times K_j}\Phi_l/L_l\to0$,
$k_l/L_l\to0$ and $L_l\to\infty$. Let $U_l$ denote the
Dirichlet minimizer.

Let $m_l$ be the integrand in \eqref{ga:density} at the minimizer,
divided by $L_l$. This density is nonnegative. We can choose
the parameters so that
\begin{equation}\label{gl:upper}
 \limsup_l\int_{\Omega_l}m_l\dV\le
 I_j+1/j+r_j\sum_i\Vol_{n-1}M_i .
\end{equation}
To see this, start with $u_j|_{\Omega_l}$. In a thinner collar
where $\Xi_l=0$, extend $q_l$ constantly along the inward normals
and interpolate along target geodesics from the comparison map
to this extension. Use the parameter $(1-t/e)_+$, where $t$
is the inward normal distance. Let $e$ tend to zero with $l$
fixed. Differentiation of the parameter contributes at most
$d(u_j,q_l)/e$ to the trace norm. The other derivatives are
bounded for fixed $l$ and their integrals over the collar tend
to zero. Thus the increase in the integral of the trace norm
is at most $\int_{\partial\Omega_l} d(u_j,q_l)\dd A$ in the
limit. The two corrections in \eqref{gl:thin} cost at most $1/l$.

Choose $e$ so that the increase exceeds this boundary integral
by at most $1/l$. Only now do we choose $L_l$, since the
Lipschitz bound of the comparison map depends on the collar
width. For the fixed comparison map, the integral of the
normalized density tends to the integral of
$S(\dd u-A_l)+\Phi_l$ as $L_l$ tends to infinity with $k_l$
fixed. By Section~\ref{gs:source} and the Lipschitz bound on
$u_j$ for fixed $j$, the boundary integral converges to
$\sum_i\int_{M_i}d(u_j,q_{ij})\dd A$. Indeed, under radial
identification the prescribed map is eventually constant on
each compact subset of the relative interior of a codimension
one face. The boundary constraints bound each distance in the
sum by the radius of the corresponding ball. This proves \eqref{gl:upper}.

On the other hand, we have $E_T(B)\ge T|B|$ since $S(B)\ge|B|$.
The nonnegative term $(L_l^2-T^2)/(2L_l)$ is bounded from
below by $\Phi_l/2$. Hence
\begin{equation}\label{gl:dom}
 m_l\ge(1-o(1))|\dd U_l-A_l|+\Phi_l/2 .
\end{equation}
We extend the measures $m_l\dd V$ by zero to $M$ and pass to
a weak limit $\mu_j$ on the closed polytope. By interior
$BV$ compactness and the uniform bound on the images at this
fixed target, a subsequence of $U_l$ converges in $L^1$ to a
map $w_j$. Here we extend the maps by $o$ on the complements
of the smooth domains, whose volumes tend to zero. By the choice
of $\Xi_l$ and the integral bound, $d_{Y_j}(o,w_j)\le C_0$
almost everywhere. In particular, the maps $w_j$ are uniformly
bounded in spatial coordinates, independently of $j$.

We estimate the mass of $\mu_j$ separately in the interior and
on the codimension one faces. In the interior we have
\begin{equation}\label{gl:log}
       |D(\log_y^{Y_j}w_j)|_*\le\mu_j
                   \quad\text{for each fixed } y\in Y_j.
\end{equation}
The variation on the left is computed in the Euclidean tangent
space using the trace norm. In coordinates with volume density
$J_g$ it is the variation of the matrix measure
$J_g D(\log_y^{Y_j}w_j)g^{-1/2}$ with respect to $S$. Here
$D$ is the coordinate distributional derivative. Equivalently,
we test against compactly supported smooth matrix fields of
operator norm at most one in the given metrics.

On each compact subset of the interior, $A_l=0$ for all
sufficiently large indices. Let $P$ be a smooth contraction
on this subset and let $g_l=\log_y^{Y_j}U_l$. By the contraction
property of the logarithm map and the lower bound in
\eqref{g:minor} with constant threshold $L_l$, we have, since
$\Phi_l\ge0$,
\[
 m_l\ge P:\dd g_l
       -L_l^{-1}\langle\Lambda^2 P,\Lambda^2\dd g_l\rangle .
\]
Indeed, replacing the correction to the threshold by zero
can only increase the squared positive part which is subtracted
in the integrand. The last term tends to zero in the sense of
distributions, since
$\dd g_l^a\wedge\dd g_l^b=\dd(g_l^a\dd g_l^b)$ and the primitives
are uniformly bounded in $L^1$ for this fixed target. Testing
and taking the supremum over the contractions proves
\eqref{gl:log}.

We also need a scalar estimate for $w_j$. On each interior
normal collar of $M_i$, the variation of $h_{ij}(w_j)$ is at
most $\mu_j$. This follows from \eqref{gl:dom}, \eqref{gl:thin}
and lower semicontinuity. The same estimate holds for distance
to any fixed target point.

Let $\mathrm{Tr}_i$ denote the interior $BV$ trace on a codimension one face.
We claim that
\begin{equation}\label{gl:boundary}
 \mu_j(\partial M)\ \ge\
        \sum_i\int_{M_i} d_{Y_j}(\mathrm{Tr}_i w_j,q_{ij})\dd A .
\end{equation}
Take compact subsets of the relative interiors of the codimension
one faces and choose disjoint inward normal collars. For large $l$ the smoothed boundary over each subset is a
graph whose height tends uniformly to zero. Its prescribed value
is $q_{ij}$. Integrate the speed of $U_l$ along the inward normals
from this graph to the parallel slice at distance $t$. The
integral over the subset is bounded by $1+O(t)+o_l(1)$ times the mass of the closed collar
plus $o_l(1)$ by \eqref{gl:dom} and \eqref{gl:thin}. By Fubini
we can pass to a subsequence along which the maps converge in
mean on almost every fixed slice. For the mass of the closed
collar we use upper semicontinuity under weak convergence.
Let the slice approach the face and then exhaust the relative
interiors of all the codimension one faces.

Here we use the following elementary consequence of slicing.
In normal coordinates $(a,s)$ the volume density relative to
$\dd A(a)\dd s$ is $1+O(s)$. Integrating the one-dimensional
variation estimate along normals bounds the integral of the
absolute difference of two slices by $1+O(t)$ times the variation
in the intervening closed strip, for almost every pair of distances
at most $t$. Thus off a null set of distances the slices are
Cauchy in $L^1$ at zero, with limit the interior trace. This
applies componentwise in local coordinates and, on a compact
range, also after composition with a Lipschitz function.

Let $\lambda_j=\mu_j|_{M^\circ}$ and regard it as a measure
on $M$ assigning zero mass to the boundary. Subtracting
$r_j\sum_i\Vol_{n-1}M_i$ from both sides of the resulting
inequality, we obtain
\begin{equation}\label{gl:budget}
 \lambda_j(M)+\sum_i\int_{M_i}h_{ij}(\mathrm{Tr}_i w_j)\dd A
                                \le I_j+1/j .
\end{equation}
Note that the boundary integrands may be negative at this
stage, since the traces of $w_j$ need not lie outside the
corresponding balls.

\subsection{Passage to the limit along the exhaustion}
The functions in the boundary integrals in \eqref{gl:budget}
are uniformly bounded on the common bounded set containing the
images. Hence the measures $\lambda_j$ have uniformly bounded
mass. We also obtain a uniform $BV$ bound for $w_j$ in spatial
coordinates by applying \eqref{gl:dom} on compact subsets of
the interior and using the uniform equivalence of the metrics.
After passing to a subsequence, we may assume that
$\lambda_j\rightharpoonup^*\lambda$ on $M$, $I_j\to I$ and
$w_j\to w$ in $L^1$ and almost everywhere.

The equality of volumes enters through the signed Jacobian.
For fixed $j$ set $J_l={\bf1}_{U_l^{-1}(D_j)}\det\dd U_l$
on $\Omega_l$ and extend by zero. By \eqref{ga:degree},
bounded convergence and Proposition~\ref{ga:volume},
\[
    |J_l|\le1,\qquad
    \int_M|1-J_l|\dV=\Vol M-\Vol D_j.
\]
For any bounded smooth test function supported in $D_j$ the
error in replacing $J_l$ by one in \eqref{ga:degree} for the
extended maps is therefore at most
$\|f\|_\infty(\Vol M-\Vol D_j)$. Fix a smooth test function
compactly supported in $N^\circ$. For large $j$ its support
lies in $D_j$. Letting $l\to\infty$ and then $j\to\infty$ gives
the volume measure on $N^\circ$. This accounts for all the mass
since the volumes agree. Hence
\begin{equation}\label{gl:push}
 w_*\dd V_M=\dd V_N,\qquad w(x)\in N^\circ\ \text{a.e.}
\end{equation}
In particular,
\begin{equation}\label{gl:det}
                |\det D_{\ap}w|\ge1\quad\text{a.e.}
\end{equation}
Indeed, use normal coordinates at $x,w(x)$. At almost every point
of approximate differentiability, the ball of radius $t$,
apart from a set of volume $o(t^n)$, maps into
$t(D_{\ap}w(x)\overline B_1+\alpha\overline B_1)$ for any
fixed $\alpha>0$. By \eqref{gl:push} this enlarged ellipsoid
has at least the volume of the part of the ball in question.
Divide by $t^n$, let $t$ tend to zero, and then let $\alpha$
tend to zero.

For a fixed point $y\in N^\circ$, the logarithm map in
\eqref{gl:log} agrees with the hyperbolic logarithm map from
$y$ to any point in $D_j$ for sufficiently large $j$, by
uniqueness of geodesics. Since the maps are uniformly bounded
and converge almost everywhere to interior points of the
target, passing to the limit gives
\begin{equation}\label{gl:loglimit}
        |D(\log_y^{\HH} w)|_*\le\lambda\quad\text{on } M^\circ.
\end{equation}
For the boundary term we need to show that
\begin{equation}\label{gl:lsc}
 \lambda(M^\circ)+\sum_i\int_{M_i}h_i(\mathrm{Tr}_i w)\dd A
                                                    \le I .
\end{equation}
The traces need not converge under interior convergence alone.
Take compact subsets of the relative interiors of the codimension
one faces and choose disjoint normal collars as above. The integral of the absolute difference of
the trace of $h_{ij}(w_j)$ and its value on a parallel slice
is at most $(1+O(t))\lambda_j$ evaluated on the collar by the
scalar variation bound and $BV$ slicing. In \eqref{gl:budget}
replace the traces on the chosen subsets by the slices and
remove the collars from the interior integral. After cancellation
of the collar masses the error is $O(t)$ by the uniform mass
bound. The omitted part of the boundary integral is
bounded in absolute value by a uniform constant times the
area omitted.

Fix any relatively compact open subset of the interior of the
source and take the collars sufficiently thin so that they
are disjoint from this open set. On the open set we use lower
semicontinuity of the mass under weak convergence. On almost
every slice we pass to a subsequence as before and use the
locally uniform convergence of $h_{ij}$. Letting $t\to0^+$
and then exhausting the relative interiors of the codimension one
faces and the interior of the polytope proves \eqref{gl:lsc}. Since $N$ is closed, the traces
of $w$ belong to this polytope almost everywhere. In particular,
by \eqref{gl:sign} all the boundary integrands in the limiting
inequality are nonnegative.
\section{Approximation by barycenters and identification of the limit}\label{gr:section}

\subsection{Approximation by admissible maps}
To compare the iterated limit of the Dirichlet minimizers with
a subsequential limit of the constrained minimizers, we first
approximate the former by maps satisfying the constraints on the
codimension one faces.
The approximating maps may have arbitrarily large Lipschitz
constants. We need admissible Lipschitz maps $W_j$ with
\begin{equation}\label{gr:recovery}
 W_j\to w,\qquad \dd W_j\to D_{\ap}w\quad\text{a.e.},\qquad
                \limsup_j\int_M S(\dd W_j)\dV\le I .
\end{equation}

In Klein coordinates on $M$, choose an interior point $x_0$
and put $H_t(x)=(1-t)x+t x_0$. Let $\psi_{ct}$ be the rescaling
of a fixed smooth nonnegative Euclidean kernel of integral one
to a ball of radius $ct$. Choose $c>0$ small enough that the
ball about $H_t(x)$ lies in the interior of $M$. Define $W^t(x)$
as the hyperbolic barycenter of $w(z)$ with these weights.

The smooth map so obtained takes values in $N^\circ$. Indeed,
by convexity and \eqref{gl:push}, the barycenter belongs to
the closed polytope. At a point of a supporting hyperplane the
logarithms of the points being averaged would have strictly
positive inward component almost everywhere. Their average
could not vanish. Thus for each fixed $t$ the image lies in
a compact subset of the target interior.

We next estimate the $1$-Schatten energy of the approximating maps.
Let $y=W^t(x)$ and denote by $B_x$ the average of the Hessians
of half the squared distance functions, evaluated at $y$.
By Hessian comparison, $B_x\ge I$. Differentiating the equation
for the barycenter in the source coordinates, we obtain
\[
 B_x\dd W^t_x=(1-t)
    \int\psi_{ct}(z-H_t(x))\,D_z(\log_y^{\HH} w)(\dd z).
\]
Here the distributional derivatives on the right hand side are
taken with respect to the coordinate variables, without the
volume density. Indeed, the covariant derivative of the average
logarithm with respect to $y$ is $-B_x$. To compute the derivative
with respect to $x$ with $y$ fixed, we differentiate the kernel
and integrate by parts.

Since $B_x^{-1}$ has operator norm at most one, we can apply
\eqref{gl:loglimit} with this choice of $y$ for each fixed $x$.
On the support of the kernel, the identification of tangent
spaces at $x$ and $z$ by coordinate translation has operator
norm at most $1+Ct$. Writing $\dd V_M=J_g(z)\dd z$ and using
the ideal property of the trace norm, we obtain
\[
 S(\dd W^t_x)\le(1+Ct)\int
     \psi_{ct}(z-H_t(x))\frac{\lambda(\dd z)}{J_g(z)} .
\]
Integration gives $\int_M S(\dd W^t)\dV\le(1+C't)\lambda(M^\circ)$.
Here we used $J_g(x)/J_g(z)=1+O(t)$ on the support of the kernel
and the fact that the inverse homothety has Jacobian $(1-t)^{-n}$.

At Lebesgue points the barycenters converge to $w$. For
convergence of the differentials we use the differentiation
theorem for $BV$ maps. On the ball of radius $C t$ about $x$
the mean error in the affine approximation is $o(t)$ at almost
every interior point. Integrate by parts in the formula for
the derivative of the barycenter to put the derivative on the
kernel. Replacing $w$ by its affine approximation in spatial
coordinates then costs $o(1)$, since the derivative of the
kernel is bounded by $O(t^{-n-1})$ and the derivatives of the
logarithm are uniformly bounded on compact sets. For the affine
map the endpoint differential of the logarithm tends to the
identity as the endpoints come together. Also $B_x\to I$.
This proves convergence of the differentials. Here it matters
that the radius $ct$ and the displacement under $H_t$ are
both controlled on the scale of the ball where we use the
affine approximation.

The traces of $W^t$ converge in $L^1$ on each codimension one face to
$\mathrm{Tr}_i w$. Indeed, over a compact subset of the relative
interior of the face the averaging balls meet parallel slices at positive
distances comparable to $t$ in Klein coordinates. Tangentially,
the changes of variables are homotheties followed by translations
tending to the identity. The slices converge in $L^1$ to the
trace outside a null set of distances by $BV$ slicing. Average
over the displacements and apply the distance estimate for
barycenters. The uniform bound on the images allows us to
exhaust the relative interior of the face.

We choose $t=t_j$ decreasing to zero sufficiently slowly so that the
image of $W^{t_j}$ is contained in $D_j$ for all sufficiently
large $j$. Indeed, for each fixed $t>0$, this image is compactly
contained in $N^\circ$. We may therefore take successively
smaller fixed values of $t$ on consecutive blocks of indices.

We now impose the boundary constraints. Project the values on
each codimension one face onto $C_{ij}$. The projections from two adjacent
faces need not agree on their common codimension two face.
In a thin strip along the codimension two faces
interpolate by geodesics from the projected map to a fixed
Lipschitz homeomorphism inducing the marking. Use the
homeomorphism itself on a smaller strip. Convexity of the balls
preserves the constraints. The new boundary map is Lipschitz
since projection is distance nonincreasing, the geodesics
depend smoothly on their endpoints on compact sets and the
maps agree near common faces.

For fixed $j$, extend the boundary map to the whole polytope.
In logarithmic coordinates apply the scalar Lipschitz extension
formula to each component, then exponentiate on the resulting
bounded set. Interpolate along geodesics from the approximating
map to the extension with parameter
$(1-d(\cdot,\partial M)/e)_+$ and let $e\to0^+$.
Only the derivative of the parameter can give a nonvanishing
contribution to the $1$-Schatten energy in the limit. This
part of the differential has rank at most one and its norm is
at most the distance between the endpoints divided by $e$.
Away from the codimension two faces the Jacobian of the normal coordinates
tends uniformly to one, and for fixed maps the endpoint
distances converge uniformly to their boundary values. The
contribution of this part is therefore bounded in the limit
by the integral of the boundary distances. By convexity of
distance the derivatives of the two fixed maps contribute
$o(1)$ over the collar. The overlaps within distance $O(e)$
of the codimension two faces have volume $O(e^2)$.

Off the strips the boundary distance is exactly the distance
to the constraint ball. Taking the strip and then the collar
sufficiently thin at each step, with both widths tending to
zero, bounds the increase in $1$-Schatten energy by
\[
        \sum_i\int_{M_i}(h_{ij}(W^{t_j}))_+\,\dd A+o(1).
\]
The upper limit is at most the boundary term in \eqref{gl:lsc}
by \eqref{gl:sign} and convergence of the traces.
The maps are eventually unchanged on each compact subset of
the interior. This proves \eqref{gr:recovery}.

\subsection{Comparison at the midpoint}
Pass to a subsequence along which the constrained minimizers
in \eqref{gl:cap} converge in spatial $L^1$ and almost everywhere
to $v\in BV$. To identify the limit, let $m_j$ be the pointwise
midpoint of $W_j,u_j$ in $Y_j$. Convexity of the balls makes
this map admissible for $I_j$. Each endpoint derivative of
the midpoint has operator norm at most $1/2$. The energy bounds
and the definition of the infimum give
\[
 \Delta_j=\tfrac12(S(\dd W_j)+S(\dd u_j))-S(\dd m_j)\ge0,
                  \qquad \int_M\Delta_j\dV\to0 .
\]

Fix a point where
\eqref{gr:recovery} and \eqref{gl:det} hold, with $w(x)\in N^\circ$,
$v(x)\ne w(x)$ and pointwise convergence of the constrained
minimizers. The geodesic from $W_j(x)$ to $u_j(x)$ has length
$s\ge a>0$, and its initial segment of length $a$ lies in a
fixed hyperbolic ball compactly contained in $N^\circ$ for all
large $j$. Here we use uniform metric comparison in spatial
coordinates. Only this initial segment has to be hyperbolic.

Consider the Jacobi field obtained by varying the initial
endpoint in a perpendicular direction $z$ and fixing the
other endpoint. By convexity, $|J(t)|\le(1-t/s)|z|$.
Solving the Jacobi equation on the hyperbolic segment $[0,a]$,
we obtain
\[
 |J(a/2)|\le \frac{|z|+|J(a)|}{2\cosh(a/2)}
          \le\frac{1-a/(2s)}{\cosh(a/2)}|z|.
\]
Convexity from there to the fixed endpoint gives
$|J(s/2)|\le |z|/(2\cosh(a/2))$. The tangential factor is
$1/2$. Apply these two bounds to the left singular vectors
$e_i$ of $\dd W_j$ with singular values $\lambda_i$. We get
\[
  \Delta_j(x)\ge c_a\sum_i\lambda_i|\operatorname{pr}_\perp e_i|^2
                 \ge c_a(n-1)\min_i\lambda_i .
\]
The projection is onto the orthogonal complement of the
initial tangent to the geodesic. The first inequality follows
by applying the triangle inequality for the trace norm to the
singular value decomposition and using $\sqrt{1-t}\le1-t/2$.
The second follows by summing the squared lengths of the
projections of an orthonormal basis. By \eqref{gl:det} and
convergence of the differentials, the right hand side has
strictly positive lower limit. Since the integrals of the
nonnegative differences tend to zero, Fatou's lemma gives
$v=w$ almost everywhere.

Consequently, the uniform affine approximation \eqref{ca:aff}
holds with $v=w$. Together with \eqref{gl:cap},
Lemma~\ref{uniformrange}, \eqref{gl:push} and \eqref{gl:det},
this verifies all the assumptions of the following proposition.
\section{The curvature inequality for the limiting map}\label{sw:section}

We now derive the curvature inequality for the limit of the
constrained minimizers. Here the variation may concentrate on sets
of arbitrarily small volume. To keep track of the target points
at which this occurs, we regard the nonnegative tensor of stretches
as a measure on the product of the source and the target. The
uniform affine approximation of the maps then gives an estimate
on the support of the limiting measure.

\begin{proposition}\label{sw:prop}
Let $u_j$ be the constrained minimizers with polar contractions $P_j$
and pointwise upper bounds $\ell_j\to\infty$ on the trace norms of
their differentials. Suppose that the corresponding multipliers satisfy
$\ell_j\Pi_j(1)\to0$. Assume that the $1$-Schatten energies and the images in
spatial coordinates are uniformly bounded, that $u_j\to w$ almost
everywhere and in $L^1$ in these coordinates, and that $w\in BV$.
Suppose in addition that for almost every $x\in M^\circ$, we have
$w(x)\in N^\circ$, the approximate differential $D_{\ap}w(x)$ is
invertible, and in local coordinates
\begin{equation}\label{sw:affine}
 \lim_{r\to0^+}\limsup_{j\to\infty}
 \frac1r\sup_{z\in B_r(x)}
      |u_j(z)-w(x)-D_{\ap}w(x)(z-x)|=0.
\end{equation}
Denote by $\lambda_1,\ldots,\lambda_n$ the singular values of
$D_{\ap}w(x)$ with respect to the hyperbolic metrics. Then
\[
               \sum_{i<j}\lambda_i\lambda_j\le\binom n2
                      \qquad\text{almost everywhere}.
\]
In smooth orthonormal frames over the hyperbolic region, every weak star
limit of $P_j$ is the isometry in the polar decomposition of $D_{\ap}w$.
In particular, if $D_{\ap}w$ is an isometry almost everywhere, then the
limit is $D_{\ap}w$.
\end{proposition}

\subsection{The limit of the first variation equations}
Let $\mathcal O$ be the union of the interior balls in the source
whose images eventually lie in a compact subset of $N^\circ$
depending on the ball. By \eqref{sw:affine}, the complement has
measure zero. On each compact subset of $\mathcal O$ the target
metrics along the maps are eventually hyperbolic, so we may use
fixed smooth orthonormal frames. Passing to a subsequence gives a
weak star limit $P$ of $P_j$ in $L^\infty$ with $\|P\|_{\op}\le1$
and a weak limit
\[
 \mathcal T_j=
   (\dd u_j P_j^*)\,\dd V_M(x)\,\delta_{u_j(x)}(\dd y)
                          \ \rightharpoonup^*\ \mathcal T
\]
of tensor-valued measures locally over $\mathcal O$. We raise the
last index with the target metric. By polar decomposition,
$\dd u_j P_j^*$ is symmetric and positive semidefinite with trace
$S(\dd u_j)$. Hence $\mathcal T$ is also symmetric and positive
semidefinite. Write $\pi$ for projection onto the source and $g$
for the hyperbolic metric on the target. Thus $\mu=\pi_\#\tr_g\mathcal T$
is the local weak limit of $S(\dd u_j)\dd V_M$. A countable
exhaustion gives a common subsequence. On each compact set the
changes of frame along the maps converge almost everywhere and
are uniformly bounded.

In the interior first variation equation we test with the metric
dual of a smooth covector field $\xi$ on the target multiplied
by a smooth cutoff on the source. Passing to the limit gives
\begin{equation}\label{sw:eq}
           \Div_M(\xi(w)P)=\pi_\#((\nabla^Y\xi):\mathcal T).
\end{equation}
Here the superscript $Y$ refers to the hyperbolic metric on the
interior of $N$. For each fixed test the multiplier term is bounded
by $C(1+\ell_j)\Pi_j(1)$ and tends to zero. When the derivative
falls on the cutoff, we use bounded convergence of the covector
fields along the maps and weak star convergence of the polar
contractions. The same subsequence thus works for all such tests.

In any normal coordinates on the target, the variation of $w$
with respect to the trace norm is bounded by $\mu$. We use the
Euclidean metric on the target and the Riemannian metric and volume
on the source. Indeed, the hyperbolic logarithm map is distance
nonincreasing, so we can test the coordinate derivatives against
smooth contractions and pass to the limit.

At a point satisfying \eqref{sw:affine}, we choose normal coordinates
centered at $x$ and $w(x)$, respectively. Let $z,y$ denote the source
and target coordinates and let $F_0=D_{\ap}w(x)$. We claim that
\begin{equation}\label{sw:joint}
                  |y-F_0 z|\le o(r)\qquad (|z|<r)
\end{equation}
holds for $y=w(z)$ almost everywhere in the source and also
almost everywhere with respect to $\tr_g\mathcal T$. For the second
assertion, fix the radius and increase the affine error bound by
an arbitrarily small amount. The graphs eventually avoid the open
set where the error exceeds this new bound. By weak convergence
the limiting measure vanishes there. Let the increase tend to
zero. It suffices to use dyadic radii, since the balls are nested.
The image diameters are $O(r)$, so smooth changes of coordinates
preserve the estimate.

Differentiate $P$, the components of $\pi_\#\mathcal T$ and
$\mu$ with respect to source volume at almost every such $x$,
in the sense of the Lebesgue differentiation theorem. We may
use fixed charts. Indeed, replacing the target change of frame by
its value at $w(x)$ costs $o(1)$ times the mass of the trace
measure by \eqref{sw:joint}. The part of $\mathcal T$ with
absolutely continuous source marginal is concentrated on the graph
of $w$. To see this, apply the same argument to a countable dense
family of continuous functions on each compact target set.

Take $\xi=y^i\dd y^j$ in \eqref{sw:eq}, rescale the source by
$r$ and multiply the measures by $r^{-n}$. Since $w^i(rz)/r$
converges essentially uniformly on compact sets to $(F_0z)^i$,
the limit on the left has density $(F_0P(x)^*)_{ij}$. On the
right the covariant derivative of the test field tends to
$\dd y^i\otimes\dd y^j$ at the center. Taking traces gives
\[
      \frac{\dd\mu_{\rm ac}}{\dd V_M}(x)=P(x):F_0\le S(F_0).
\]
The variation bound in the same coordinates gives the reverse
inequality by weak lower semicontinuity on the rescaled balls
and \eqref{sw:joint}. Hence in orthonormal frames
\begin{equation}\label{sw:first}
 D_{\ap}w=PB,\qquad B=((D_{\ap}w)^*D_{\ap}w)^{1/2},\qquad
 (\pi_\#\mathcal T)_{\rm ac}=PBP^*\,\dd V_M .
\end{equation}
Indeed, at full rank equality in the dual formula for the trace
norm determines the polar isometry uniquely. This identifies every
weak star limit of the polar contractions. The density identities
in \eqref{sw:first} hold almost everywhere.

\subsection{Rescaling the first variation equations}
Fix a point where these identifications hold, which is also a
Lebesgue point of $B$ in smooth orthonormal frames on the source
and where the singular part of $\mu$ has zero density with respect
to volume. Choose normal coordinates so that at the origin
\[
                  P=I,\qquad B=F_0=X=\operatorname{diag}(\lambda_i)>0.
\]
Let $G$ be the positive square root of the source metric matrix.
Set $\gamma=\det G$ and $A=\gamma G^{-1}$. Write the matrix of $P$
as $T$ in the orthonormal frame given by the columns of $G^{-1}$
on the source and the coordinate frame on the target. Thus
$T^*g(w)T=I$ almost everywhere. Denote the Christoffel symbols of
the target by $\Gamma^a_{ij}$. Put $\psi(y)=|y|^2/2$ and
\[
 Z^a=-\pi_\#\Big(\sum_{i,j}\Gamma^a_{ij}\mathcal T^{ij}\Big),
 \qquad \Sigma=\pi_\#\big((\Hess_g\psi):\mathcal T\big)\ge\mu .
\]
The inequality follows from the Hessian comparison theorem for the
squared distance function.

For $r>0$ tending to zero, write $U(z)=w(rz)/r$, $l(z)=Xz$ and
$G_r(z)=G(rz)$, with the same convention for $A_r,\gamma_r$.
For a measure $\nu$ on the source, set $\nu_r(E)=r^{-n}\nu(rE)$.
We suppress $r$ in $T(rz)$ and in $\Sigma_r,Z_r,\mu_r$. Along
a sequence of radii we also allow orthogonal changes of the
normal target coordinates tending to the identity, keeping $X$
and $l$ fixed. Applying \eqref{sw:eq} to $\dd y^a$ and $\dd\psi$
and taking Euclidean divergence by rows gives
\begin{equation}\label{sw:rescale}
        \Div(TA_r)=r Z,\qquad \Div(U^*T A_r)=\Sigma .
\end{equation}
The factor $A_r$ appears since the matrix of the original linear map in
the coordinate bases is $TG_r^{-1}$. On each fixed ball $B_s=B_s(0)$, we
have $U\to l$ in $L^\infty$, $T\to I$ in $L^p$ for every finite
exponent, and $\Sigma\to(\tr X)\dd z$ in total variation. The last
convergence follows from differentiation of $\mu$ and the estimate
$\Hess_g\psi-g=O(|y|^2)$ on the set given by \eqref{sw:joint}.

In the second equation of \eqref{sw:rescale} take a cutoff equal
to one on a ball of radius $h$ and vanishing outside the ball of
twice the radius. Integrating the gradient of the cutoff gives
\begin{equation}\label{sw:ball}
             \Sigma(B_h(z))\le C_s h^{n-1}
             \qquad(z\in B_s,\ 0<h\le1).
\end{equation}

Put $C(v)=(|v|^2I-vv^*)/3$. In hyperbolic polar coordinates
\[
 g(y)=I+C(y)+O(|y|^4),\quad
 A_r=I+r^2 A_2+O_s(r^4),\quad
 A_2(z)=\frac{(n-2)|z|^2I+zz^*}{6}.
\]
Indeed, the angular part of the Euclidean metric acquires the
factor $(\sinh |y|/|y|)^2$. On the source we take the positive
square root and multiply its inverse by its determinant. The
remainders have the same order on fixed balls after differentiation
in the rescaled variables. Since
$-\Gamma^i_{jj}(y)=2(y_i-\delta_{ij}y_j)/3+O(|y|^3)$ for fixed $i,j$,
\eqref{sw:first} and \eqref{sw:joint} give
\begin{equation}\label{sw:Z}
 \frac{Z}{r}\longrightarrow\mathcal Z\,\dd z,\qquad
              \mathcal Z_i=\tfrac23(\tr X-\lambda_i)l_i
\end{equation}
in total variation on compact sets. Indeed, the components of the
projected tensor converge in total variation to the entries of $X$
times Lebesgue measure. After division by $r$, evaluating the
linear parts of the Christoffel symbols at $l$ gives a uniform
error of $o(1)$ on the support of the measure on the product.
Writing $\sigma_2(X)=\sum_{i<j}\lambda_i\lambda_j$, we compute
\begin{align}
 l\cdot\mathcal Z &=2C(l):X,\qquad
 \Div\mathcal Z=\tfrac43\sigma_2(X),\notag\\
 \Div^2 C(l)&=-\tfrac23\sigma_2(X),\qquad
 \Div^2 A_2=\binom n2 .
 \label{sw:curv}
\end{align}
For instance, the double divergences of $|l|^2 I$ and $ll^*$ are
$2\tr X^2$ and $(\tr X)^2+\tr X^2$, respectively.

\subsection{Two nonnegative defects}
In source coordinates let $F=DU\,G_r^{-1}$ be the matrix-valued
measure. To define $S(F)$, take the trace norm of its density
with respect to a dominating positive measure and multiply by
that measure. Set
\[
       e=\Sigma-\tr(DU\, A_r),\qquad
       D_0=I-\sym T,\qquad E=T^*(g(rU)-I)T .
\]
Note that $e\ge0$, since the variation bound gives
$\Sigma\ge\mu\ge\gamma_r S(F)$. Moreover, $g\ge I$ and
\begin{equation}\label{sw:defect}
 2D_0=(T-I)^*(T-I)+E,\qquad
             E/r^2\longrightarrow C(l)
           \quad\text{in every finite local }L^p .
\end{equation}

Let $r,t$ be two sequences of positive numbers decreasing to zero
with $r/t\to\rho<\infty$. Suppose that for some $C_*$ independent
of the radius,
\begin{equation}\label{sw:growth}
 \limsup\frac{\int_{B_s}(\tr D_0+r^2|z|^2)\dd z+e(B_s)}
                   {|B_s|t^2}\le C_*s^2\qquad (s\ge1).
\end{equation}
We choose the radii at the end of the proof. By \eqref{sw:defect},
along a subsequence $(T-I)/t\rightharpoonup H$ weakly in $L^2$
on compact subsets. The symmetric part tends to zero in mean
since $\|D_0\|_{L^1(B_s)}=O_s(t^2)$. Thus the limit is skew-symmetric.

For the skew-symmetric part of the derivative we use the fact
that for any square matrix $Y$,
\[
 |Y-(Y^*Y)^{1/2}|^2\le 2S(Y)\big(S(Y)-\tr Y\big).
\]
Indeed, if $O$ is an orthogonal extension of the polar factor and
$V=(Y^*Y)^{1/2}$, the inequality follows from
$|(O-I)V^{1/2}|^2=2(S(Y)-\tr Y)$ and $\|V\|_{\op}\le S(Y)$. Applying
this estimate to the density of $F$ and using $G_r-I=O_s(r^2)$, we
obtain
\begin{equation}\label{sw:curl}
     |DU-DU^*|\le C\sqrt{\Sigma e}+C_s r^2\Sigma .
\end{equation}
Here we take the geometric mean of the densities with respect to the sum
of the two measures and multiply by this sum. We claim that
\begin{equation}\label{sw:curlconv}
 W:=\frac{DU-DU^*}{t}\longrightarrow HX+XH
                       \qquad\text{in distributions}.
\end{equation}
First restrict the absolutely continuous part to the set where
$|B(rz)|\le 2|X|+1$. The density of $DU$ is $T B(rz)G_r$ by
\eqref{sw:first}, with $B$ written in the moving orthonormal frame
on the source. Here $B(rz)-X$ tends to zero in $L^2$ by the
uniform bound and the Lebesgue point condition. Subtracting the
transpose gives the asserted limit by symmetry of $B$ and the
$L^2$ bound on $(T-I)/t$. The complement enlarged by a null set
carrying the singular part has $\Sigma$ mass tending to zero on
each fixed ball by total variation convergence. By \eqref{sw:curl},
\eqref{sw:growth} and Cauchy--Schwarz its contribution tends to zero.

In the first equation of \eqref{sw:rescale}, subtract $\Div A_r$
from both sides and divide by $t$. Since the two-form $W$
is closed, passing to the limit gives on $\RR^n$
\begin{equation}\label{sw:system}
     \Div H=0,\qquad \dd(HX+XH)=0,\qquad
         \int_{B_s}|H|^2\dd z\le C s^{n+2}\quad(s\ge1).
\end{equation}
Thus $H$ is affine. Indeed, the symbol is injective at every
nonzero frequency $\xi$. If $H\xi=0$ and $HX+XH=\xi\wedge v$,
pairing the second equality with $H$ gives $2\tr(H^*HX)=0$.
Hence the symbol has a smooth left inverse away from the origin.
The growth bound makes the field a tempered distribution.
Applying this left inverse to the Fourier transform of the system
away from zero shows that the transform of the field is supported
at the origin. The same bound restricts the resulting polynomial
to degree at most one.

\subsection{A decomposition of the rescaled map}
On each fixed ball we split off a gradient so that the remainder,
divided by the second scale, converges strongly. More precisely,
after passing to a subsequence we have
\begin{equation}\label{sw:potential}
 U-l=\nabla f+v,\qquad
       v/t\longrightarrow v_*\ \text{strongly in } L^2,\qquad
       \|f\|_{W^{1,2}}+\|f\|_\infty=o(1),
\end{equation}
where $f$ has a continuous representative and $Dv_*-Dv_*^*=HX+XH$.
We need continuity to integrate the potential against the measure
in the first variation equation.

Choose a smooth compactly supported cutoff $\zeta$ equal to one
on a larger concentric ball. By \eqref{sw:curl}, the measure $\zeta W$
has a density $b$ with respect to $\Sigma$ such that
\[
         \int |b|^2\dd\Sigma
             \le C_s t^{-2}\big(e(B_s)+r^4\Sigma(B_s)\big)\le C_s'
\]
for fixed $s$ sufficiently large. Here we used $e\le2\Sigma$ and
extended $b$ by zero outside the support of the cutoff. We claim
that the family of divergence-free fields
\[
                    v_0=\Delta^{-1}\Div(\zeta W)
\]
is relatively compact in $L^2$ on each fixed ball. The gradient
of the fundamental solution is bounded by $C|z|^{1-n}$. Cut off
the kernel smoothly on the ball of radius $h$ about the origin.
For fixed cutoff the mass bound gives uniformly bounded,
equicontinuous potentials on compact sets. For the omitted part
supported in the ball of radius $2h$, the square of the $L^2$ norm
of the potential is bounded by
\[
 C\iint_{|y-y'|<4h}
     |y-y'|^{2-n}|b(y)b(y')|\,\dd\Sigma(y)\dd\Sigma(y')
                      \le C_s h\int |b|^2\dd\Sigma.
\]
For the first inequality, the convolution of $|z|^{1-n}$ with
itself is bounded by $C|z|^{2-n}$ away from zero by scaling.
Indeed, for $n\ge3$ the integrand is integrable near both
singularities and at infinity. By \eqref{sw:ball} the diagonal
has product measure zero. For the second inequality apply the
arithmetic--geometric mean inequality to the two density factors
and sum over dyadic annuli using \eqref{sw:ball}. This proves
compactness even in the presence of the singular part of $DU$.

Where $\zeta=1$, the two-form $W-(Dv_0-Dv_0^*)$ is closed and
harmonic. Indeed, $\Delta W=D\Div W-(D\Div W)^*$ by commuting the
derivatives of $U$. On smaller balls convolve the harmonic form
with a fixed smooth radial averaging kernel. The mean value
property and the preceding mass and $L^2$ bounds give uniform
bounds on all derivatives. The Poincar\'e homotopy formula gives
a smooth vector field $v_1$ such that $Dv_1-Dv_1^*$ equals this
two-form, with the same interior bounds on the field. Thus
$v=t(v_0+v_1)$ gives the claimed strong convergence, and
\eqref{sw:curlconv} identifies the skew part of the derivative
of the limit.

Now $U-l-v$ is curl-free. On a slightly smaller ball write it
as the gradient of a function $f$ of mean zero. By Poincar\'e's
inequality, $\|f\|_{W^{1,2}}=o(1)$. We can construct the potential
by mollifying the field and applying the same inequality to the
normalized smooth primitives. For the uniform bound, use the
vanishing divergence of the Newtonian term to write
\[
              \Delta f=\Div(U-l)-t\Div v_1 .
\]
Multiply $U-l-tv_1$ by a smooth cutoff equal to one near the
ball. Convolution with the gradient of the fundamental solution
gives a continuous potential uniformly $o(1)$ there. Indeed, the
localized field is $o(1)$ in $L^\infty$ and translations of the
kernel are continuous in local $L^1$. The harmonic remainder is
uniformly $o(1)$ by the interior $L^1$ estimate on a larger ball.
This proves \eqref{sw:potential}.

\subsection{A second-order identity}
We first compute the sum of the two defects. For every smooth
compactly supported $\eta$, along this subsequence we have
\begin{equation}\label{sw:identity}
 t^{-2}\left(\int\eta\,\dd e+\int\eta\,D_0:X\,\dd z\right)
 \longrightarrow
    \int\eta\left(H^*H:X+2\rho^2 C(l):X\right)\dd z .
\end{equation}
Integrals without a specified measure are with respect to Euclidean
volume. Test the second equation of \eqref{sw:rescale} against
$\eta$ and integrate the derivative in $e$ by parts. This gives
\[
 \int\eta\,\dd e=-\int U^*(T-I)A_r\nabla\eta
                           +\int\eta U\cdot\Div A_r .
\]
Write $U=(U-l)+l$ in the first integral. To compute the contribution
of the linear map, test the first equation of \eqref{sw:rescale}
against $\eta l$. Adding the second defect to both sides gives
\begin{align*}
 \int\eta\,\dd e+\int\eta D_0:X
  &=-\int (U-l)^*(T-I)A_r\nabla\eta\\
  &\quad+\int\eta(U-l)\cdot\Div A_r
          +r\int\eta l\cdot\dd Z+o(t^2).
\end{align*}
The difference between $((T-I)A_r):X$ and $-D_0:X$ in $L^1$
is bounded by $O_s(r^2)\|T-I\|_1=o(t^2)$. The integral involving
$\Div A_r$ is also $o(t^2)$. Equations \eqref{sw:Z}--\eqref{sw:curv}
give the limit of the term involving $Z$ divided by $t^2$.

In the first integral on the right, use \eqref{sw:potential}.
The measure $\Div((T-I)A_r)$ has mass $O_s(t^2)$ on fixed balls,
so its pairing with $f\nabla\eta$ is $o(t^2)$. Smooth approximation
both uniformly and in $W^{1,2}$ on the support of the test justifies
the pairing. By Cauchy--Schwarz, replacing $A_r$ by $I$ gives an
error of order $o(t^2)$. Thus
\[
 \int(T-I):(\nabla\eta\otimes\nabla f)
                +\int f(T-I):D^2\eta=o(t^2).
\]
The second integral is $o(t^2)$ by symmetry of $D^2\eta$ and the
$L^1$ bound for $D_0$. Interchanging the gradients in the first
integral reverses the sign up to an error controlled by the
symmetric part. Thus it suffices to show $\int |D_0||\nabla f|=o(t^2)$
locally. For $U-l$ use uniform convergence. For $v$, note that
$|D_0|/t$ is bounded in $L^2$ by boundedness of $D_0$ and
\eqref{sw:growth}, and tends to zero in $L^1$. Thus it tends
weakly to zero in $L^2$, while $|v|/t$ converges strongly.

Hence only the remainder in the decomposition of $U-l$ contributes
to this integral in the limit. Dividing by $t^2$ gives
\[
     -\int H:(v_*\otimes\nabla\eta)
           =\int\eta H:Dv_*=\int\eta H^*H:X .
\]
Here the middle term is understood in the sense of distributions. The
first equality follows from $\Div H=0$. The second follows from skew
symmetry and the identity $Dv_*-Dv_*^*=HX+XH$. This proves
\eqref{sw:identity}.

\subsection{The two lower bounds and strong convergence}
We now estimate the two defects separately. For $\eta\ge0$,
\eqref{sw:defect} and weak lower semicontinuity give
\begin{equation}\label{sw:lowerD}
 \liminf t^{-2}\int\eta D_0:X
 \ \ge\ \tfrac12\int\eta\big(H^*H:X+\rho^2 C(l):X\big).
\end{equation}
Split the first defect into two nonnegative measures
\[
     e=\big(\Sigma-\gamma_r S(F)\big)
                      +\gamma_r\big(S(F)-\tr F\big).
\]
For the second summand test the trace norm against the orthogonal
matrix field $Q_t=\exp(tH)=I+tH-t^2H^*H/2+O_s(t^3)$. The normalized
linear term $t^{-1}\int\eta\,\gamma_r H:F$ converges by
\eqref{sw:curlconv} to $\int\eta H^*H:X$. Indeed, the error from
$A_r-I$ is bounded by $O_s(r^2/t)$ times a uniformly bounded mass.
The quadratic term tends to $-\int\eta H^*H:X/2$, since
$F\rightharpoonup^*X\,\dd z$ by convergence of $U$ and the variation
bound. Adding the two terms gives the lower bound
$\int\eta H^*H:X/2$ for the limit inferior of the normalized second
summand.

For the first summand we keep only the absolutely continuous part
where $B(rz)$ lies in a fixed small neighborhood of $X$ in the
positive definite cone. On every fixed ball the complement has
volume tending to zero. In the next two displays we write $B=B(rz)$
and let $F$ denote the density of the absolutely continuous part
of the matrix measure. Recall that the part with absolutely
continuous source marginal is concentrated on the graph. Thus by
\eqref{sw:first} the density of $\Sigma/\gamma_r$ on this set is
\[
             \tr B+\big[T^*(\Hess_g\psi-g)T\big]:B .
\]
In normal coordinates $\nabla_g\psi=y^i\partial_i$. Taking half
the Lie derivative of the metric gives
$\Hess_g\psi-g=y^i\partial_i g/2$ with quadratic term $C(y)$.
On the same set,
\[
 S(F)=\tr\sqrt{B^2-B E B}
             =\tr B-\tfrac12 E:B+O_s(r^4).
\]
Indeed, $F=TB$ and $T^*T=I-E$. The derivative of the trace of the
positive square root at $B^2$ in a symmetric direction $Y_0$ is
$\tr(B^{-1}Y_0)/2$, as follows by differentiating the square and taking
the trace in a diagonal frame. The remainder is uniform on the chosen
neighborhood. By \eqref{sw:defect} and convergence of the other
coefficients, the difference of the above two expansions divided by
$r^2$ converges in local $L^1$ on the chosen set to $3 C(l):X/2$.
Consequently,
\begin{equation}\label{sw:lowerE}
       \liminf t^{-2}\int\eta\,\dd e
              \ \ge\ \tfrac12\int\eta
                    \big(H^*H:X+3\rho^2 C(l):X\big).
\end{equation}
The curvature terms in \eqref{sw:lowerD} and \eqref{sw:lowerE}
have coefficients one half and three halves, respectively.
Adding the two lower bounds gives exactly the right hand side
of \eqref{sw:identity}. Thus both limits exist and both estimates
are equalities. Since $X>0$, \eqref{sw:defect} gives convergence
of the squared norms of $(T-I)X^{1/2}/t$ integrated against every
smooth nonnegative cutoff. Together with weak convergence this gives
\begin{equation}\label{sw:strong}
 \frac{T-I}{t}\to H\quad\text{in local }L^2,\qquad
 \frac{D_0}{t^2}\to\tfrac12\big(H^*H+\rho^2 C(l)\big)
                                      \quad\text{in local }L^1 .
\end{equation}

\subsection{Computation of the curvature terms}
Test the first equation of \eqref{sw:rescale} against gradients
of smooth compactly supported functions and divide by $t^2$.
The skew part of $T-I$ disappears under double divergence, and
$(T-I)(A_r-I)$ is $o(t^2)$ in $L^1$ on compact sets. By
\eqref{sw:strong}, \eqref{sw:Z} and \eqref{sw:curv},
\begin{align}
 \tfrac12\Div^2(H^*H)
    &=\rho^2\left(\Div^2 A_2-\Div\mathcal Z
                             -\tfrac12\Div^2 C(l)\right)\notag\\
    &=\rho^2\left(\binom n2-\sigma_2(X)\right).
                                              \label{sw:gauss}
\end{align}
We claim that the left hand side is nonnegative, with equality only if
$H$ is constant. Indeed, by \eqref{sw:system}, we have
\[
 \Div^2(H^*H)=\sum_{a,i,j}\partial_j H_{ai}\,\partial_i H_{aj}.
\]
The terms with $i=j$ are squares. For three distinct indices
put $x=\partial_k H_{ij}$, $y=\partial_i H_{jk}$ and
$z=\partial_j H_{ki}$. The six mixed terms sum to $-2(xy+yz+zx)$.
Closedness of the two-form gives
\[
              \lambda_i(x+z)+\lambda_j(x+y)+\lambda_k(y+z)=0.
\]
Unless $x=y=z=0$, two pairwise sums have opposite signs since
the coefficients are positive. After permuting the indices we
have $xy+yz+zx=(x+y)(y+z)-y^2<0$. Together with the squares
this accounts for every first derivative.

\subsection{Choice of the rescaling parameters}
We choose the target frame by minimizing the sum of the two defects
before rescaling. Write $u$ for the expression of $w$ in the
original normal coordinates and $T$ for the original matrix of
$P$. For any orthogonal matrix $Q$, put
\[
 |B_s|\,h_s(Q)^2=
 \int_{B_s}\big(n-Q:T+|z|^2\big)\dd z
        +\Sigma(B_s)-\int_{B_s} Q:(Du\,A).
\]
The first integral and the difference of the last two terms are
nonnegative on every measurable subset, by the contraction property and
the variation bound, respectively. Note that $h_s(I)\to0$. Indeed,
$T\to I$ in mean, the densities of $\Sigma$ and $Du\,A$ at the origin
are $\tr X$ and $X$, respectively, and the singular parts have mass
tending to zero after division by $|B_s|$.

Let $Q_s H_s$ denote the polar decomposition of
\[
          |B_s|^{-1}\left(\int_{B_s}T\,\dd z+\int_{B_s}Du\,A\right).
\]
Since this matrix converges to $I+X$, we have $Q_s\to I$ and $H_s$ is
uniformly positive definite for all sufficiently small radii. Setting
$\epsilon_s=h_s(Q_s)$, we obtain
\[
 h_s(Q)^2=\epsilon_s^2+\tfrac12|(Q-Q_s)H_s^{1/2}|^2,\qquad
 h_s(Q_{2s})\le2^{n/2}\epsilon_{2s}.
\]
Expanding the square gives the equality. Inclusion of the balls
gives the inequality. In particular, $|Q_s-Q_{2s}|\le C\epsilon_{2s}$.

Suppose $\epsilon_s/s$ is unbounded along the dyadic radii.
Starting at a sufficiently small fixed radius, choose successively
smaller dyadic radii $r$ at which this ratio exceeds all preceding
values and tends to infinity. Set $t=\epsilon_r$, so $\rho=0$.
Rotating the target coordinates by $Q_r^*$ preserves the normal
coordinate formula for the hyperbolic metric. Up to the initial
radius, the choice of radii gives $\epsilon_{2^j r}\le2^jt$.
Summing the bounds on successive rotations gives
$h_{2^j r}(Q_r)\le C 2^j t$. Inclusion of concentric balls now
gives \eqref{sw:growth} in the rotated frame. Indeed, before taking
the limit superior the quotient on $B_s$ is $h_{sr}(Q_r)^2/t^2$.

By \eqref{sw:gauss}, the limiting field $H$ is constant. Our
rotation makes the average of $T\,\dd z+DU\,A_r$ over $B_1$
symmetric. Taking its skew part, dividing by $t$ and passing to
the limit by \eqref{sw:curlconv} and \eqref{sw:strong} gives
\[
                        H+(HX+XH)/2=0 .
\]
To justify testing the derivative term with the characteristic
function, consider the annulus of width $a$ about $\partial B_1$.
The mass of $W$ there is at most $C\sqrt a+o(1)$ for fixed $a>0$
by \eqref{sw:curl}, \eqref{sw:growth} and convergence of $\Sigma$
in total variation. Replacing $A_r$ by $I$ costs $O(r^2/t)$.

Positivity of the diagonal entries of $X$ implies $H=0$. Apply
\eqref{sw:strong} and equality in \eqref{sw:lowerE} with a cutoff
equal to one on $B_1$. The quotient in \eqref{sw:growth} at $s=1$
then tends to zero, whereas our choice of scale makes it equal to one.

Thus $\epsilon_s=O(s)$ at all sufficiently small dyadic radii.
Summing the bounds on successive rotations down to zero gives
$|Q_s-I|=O(s)$ and $h_s(I)=O(s)$ at these radii. Inclusion of
concentric balls gives the latter estimate for all sufficiently
small radii. We may therefore take $t=r$ and let $r\to0^+$ without
rotating the target coordinates in \eqref{sw:growth}. The identity
\eqref{sw:gauss} with $\rho=1$ now gives the curvature inequality of
Proposition~\ref{sw:prop} by nonnegativity of the left hand
side.\hfill$\square$
\section{The isometry and the marking}\label{fr:section}

\subsection{Preservation of orientation}
Apply Proposition~\ref{sw:prop} to the constrained minimizers
$u_j$. At almost every point of full rank mapping into
$N^\circ$ we have
\[
             \sigma_2(((D_{\ap}w)^*D_{\ap}w)^{1/2})\le\binom n2.
\]
Here we used the affine approximation at the end of
Section~\ref{gr:section}. The arithmetic mean of the pairwise
products of the singular values is at most one. By
\eqref{gl:det} their geometric mean is at least one. Thus
every pairwise product equals one. Since $n\ge3$, we can
compare any two singular values by multiplying them by a
third one. It follows that all the singular values are one.

This argument leaves the sign of the Jacobian undetermined.
For the sign we return to the Dirichlet minimizers. Choose a
diagonal sequence $F_j=U_{l(j)}$ as in Section~\ref{gl:cost},
within $1/j$ of $w_j$ in spatial $L^1$. Choose the indices so
that the boundary collar and the region removed by smoothing
miss the $j$-th compact set of a fixed exhaustion of $M^\circ$.
We may also arrange that $k_l\max_{K_j}|\nabla V|/L_l\le1$
there. The signed Jacobians restricted to the inverse images
of $D_j$ and extended by zero converge to one in $L^1$.

To compute the local degree on a small sphere we need uniform
control of the error in the affine approximation on the sphere.
We claim that at almost every interior point $x$,
\begin{equation}\label{gr:affine}
 \lim_{t\to0^+}\limsup_j t^{-1}
     \sup_{B_t(x)}|F_j(z)-w(x)-D_{\ap}w(x)(z-x)|=0 .
\end{equation}

On the compact sets under consideration, $A=0$, $\Phi=\Xi_l$ and
$0\le L_l-\Phi-S(\dd F_j)$. Dividing the flux by $L_l$, we obtain
$P'=(\dd F_j+(T-S)P)/L_l$, where $P$ is a polar contraction. Since the
operator norm of the differential is bounded by its trace norm, we
have $\|\dd F_j\|_{\op}+T-S\le T\le L_l$. Thus the normalized flux is a
contraction. By \eqref{polar}, $P'(\dd F_j)^*$ is positive semidefinite
and its trace is
\[
 \frac{|\dd F_j|^2+(T-S)S}{L_l}
       \ \ge\ \frac{S}{L_l}\left(\frac{S}{n}+T-S\right)
       \ \ge\ \frac{S}{2n},
\]
since $S=S(\dd F_j)\le T$ and $T\ge L_l/2$ along the diagonal sequence.
The extra term in the equation is $(T-S)\nabla_y\Xi_l/L_l$.
Its pairing with a variation towards $p$ in $B_{Y_j}(o,C_0)$
is nonpositive by convexity and $\Xi_l(x,p)=0$.

Rescale a small ball in the source to the unit ball and put
$z=d_{Y_j}(F_j,p)/d$, where $d>0$. Vary towards $p$ with
speed $\eta d(z-b)_+$, $1\le b\le2$, for a nonnegative cutoff
$\eta$. Before multiplication by $\eta$, the speed has radial
derivative one where positive. By Hessian comparison, the
covariant derivative of the field in each transverse unit
direction has norm at least $(z-b)/z\ge\min(z-b,1)/3$ there.
Thus in rescaled coordinates
\[
 \int\eta\min((z-b)_+,1)\frac{S(\dd F_j)}{d}
        \le C\int (|\nabla\eta|+\eta)(z-b)_+ .
\]
The terms of order zero acquire a factor equal to the original
radius. The bound on the potential term and the uniform bounds
on the source metric therefore give a uniform constant.
The iteration following \eqref{cl:nomult} gives $z\le2$ on the
concentric ball of half the radius if $\int(z-1)_+$ is small.

At a point of $BV$ differentiability, the mean error of the affine
approximation on $B_{2t}(x)$ is $o(t)$. We cover $B_t(x)$ by balls of
radius $\alpha t/2$. On the balls of twice the radius, we use the value
of the affine approximation at each center as the test point and take
$d=C_x\alpha t$. For sufficiently small $t$, these values lie in
$N^\circ$. By $L^1$ convergence in the spatial coordinates, the upper
limit of the initial excess is $o_t(1)\alpha^{-n-1}$ for fixed $\alpha$.
Using uniform comparability of the metrics and then letting
$\alpha\to0^+$, we obtain \eqref{gr:affine}.

Use oriented normal coordinates and fix a sufficiently small
sphere about such a point $x$. For all large indices, the
restriction of $F_j$ to this sphere is homotopic to the linear
approximation through maps missing a smaller ball about $w(x)$.
The local degree on that ball is the sign of $\det D_{\ap}w(x)$.
If it were negative, a fixed nonzero nonnegative test function
supported in the ball would give a fixed negative integral in
the degree formula. This contradicts the $L^1$ convergence of
the restricted signed Jacobians to one. Hence $\det D_{\ap}w=1$
almost everywhere.

\subsection{The measurable inverse and closed forms}
Write $A=D_{\ap}w$ and let $\Gamma$ denote the union of the
closed codimension two faces of $M$. We construct an inverse $b:N\to M$ up
to null sets. A $BV$ map is Lipschitz on each of countably
many measurable sets covering almost all the domain. Indeed,
the $BV$ Poincar\'e inequality and a telescoping sum of
averages over dyadic balls give
$|w(x)-w(z)|\le C|x-z|(\mathcal M|Dw|(x)+\mathcal M|Dw|(z))$
for nearby Lebesgue points in an interior chart. Subdivide the
charts and use the sublevel sets of the maximal function,
which is finite almost everywhere.

Apply the area formula on disjoint Borel pieces. Since
$|\det A|=1$, \eqref{gl:push} gives multiplicity one almost
everywhere on $N$. Restricting further to countably many
compact subsets covering up to a null set gives a measurable
inverse. In particular, $b_*\dd V_N=\dd V_M$.

For any compactly supported smooth two-form $\omega$ on
$N^\circ$ we have
\begin{equation}\label{inv:pull}
           u_j^*\omega\rightharpoonup A^*\omega(w)
      \quad\text{weakly in }L^1\text{ locally on }M\setminus\Gamma .
\end{equation}
Proposition~\ref{prop:area} gives uniform integrability of the
second minors, hence weak compactness by Dunford--Pettis.
The first derivatives may still concentrate. Pass to a
subsequence and denote by $\mu$ the weak measure limit of the
norms of the coordinate gradients. Take a countable cover by
target charts and compactly supported two-forms agreeing with
$\dd y^a\wedge\dd y^b$ on smaller charts still covering the
interior.

Let $x$ be a common Lebesgue point of the weak limits at which $\mu$ has
finite upper density with respect to volume. We also assume that
\eqref{ca:aff} holds and that $w(x)$ belongs to one of the smaller
charts. For each sufficiently small fixed $r$, the constrained
minimizers map $B_r(x)$ into this chart for all sufficiently large
indices. Denoting by $\ell$ the affine map in \eqref{ca:aff}, we have
\[
 \dd u_j^a\wedge\dd u_j^b-\dd\ell^a\wedge\dd\ell^b
 =\dd\big((u_j^a-\ell^a)\dd u_j^b-(u_j^b-\ell^b)\dd\ell^a\big).
\]
Test against a constant form of complementary degree times a
smooth cutoff at scale $r$. Integrating by parts and dividing
by $r^n$ bounds the absolute value of the integral by
\[
 C r^{-1}\sup_{B_r(x)}|u_j-\ell|
 \left(|A(x)|+r^{-n}\int_{B_r(x)}|Du_j|\right).
\]
The first factor tends to zero in the iterated limit by
\eqref{ca:aff}. The factor containing the gradients stays
bounded in this limit since $\mu(\overline B_r(x))=O_x(r^n)$.
This identifies the limit for coordinate two-forms. Uniform
integrability permits multiplication by bounded coefficients
converging in measure. Thus \eqref{inv:pull} holds also in
neighborhoods meeting the relative interior of a codimension
one face, since the boundary has
zero volume.

\medskip
\emph{Extension across the codimension two faces.}
Let $\omega$ be a compactly supported smooth closed two-form on
$N^\circ$. We claim that $A^*\omega(w)$ remains distributionally
closed when extended by zero across $\partial M$. Indeed, the
pullbacks by $u_j$ vanish near the boundary for large $j$. The
support lies in $D_j$, whereas the constraint balls miss
$\overline D_j$. For each fixed index smooth approximation in
charts, uniformly and strongly in $W^{1,2}$, gives convergence
of the second minors in $L^1$, so the pullback is closed.
By \eqref{inv:pull} its limit is closed off $\Gamma$.

We can now cut off near the codimension two faces since the limiting form is
bounded. A cutoff in an $\epsilon$-neighborhood of $\Gamma$
costs at most $O(\epsilon^{-1})O(\epsilon^2)$, which tends to
zero.

The same conclusion holds for every even $k$ with $2\le k<n$ and every
smooth compactly supported closed $k$-form $\omega$ on $N^\circ$.
Indeed, the wedge product of bounded distributionally closed forms is
closed, as follows by local convolution and strong convergence in every
finite $L^p$. Moreover, we can write $\omega$ as a finite sum of wedge
products of compactly supported closed two-forms. Since $N^\circ$ is an
open convex cell, its compactly supported de Rham cohomology vanishes in
degrees less than $n$. Thus $\omega=\dd\alpha$ for some compactly
supported $\alpha$. Expanding in coordinates, we group the factors in
$\dd\alpha_I\wedge\dd y^{i_1}\wedge\cdots\wedge\dd y^{i_{k-1}}$ into
pairs and replace each coordinate function by a compactly supported
function agreeing with it near the support of $\alpha$.

Let $B(y)=A(b(y))^{-1}:T_yN\to T_{b(y)}M$. We claim that if $\beta$ is a
smooth closed $(n-k)$-form on a neighborhood of $M$, then
\begin{equation}\label{inv:closed}
               \dd\big(B^*\beta(b)\big)=0
                       \quad\text{in } N^\circ .
\end{equation}
Indeed, $\beta$ admits a smooth primitive on a convex neighborhood of
$M$. We multiply the primitive by a cutoff function equal to one near
$M$ and test the closedness of the zero extension against the resulting
form. This gives $\int_M A^*\omega(w)\wedge\beta=0$. Changing variables
by \eqref{gl:push} and using the measurable inverse and the sign of the
determinant, we obtain $\int_N\omega\wedge B^*\beta(b)=0$. Taking
$\omega$ to be the differential of an arbitrary compactly supported test
form proves \eqref{inv:closed}. Note that we have used no
differentiability of $b$.

\subsection{Regularity of the inverse}
In even dimension we can apply the closedness identity both
to a two-form and to its Hodge star. Use upper half-space
coordinates $(x^1,\ldots,x^{n-1},t)$ on the source and let
$i,j,k$ be distinct horizontal indices. The forms
\[
 \alpha_{ij}=\dd x^i\wedge\dd x^j,\qquad
 \beta_{ikj}=x^i\alpha_{ij}-x^k\alpha_{kj}
\]
and their Hodge stars are closed. Indeed, the Euclidean
codifferentials of the two terms of $\beta_{ikj}$ cancel.
Differentiating the conformal factor in the Hodge star gives
zero since the Euclidean Hodge stars already contain $\dd t$.
Apply the identity in degrees $2$ and $n-2$. Since an
orientation-preserving isometry commutes with the Hodge star,
the transferred forms are harmonic and hence smooth.

We can read off the coordinates of the inverse from these forms.
The norm of the form corresponding to $\alpha_{ij}$ is $t(b)^2$.
The inner product of the two forms divided by the squared norm
of the first gives $x^i(b)$. Thus $b$ has a smooth representative.
There are three distinct horizontal indices even for $n=4$.

In odd dimension, we take $k=n-1$ and use oriented conformal coordinates
$x^1,\ldots,x^n$ on the source. The transferred one-forms
$[(A\circ b)^{-1}]^*\dd x^i$ are bounded and closed. By the
distributional Poincar\'e lemma they are locally the differentials of
Lipschitz functions $z^i$. In conformal coordinates their matrix is
almost everywhere a positive multiple of an orientation-preserving
orthogonal matrix, with the factor locally bounded above and away from
zero. By Reshetnyak's Liouville theorem \cite{Resh}, $z$ gives smooth
local conformal coordinates.

We now apply the same identity to $\dd((x^i)^2/2)$ and $\dd(x^i x^j)$.
In the $z$ coordinates, writing $a_i=x^i\circ b$, we have
$\dd(a_i\,\dd z^i)=0$ and $\dd(a_i\,\dd z^j+a_j\,\dd z^i)=0$ for
distinct $i,j$. It follows that $\partial_j a_i=0$ whenever $j\ne i$ and
that all the $\partial_i a_i$ agree as distributions. By commuting the
mixed derivatives, we see that every derivative of their common value
vanishes. Hence the $a_i$ are locally affine in the $z$ coordinates.
This proves smoothness also for odd $n$.

Taking the approximate differential of $b\circ w=\Id$ gives
$\dd b(w(x))A(x)=I$ almost everywhere. By \eqref{gl:push} and
continuity, $\dd b$ is an isometry at every point of $N^\circ$. Fix a
point and choose the unique ambient hyperbolic isometry with the same
value and differential as $b$ at this point. By uniqueness of geodesics,
the two maps agree along every geodesic issuing from the point, hence on
$N^\circ$ by convexity. Since $b_*\dd V_N=\dd V_M$, the supports of
these measures identify the closed polytopes. We denote the inverse
isometry again by $w$.

\subsection{The image of each codimension one face}
We vary the constrained minimizers towards a point in the
relative interior of the corresponding face of the target.
By Proposition~\ref{sw:prop}, $P=\dd w$ almost everywhere for
the weak star limit of the polar contractions of the constrained
minimizers. The open set where we identified the limit has full
measure, so bounded test fields are allowed by exhaustion.

Fix a point $q_0$ in the relative interior of $F_i$ and a nonnegative
Lipschitz function $\eta$ supported away from all the other codimension one faces. In
\eqref{outer}, we take the variation field $-\eta\nabla f_j(u_j)$, where
$f_j(y)=(1+d_{Y_j}(y,q_0)^2)^{1/2}$. This is admissible since
$q_0\in C_{ij}$. It follows from convexity of $f_j$, \eqref{polar} and
\eqref{positive} that both Hessian terms are nonpositive. The multiplier
term involving $\dd\eta$ is bounded in absolute value by
$\Lip(\eta)\Pi_j(1)$. Dropping the Hessian terms and letting $j$ tend to
infinity, we obtain
\[
 \int_M\left\langle\dd w(\nabla\eta),
 \frac{\log_{w} q_0}{\sqrt{1+d_{\HH}(w,q_0)^2}}\right\rangle\dV
 \ge0
\]
for every such cutoff. To pass to the limit in the integral,
replace $q_0$ in the target fields by a nearby fixed interior
point. For almost every $x$ the segment from $u_j(x)$ to this
point is eventually hyperbolic by convexity of $D_j$. First
pass to the limit in the index, then let the interior point
approach $q_0$. Indeed, contraction of the logarithm and uniform
metric comparison bound the change in the logarithm and the
distance by $C$ times the spatial displacement of the endpoint.
The normalized fields thus converge in measure in local frames
and are bounded by one.

Take $\eta=\psi(1-t/h)_+$, where $t$ is the inward distance
to the codimension one face and $\psi$ is a nonnegative smooth
cutoff on its relative interior, extended constantly along normals. As $h\to0^+$ the
term containing the tangential derivative of the cutoff tends
to zero. The normal derivative then shows that $\log_{w(x)}q_0$
has nonnegative inner product with the outer unit normal of
$w(M_i)$ along this face. If $w(M_i)\ne F_i$, the chosen point
lies strictly on the inner side of the supporting hyperplane
of the image face, so the inner product is negative. Hence
the isometry induces the given marking. This completes the
proof of Theorem~\ref{g:main}.\hfill$\square$

\end{document}